\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Counting with prime denominators in totally real quartic fields},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries Counting with prime denominators in totally real quartic fields}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For every totally real quartic field we construct a localisation
on which an equation in three variables counts the fibres of
computably enumerable relations.
The solutions persist when an additional recursive set of
prime ideals of density at least one third is inverted.
For the alternating and symmetric groups on four letters
a cubic resolvent controls the splitting of a prime denominator.
Two relations among its six conjugate coordinates bound the
number of competing solutions.
We also give a construction of lower degree over subrings
of the rationals.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}
Matiyasevich's theorem gives existential polynomial descriptions
of every computably enumerable set over the integers.
Sun and Xie~\cite{SX} obtain five arbitrary integer witnesses
in their preprint. Poonen~\cite{Poonen03} proved undecidability
over a recursive localisation of the integers in which the
inverted primes have density one. We ask how few variables
and how low a degree suffice if the inverted primes may be
chosen together with the representation. A second requirement
is that each enumerated item give just one point, even as we
enlarge the ring.

\begin{definition}
For a set \(S\) of primes, \(\Z[S^{-1}]\) consists of the
rationals whose reduced denominator is supported on \(S\).
For a computably enumerable relation \(W\subseteq\Z\times\mathbb N\)
write \(W_e=\{j:(e,j)\in W\}\) at integral inputs and
\(W_e=\varnothing\) otherwise. We count distinct points.
Witness degree is total degree in the coordinates of a point,
excluding the input \(e\).
\end{definition}

Here is the main result with the notation of
Section~\ref{sec:gauss94}. Fix a prime \(q>41\), a primitive
root \(\gamma\bmod q\) and let \(D\) consist of primes
\(p\equiv\pm1\bmod7,\ p\equiv3\bmod4,\ p\equiv\gamma\bmod q\),
with the finite deletions of Section~\ref{sec:dense93}.
One may take \(J=\varnothing\), or any recursive set
satisfying \eqref{eq:primes94g} among the complementary
\(p\equiv3\bmod4,\ p\not\equiv\pm1\bmod7\) with the same
deletions. The fixed integer polynomial \(\mathcal C\)
of \eqref{eq:seven94} has witness degree seven.
\begin{restated}{th:gauss94}

For every computably enumerable \(W\subseteq\Z\times\mathbb N\)
one can effectively choose an infinite recursive set
\(S\subset D\) of density zero such that for every ring
\[
       \Z[S^{-1}]\subseteq A\subseteq\Z[(S\cup J)^{-1}]
\]
and every \(e\in A\), the points of \(\mathcal C=0\)
in \(A^3\) are in bijection with \(W_e\).
Here \(W_e=\varnothing\) for \(e\notin\Z\).
Every point has \(w\) a positive integer and \(Y,Z\)
positive rationals with the same reduced prime denominator
in \(S\). Distinct pairs in \(W\) use distinct primes.
The choice of \(U\) is independent of \(W\).

There is a computable assignment \((e,j)\mapsto w_{e,j}\)
for all integer inputs and natural indices, independent
of membership in \(W\), for which the corresponding binary
equation has one point exactly at pairs in \(W\), and
none elsewhere. At every fixed integer pair \((e,w)\)
the binary equation has at most one point over \(A\)
and smooth points over \(\mathbb R\) and every \(\Z_l\).
\end{restated}

The following refinement is the main result of this paper.
Let \(I'\) consist of the complementary primes just specified.
\begin{restated}{th:sharp95}
For every rational \(r>\log 2\) and every \(\epsilon>0\)
one can choose a recursive exceptional set \(\mathcal E\subset I'\)
with
\[
       \sum_{p\in\mathcal E}\lceil\log_2(2p)\rceil^{-r}
                                      \le\epsilon
\]
and take \(J=I'\setminus\mathcal E\) in the preceding
statement, independently of \(W\). The relative density
of \(J\) is one third.
\end{restated}
Theorem~\ref{th:gauss94} first explains the construction
with a summability restriction. In Theorem~\ref{th:weighted95}
we charge only for the primes we have to remove.
Corollary~\ref{cor:univ95} then fixes the rings for all
enumerable relations by a polynomial change of input. Even
deleting finitely many required primes can be compensated
for by changing the input code.
In Theorem~\ref{th:fields95} we allow four primes over the
same rational denominator in real biquadratic fields,
using an equation of higher degree.

The new cases require a different choice of cubic field.
For a totally real quartic field \(L\) write \(S_L\) for the
prime ideals over \(S\). Use \(\mathcal I\) for the unique
degree-one primes over rational primes with Frobenius a
three-cycle, omitting finitely many effectively specified
places.
\begin{restated}{th:fields96}
For normal closure group \(A_4\) or \(S_4\) there is a fixed
integer equation \(C(T(e,w),Y,Z)=0\), cubic in \(Y,Z\), of
witness degree respectively \(219\) or \(327\).
For each computably enumerable \(W\subseteq\Z\times\mathbb N\)
one can effectively choose an infinite recursive set \(S\)
of rational primes of density zero such that, simultaneously
for all
\[
 \Z[S^{-1}]\subseteq R\subseteq\mathcal O_L[(S_L\cup\mathcal I)^{-1}],
\]
its points in \(R^3\) at every \(e\in R\) correspond bijectively
to \(W_e\), empty for nonintegral inputs \(e\notin\Z\).
The first coordinate is a positive integer and the other two
are positive rationals with the same reduced prime denominator
in \(S\), different for each pair in \(W\). A computable
assignment \(w=w_{e,j}\) independent of membership gives
one binary solution exactly for \((e,j)\in W\) and none
otherwise. The residue degrees over \(S\) are \((2,2)\) or
\((4)\), and the respective ideal densities of \(\mathcal I\)
are \(2/3\) and \(1/3\).
\end{restated}
Corollary~\ref{cor:allquartic96f} combines this with the
previous cases. The resulting degree bound is \(615\) across
the five groups. The inverted primes depend on the field
and on the enumeration.

For example, if \(W\) records whether a program ever prints
its first symbol, with the sole possible index \(j=0\),
the ternary equation has at most one solution at each input.
One can take the program to print just when a given computation
halts. The ring carries part of the information, since all
the points have a nontrivial denominator.

The construction in Figure~\ref{fig:divisor94} uses two norms.
The cubic \(F(a,b)=a^3-a^2b-2ab^2+b^3\) controls the
denominator and a Gaussian integer \(\lambda\) controls
the argument pair. For example \(1+39\mathrm i\) divides
\(5145+1273\mathrm i\), since the quotient is
\(36-131\mathrm i\). The same \(a=1273,b=5145\)
give the prime \(62523505687\). Example~\ref{ex:gauss94}
evaluates the translated coordinates.
\begin{figure}[ht]
\centering
\(\begin{array}{ccccc}
 (e,w)&\longmapsto&\lambda&\mid & b+\mathrm i a\\
 &&&&\big\downarrow\\
 W_e&\longleftrightarrow&(w,Y,Z)&\longleftarrow&p=F(a,b)
\end{array}\)
\caption{For an assigned argument we choose a primitive direction
with the prescribed Gaussian divisor. The cubic norm gives
the common denominator of the two translated coordinates.}
\label{fig:divisor94}
\end{figure}

Theorem~\ref{th:eleven94} retains a full set of additional
primes of relative density one third at degree eleven.
The price is a second prime denominator in the first witness.
Theorem~\ref{th:fields94} treats a finite family of real
number fields under a common inertia hypothesis. We include
the preceding constructions over cyclic fields to make precise
which counting estimates and which local hypotheses change.
Our prime selection uses the theorem of Heath-Brown and
Moroz~\cite{HBM91}. The appendices give the upper sieve,
the height estimate and the decision argument for quadratics.
The material also appears in the longer manuscript~\cite{Full56}.
\section[Many additional denominator primes]{A common prime denominator with many additional primes allowed}
\label{sec:dense93}

A point with one prime denominator need not be unique
when the ring contains many other denominators.
We use a cyclic cubic field to separate the primes
which create rational directions from those which never
do. A second norm keeps the input polynomial a unit
at the latter primes whenever its arguments are integral.

Let \(q>41\) be prime and \(h\mid q-1\) with
\(\gcd(h,6)=1\). Let \(L\) be the degree \(h\) subfield
of \(\Q(\zeta_q)\), including \(L=\Q\) for \(h=1\).
Put \(K:=\Q(\theta)\), where
\[
 \theta:=2\cos(2\pi/7),\qquad f(t):=t^3+t^2-2t-1 .
\]
The minimal polynomial is \(f\), of discriminant \(49\).
The field \(K\) is cyclic of degree three. Define
\[
 F(a,b):=N_{K/\Q}(a+b\theta)=a^3-a^2 b-2ab^2+b^3.
\]
Fix a primitive root \(\gamma\bmod q\).
Choose one nonzero integral ideal in each ideal class of
\(L\), and exclude all primes below their divisors.
Also delete primes dividing \(2\cdot3\cdot7\cdot13\cdot41q\)
from the following two sets:
\[
 \begin{aligned}
 I&:=\{p:p\not\equiv\pm1\bmod7\},\\
 D&:=\{p:p\equiv\pm1\bmod7,\quad p\equiv3\bmod4,
                      \quad p\equiv\gamma\bmod q\}.
 \end{aligned}
\]
We can delete any further fixed finite list, specified
in advance. The primes of \(I\) are inert in \(K\)
and have relative natural density \(2/3\) among primes.
Those of \(D\) split in \(K\) and are inert in \(L\).
Write \(A:=\mathcal O_L[(I\cup D)^{-1}]\).

\begin{definition}\label{def:tag93}
Use the positive binary sextic
\[
 G(v,u):=N_{K(\mathrm i)/\Q}\big(v-(\theta+\mathrm i)u\big)
       =v^6+2v^5u-2v^3u^3+7v^2u^4+8vu^5+13u^6 .
\]
For \(c:=42q\), \(k:=2h+1\), and a sufficiently large
power \(B\) of seven define
\begin{equation}\label{eq:tag93}
 u:=G((ce+1)^{2h},1),\qquad v:=cw,\qquad
 T(e,w):=3B G(v,u).
\end{equation}
Let \(P_k(m)\) be the Taylor polynomial of degree
at most \(k-1\) of \(1/F(1,m)\) at zero.
With \(m:=T(e,w)\) put
\begin{equation}\label{eq:cubic93}
 \begin{aligned}
 y&:=P_k(m)-m^k Y,\qquad x:=mP_k(m)-m^k(3Z+1),\\
 C(m,Y,Z)&:=\big(F(y,x)-y^2\big)/m^k .
 \end{aligned}
\end{equation}
This is an integer polynomial since \(P_k(m)F(1,m)\equiv1\bmod m^k\).
Translating both coordinates to precision \(m^k\) saves
\(k-1\) powers of \(m\) compared to a translation
specified only modulo \(m\).
For an enumerable
\(W\subseteq\Z\times\mathbb N\), let \(W_e\) denote
its fibre at \(e\), empty when \(e\notin\Z\).
\end{definition}

\begin{theorem}\label{th:dense93}
For every computably enumerable \(W\) one can effectively
construct an infinite recursive \(S\subset D\) of density zero
such that, simultaneously for every ring
\[
         \Z[S^{-1}]\subseteq R\subseteq
               \mathcal O_L[(S\cup I)^{-1}],
\]
and every \(e\in R\), the solutions in \(R^3\) of
\begin{equation}\label{eq:ternary93}
                    C(T(e,w),Y,Z)=0
\end{equation}
are in bijection with \(W_e\).
Every solution has \(w\in\Z_{>0}\), and \(Y,Z\)
are positive rationals of the same reduced prime denominator
\(p\in S\). Different pairs in \(W\) have different primes.
The witness degree is \(24h+15\), equal to \(39\)
over the rational ground field.

There is a computable assignment of integers \(w_{e,j}>0\)
to all \((e,j)\in\Z\times\mathbb N\). The binary cubic at
\(m=T(e,w_{e,j})\) has one \(R\)-point for
\((e,j)\in W\) and none otherwise. At every integer
pair \((e,w)\) it has at most one \(R\)-point.
At all these parameters it has smooth integral points
over every \(\Z_\ell\) and smooth real points.
\end{theorem}

For example, the same fixed equation represents the
halting predicate with at most one solution both on a sparse
localisation and after all primes of \(I\) are inverted.
For the binary reduction the parameter is computable.
In the ternary equation the input occurs polynomially.
An ordinary integer solution is impossible since both
denominators are primes. The construction applies to a
family of subrings of \(L\), leaving solubility over \(L\)
itself a separate question.

\subsection{Which directions lift?}

Write \(\mathcal V:=T(A,A)\). For \(s\in\mathcal V\) let
\(\mathfrak m_s\) and \(\mathfrak d_s\) be the coprime
integral numerator and denominator ideals of \(s\), and
put \(M_s:=N\mathfrak m_s\). Norms of ideals are absolute.
The polynomial \(G(v,1)\) has discriminant
\(-2^6 7^4 13^2 41^2\). The six conjugates of
\(\theta+\mathrm i\) are distinct, and the Galois group
of \(K(\mathrm i)\) acts regularly
on them. At each \(p\in I\cup D\) the Frobenius is
nonidentity of order dividing six. Every residue degree
in \(L\) divides \(h\), so passing to a residue field
of \(L\) leaves the Frobenius action without a fixed point.
Thus \(G\) has no projective zero there. The cubic \(F\)
has no projective zero above \(I\) by the same argument
in \(K\).

Use additive valuations at finite places. For
\(s=T(e,w)\) at \(\mathfrak p\) above \(I\cup D\) we get
\begin{equation}\label{eq:orders93}
 \operatorname{ord}_{\mathfrak p}(s)
     =6\min(0,12h\operatorname{ord}_{\mathfrak p}e,
                     \operatorname{ord}_{\mathfrak p}w).
\end{equation}
Indeed the inner norm is a unit on integral arguments,
and its leading term dominates at a pole. The outer
norm then has order six times the smaller order.
Consequently \(\mathfrak m_s\) is prime to \(I\cup D\),
and if \(s\) is integral so are \(e,w\).
Above \(2,3,q\) the inner norm is \(29\) modulo the
rational prime and the outer one is \(13\cdot29^6\).
Thus \(\mathfrak m_s\) is prime to \(2q\)
and its part above three is \((3)\).
At all real embeddings \(s\gg B\), with an effective
absolute constant by positivity of \(G\) on the unit circle.
Take \(B\) large enough that every such value exceeds three.

At \(m=s\) the cusp \(y=x=0\) is excluded over the
largest ring in the theorem since \(y\equiv1\) above
three. Elsewhere \(r:=x/y=b/a\) recovers the point by
\begin{equation}\label{eq:dir93}
\begin{aligned}
       y&=\frac{a^3}{F(a,b)},\quad x=\frac{a^2b}{F(a,b)},\quad
    \\
       Y&=\frac{P_k(s)-y}{s^k},\quad Z=\frac{sP_k(s)-x-s^k}{3s^k}.
\end{aligned}
\end{equation}
Here and below an identity used for a coordinate
presupposes that its denominator is nonzero.
The projective cubic \(F(y,x)=y^2 z\) has just
one singular point, the cusp at the origin, as one
sees from the parametrisation off it and the tangent
\(y=0\) there.

Fix a finite subset \(P\subset D\). Choose one integral
ideal \(\mathfrak c\ne0\) per ideal class of \(L\)
as fixed in Section~\ref{sec:dense93}.
Represent a direction by \(a,b\in\mathcal O_L\),
\(a\ne0\), with \((a,b)=\mathfrak c\) for the applicable
class. Our first list consists of directions satisfying
\begin{equation}\label{eq:directions93}
   (F(a,b))=\mathfrak c^3\mathfrak a,
       \qquad \mathfrak a\text{ integral supported above }P .
\end{equation}
For the full list attach every \(s\in\mathcal V\)
satisfying, at each divisor of \(\mathfrak m_s\),
\begin{equation}\label{eq:pass93}
                   r\equiv s-s^k\bmod 3\mathfrak m_s^k.
\end{equation}
All these tests are independent of the chosen representative.

If \(s\in\mathcal V\cap\mathcal O_L[(P\cup I)^{-1}]\), the full
list at \(s\) is precisely the set of points over this ring.
To prove necessity, take locally primitive coordinates.
A prime dividing their norm forces both coordinates
to be units, as the two extreme coefficients of \(F\)
are one. At a place outside \(P\cup I\) this would give
a pole of \(y\). Above \(I\) it is impossible. At divisors
of \(\mathfrak m_s\) we have \(y\equiv1\bmod s\)
and \(y(r-s)=s^k(sY-3Z-1)\), which gives \eqref{eq:pass93}.
Conversely \(x,y\) are integral outside \(P\), and
at divisors of \(\mathfrak m_s\) the congruence makes
\(r\equiv s\bmod s^k\). Thus \(y=1/F(1,r)\equiv P_k(s)\bmod s^k\).
Use \(sP_k(s)-x=s^{k+1}Y-y(r-s)\)
in \eqref{eq:dir93} to obtain both integrality assertions,
including above three. We test the full list even at
parameters whose denominators are not yet allowed.

This computation also gives local points at every ordinary
input pair. At \(\ell\mid m\) use \(r=m-m^k\).
The derivative in \(Y\) of \(C\) is \(-1\) modulo
\(\ell\), since \(F_y(1,0)-2=1\). Elsewhere use
\(r=0\), including at the real place. The change to
\(y,x\) is invertible there and \(y\ne0\) gives the
smooth chart \(yF(1,r)=1\).

\section[Counting parameters at the limiting exponent]{Counting parameters at the limiting exponent}
\label{sec:count93}

Two potential collisions have to be treated separately.
Different arguments could give the same parameter.
Also, a direction chosen for one parameter might satisfy
the tests at a smaller ideal divisor. We first bound the
number of arguments using the numerator ideal.

\begin{lemma}\label{lem:count93}
The pairs in \(A^2\) giving \(M_{T(e,w)}\le U\) can
be listed effectively. Their number is \(O_L((U/B^h)^{1/3})\)
with an effective constant independent of \(B\), and is
\(o_L(U^{1/3})\) as \(U\to\infty\).
\end{lemma}
\begin{proof}
For \(z\in L\) denote its denominator ideal by
\(\mathfrak b_z\). Put
\(\mathfrak d:=\operatorname{lcm}(\mathfrak b_e^{12h},\mathfrak b_w)\)
and \(d:=N\mathfrak d\).
Equation~\eqref{eq:orders93} gives \(\mathfrak d_s=\mathfrak d^6\).
For a suitable effective constant \(c_L\), depending also
on the fixed \(q\), positivity at the real places gives
\[
 d\prod_\sigma\max(1,|\sigma e|^{12h},|\sigma w|)
                 \le X:=c_L (U/B^h)^{1/6}.
\]
Indeed \(G((ct+1)^{2h},1)\gg\max(1,|t|^{12h})\) on the
real line. This bound gives the finite enumeration by
ideal and lattice enumeration followed by the exact tests.

For a fixed \(\mathfrak d\), use dyadic bounds
\(H_\sigma\ge1\) for the factors in the product,
with \(\prod H_\sigma\le 2^h X/d\).
There are \(O_h((1+\log(X/d))^h)\) choices.
For \(\mathfrak b^{12h}\mid\mathfrak d\) count
\(e\in\mathfrak b^{-1}\), \(w\in\mathfrak d^{-1}\)
in the resulting boxes. Their respective numbers are
\[
  O_h\big(N\mathfrak b\,(X/d)^{1/(12h)}\big)
               \quad\text{and}\quad O_h(X).
\]
For an ideal \(\mathfrak j\), distinct elements of
\(\mathfrak j^{-1}\) have difference of absolute norm
at least \(1/N\mathfrak j\). Partition the embedding
box into half-open cubes of side \((N\mathfrak j)^{-1/h}\)
to get the bounds.

The number of ideals of norm at most \(Y\) is \(O_L(Y)\)
effectively. For instance multiply by a fixed representative
of the inverse ideal class and balance a generator by
ordinary units. Counting in the resulting lattice box
gives the assertion. The number of ideals supported above
\(I\cup D\) is \(o_L(Y)\) in the same range. Indeed they
avoid all primes over rational primes splitting completely
in \(L K(\mathrm i)\), except possibly at ramified places.
These rational primes have divergent reciprocal sum.
The usual ideal counting asymptotic and inclusion-exclusion
for any finite subset of the avoided primes give the
upper density bound \(\prod_{\mathfrak p}(1-1/N\mathfrak p)\)
for that subset, which tends to zero.

In the block \(Y/2<d\le Y\), the sum over
\(\mathfrak d\) of \(\sum_{\mathfrak b^{12h}\mid\mathfrak d}
 N\mathfrak b\) is therefore \(o_L(Y)\), with effective
majorant \(O_L(Y)\). For fixed \(\mathfrak b\) apply the
preceding estimate to \(\mathfrak d/\mathfrak b^{12h}\),
then use \(\sum_{\mathfrak b}(N\mathfrak b)^{-11}<\infty\).
On dividing the count of pairs by \(X^2\), the block
\(Y=X2^{-j}\) contributes at most a constant times
\((1+j)^h2^{-11j/12}\), tending to zero for each fixed
\(j\) as \(X\) grows. Summation proves both assertions.
\end{proof}

\begin{lemma}\label{lem:collision93}
Fix an ordinary integer \(e\). All but \(o(X)\) integers
\(1\le w\le X\) have the property that \(T(e,w)\)
has just one preimage in \(A^2\).
\end{lemma}
\begin{proof}
By \eqref{eq:orders93} another pair \(e',w'\) must be
integral in \(L\). Positivity bounds all conjugates
of \(e'\) by \(O_e(X^{1/(12h)})\) and of \(w'\) by
\(O_e(X)\). For a fixed possible \(e'\) consider
the equations in \(w\) and the \(h\) coordinates of
\(w'\) in an integral basis:
\[
        G(c\sigma w',\sigma u')=G(cw,u)
                   \quad(\sigma:L\hookrightarrow\mathbb R),
        \qquad u':=G((ce'+1)^{2h},1).
\]
Over \(\mathbb C\) the \(h\) linear forms \(\sigma w'\)
are independent. These equations are monic up to a fixed
scalar in the respective linear forms. They define a
curve finite over the \(w\)-line, of degree bounded in
terms of \(h\). In fact its algebra is free of rank
\(6^h\) over \(\mathbb C[w]\), and each component
dominates the line by the dimension theorem.

Any component which is a line has
\(c\sigma w'=\epsilon cw+\beta\) on it for each
\(\sigma\), where \(\epsilon^6=1\).
The coefficient of degree five determines the shift
after centring. In the centred polynomial \(G(z-u/3,u)\)
the coefficients of \(z^4,z^3\) are
\(-5u^2/3,-14u^3/27\), respectively. Comparing both
gives \(\sigma u'=\epsilon u\). Positivity gives
\(\epsilon=1\), and then \(\beta=0\).
Since \(G(t,1)\) is strictly increasing for \(t\ge0\)
by differentiation, \((ce'+1)^{2h}=(ce+1)^{2h}\).
The other sign would give \(e'=-e-2/c\), which is
not integral. Thus the line gives only the original pair.

On any nonlinear component at least one projection to
\(w\) and an integral coordinate of \(w'\) has nonlinear
image closure. Otherwise all coordinates would be affine
linear in \(w\). The image degree is bounded by the
degree of the curve. A nonlinear irreducible plane curve
of bounded degree has \(O(X^{2/3}+1)\) integer points
in a box of side \(O(X)\), uniformly in its coefficients.
Here is a short proof. If it differs from its complex
conjugate, apply B\'ezout. Otherwise split its real locus
at singularities, coordinate tangencies, inflections and
the boundary. The number of pieces is bounded by the
degree alone, by B\'ezout applied to the derivatives
and curvature numerator. Curvature cannot vanish on an
arc unless the curve contains a line. Each remaining arc
is monotone and strictly convex or concave, with length
\(O(X)\). Successive lattice chords have distinct slopes.
At most \(O(R^2)\) have length at most \(R\), and the
rest number \(O(X/R)\). Take \(R=X^{1/3}\).

The number of choices of \(e'\) is \(O_e(X^{1/12})\)
by lattice counting. The total number of exceptional
\(w\) is \(O_e(X^{3/4})\).
\end{proof}

\begin{definition}\label{def:isolated93}
An integer \(t=T(e,w)\) with \(e,w\in\Z\) is
isolated if it has a single preimage in \(A^2\) and
\begin{equation}\label{eq:pred93}
           s\in\mathcal V,\quad
           t\equiv s\bmod\mathfrak m_s^k
                              \quad\Longrightarrow\quad s=t .
\end{equation}
The congruence is local at divisors of \(\mathfrak m_s\).
Both properties are decidable, since the premise forces
\(\mathfrak m_s\mid(t)\) and Lemma~\ref{lem:count93} applies.
\end{definition}

\begin{lemma}\label{lem:isolated93}
Given \(\varepsilon>0\) rational, for all effectively
sufficiently large \(B\), the positive \(w\) giving
isolated \(T(e,w)\) have lower density at least
\(1-\varepsilon\) for every fixed \(e\in\Z\).
\end{lemma}
\begin{proof}
Fix \(e\) and let \(1\le w\le X\).
If \(s\ne t=T(e,w)\) violates \eqref{eq:pred93},
taking the norm of the difference gives
\[
 M_s^{k-1}\le\prod_\sigma |1-t/\sigma s|
             \le(1+t/3)^h\ll_e X^{6h}.
\]
Indeed the denominator ideal of \(t-s\) divides
\(\mathfrak d_s\). Since \(k-1=2h\), we have
\(M_s\ll_e X^3\), allowing dependence on the chosen \(B\).

Remove the primes above \(2,3,q\) from \(\mathfrak m_s\)
and call the resulting ideal \(\mathfrak a\).
Its norm is \(M_s/3^h\). Write \(\rho\) for the
positive generator of \(\mathfrak a\cap\Z\), so
\(\rho^h\ge N\mathfrak a\). For \(p^j\Vert\rho\)
choose a prime of exponent \(j\) over \(p\) in
\(\mathfrak a\), using that \(p\) is unramified.
The polynomial \(T(e,w)-s\) in \(w\) has leading
coefficient \(3Bc^6\), a unit except possibly at seven.
Factoring over a local algebraic closure, with
\(\operatorname{ord}(p)=1\), shows that each solution
lies in one of at most six balls of valuation radius
\[
       \frac{kj-\operatorname{ord}_p(3Bc^6)}6 .
\]
Indeed at least one linear factor must have that
valuation or higher. Each ball gives at most one
class of integers modulo \(p\) to the ceiling of this
exponent, using modulus one for nonpositive exponents.
Consequently a fixed \(s\) rules out at most
\[
       6^{\omega(\rho)}
       \left(7 B^{1/6}X/\rho^{k/6}+1\right)
\]
integers. Here \(\omega\) counts distinct prime
divisors. For \(\delta:=1/(24h)\) we have
\(6^{\omega(\rho)}\ll_\delta M_s^\delta\)
effectively by splitting off the small primes.

Sum the main terms over dyadic blocks \(U\le M_s<2U\)
and divide by \(X\). The contribution of a block is
\[
 \ll_L B^{1/6}(U/B^h)^{1/3} U^{\delta-k/(6h)}
          = B^{1/6-h/3}U^{-1/(8h)} .
\]
The geometric series from \(U=1\) can be made
smaller than \(\varepsilon\) by increasing \(B\).
For the endpoint errors use this residue count only
when \(M_s\le X^{3-\eta}\), where
\[
           \frac{6h}{k}<3-\eta<3 .
\]
Use \(6^{\omega(\rho)}\ll M_s^\nu\) for a sufficiently
small \(\nu>0\) such that
\((3-\eta)(1/3+\nu)<1\).
The sum of these errors is then \(o_e(X)\).

For \(M_s>X^{3-\eta}\) two accepted values of \(t\)
for this \(s\) differ by an integer divisible locally
by \(\mathfrak m_s^k\). If distinct, their distance
is at least \(M_s^{k/h}\), greater than the entire
range \(O_e(X^6)\) for sufficiently large \(X\).
There are therefore at most six possible \(w\) per
\(s\). By the little-oh estimate of Lemma~\ref{lem:count93}
up to \(M_s\ll_e X^3\) the total is \(o_e(X)\).
This is where a bound by \(O(X)\) alone would have
left an error depending on \(e\).
Lemma~\ref{lem:collision93} completes the proof.
\end{proof}

\section[One of three conjugate directions]{Selecting one of three conjugate directions}
\label{sec:choose93}

\begin{lemma}\label{lem:list93}
At a finite \(P\) both lists in Section~\ref{sec:dense93}
are finite and computable. At \(P=\varnothing\) the
full list is empty for all effectively sufficiently large \(B\).
If \(\#P\) is bounded and \(p\le X\) on \(P\),
representatives of the first list can be chosen with
absolute logarithmic heights at most \(X^{o(1)}\).
\end{lemma}
\begin{proof}
In \(LK\) the forms \(a+b\theta_i\), with \(\theta_i\)
the three conjugates, are units outside \(P\) and the
fixed primes of the representatives \(\mathfrak c\).
A linear relation with fixed nonzero coefficients connects
them. Divide through by one term, including its coefficient.
This gives a unit equation \(z+(1-z)=1\) with \(z\)
an invertible fractional linear function of the direction,
after enlarging the fixed support by the coefficient primes.
The effective unit bound~\cite{GY36} gives enumeration.
Lemma~\ref{lem:twounits88} gives the height estimate for
\(z\), hence for the projective point. For individual
bounds reduce the logarithms of \(\max(|\sigma a|,|\sigma b|)\),
with their mean subtracted, modulo the unit lattice of \(L\).
The mean differs from the projective height by
\(h^{-1}\log N\mathfrak c\).

For an attached \(s\), \eqref{eq:pass93} gives \(b-sa\ne0\)
since \(r-s\) has order exactly \(k\operatorname{ord}(s)\)
above three. The denominator of \(b-sa\) divides
\(\mathfrak d_s\) and its numerator is divisible by
\(\mathfrak m_s^k\). Thus
\begin{equation}\label{eq:mass93}
   M_s^{k-1}\le\prod_\sigma\big(|\sigma a|+|\sigma b|/3\big).
\end{equation}
Apply Lemma~\ref{lem:count93}. The directions at empty
support are independent of \(B\), whereas \(M_s\gg_L B^h\).
\end{proof}

\begin{lemma}\label{lem:plane93}
Fix \(P\). Among primes \(p\in D\) up to \(X\), at most
\(X^{2/3+o(1)}\) enlarge the first list.
Among positive pairs \(a,b\ll X\) with \(F(a,b)=p\in D\)
outside \(P\), at most \(X^{1+o(1)}\) give a new direction
outside
\begin{equation}\label{eq:orbit93}
             [a:b],\qquad [a-b:a],\qquad [-b:a-b].
\end{equation}
\end{lemma}
\begin{proof}
At a new prime \(p\) the three primes of \(K\)
remain prime in \(LK\) since \(p\) is inert in \(L\).
For a new direction \([a':b']\) exactly one of the
three divides \(a'+b'\theta\). Two would force both
coordinates to vanish above \(p\), by distinctness of
the reduced roots in the common residue field of \(L\).
The chosen ideal representatives exclude this.
The class number of \(K\) is one by the Minkowski bound
\(6\sqrt{49}/27<2\). A generator \(\pi\in K\) can
be balanced to have conjugates \(O(X^{1/3})\) in the
first assertion. In the second use one of
\[
       a+b\theta,\qquad (a-b)+a\theta,\qquad
                         -b+(a-b)\theta .
\]
Indeed the conjugation \(\theta\mapsto-1/(1+\theta)\)
followed by multiplication by the unit \(1+\theta\)
effects the indicated transformation.

We have \(a'+b'\theta=\xi\pi^j\), \(j\ge1\), where
\(\xi\) is a unit outside the old and fixed places.
Lemma~\ref{lem:list93}, with cutoff \(O(X^3)\) if
necessary, bounds \(j\) and the logarithmic height of
\(\xi\) by \(X^{o(1)}\). For \(j\) use the valuation at
the new place. There are \(X^{o(1)}\) choices by the
fixed unit lattice. Extract the coefficient of \(\theta^2\)
over \(L\). On the three integral basis coordinates of
\(\pi\) this is a nonzero polynomial of degree \(j\),
since the differential of \(z\mapsto\xi z^j\) at one
is invertible and an integral basis of \(K\) is a basis
of \(LK\) over \(L\). Its zeros in the box number
\(O(jX^{2/3})\) by the polynomial grid bound.

In the second assertion, after the indicated invertible
change of \(a,b\), the polynomial vanishes identically
only if \(j=1\) and \(\xi\in L^\times\). Indeed the
first two coefficients require
\(\xi,\xi\theta\in L+L\theta\), hence \(\xi\in L\).
For \(j\ge2\) the next coefficient is then nonzero.
The identities give exactly \eqref{eq:orbit93}.
The remaining polynomials have \(O(jX)\) grid zeros.
\end{proof}

\begin{lemma}\label{lem:pick93}
For every isolated integer \(m=T(e,w)\) and every fixed
\(P\), arbitrarily large primes of \(D\) can be adjoined
so that the full list gains just one entry. It is at
\(m\) with the first direction of \eqref{eq:orbit93},
\(a,b>0\), \(F(a,b)=p\), \(b/a\) arbitrarily close to four.
\end{lemma}
\begin{proof}
Choose a large integer \(L_0\) exceeding \(m,q\), all
deleted primes and all members of \(P\). Use the step
\[
   M:=3m^k\cdot4
             \prod_{\substack{3<l\le L_0,\ l\nmid m\\l\ {\rm prime}}}l .
\]
Prescribe \((a,b)\equiv(1,m-m^k)\bmod 3m^k\)
and \((a,b)\equiv(0,-1)\bmod4\).
At \(q\) prescribe \(F(a,b)=\gamma\bmod q\),
with \(b\ne0\bmod q\). This is possible by the Hasse
bound on the smooth projective cubic \(F(a,b)=\gamma z^3\),
since \(q+1-2\sqrt q>6\) and \(bz=0\) accounts for
at most six points. At the remaining primes of the
step take \((0,1)\). These choices give a unit norm
at every prime of the step, and \(b\) is a unit at
each prime up to \(L_0\) not dividing \(m\).

Use a translated box
\[
 a=a_0+M u_1,\qquad b=b_0+M(3u_1+u_2),\qquad
 X<u_i\le X+H,\quad H=X(\log X)^{-c_1}.
\]
The theorem of Heath-Brown and Moroz~\cite[Theorem~2]{HBM91}
gives \(\gg H^2/\log X\) distinct prime values, for
the exponent \(c_1>0\) there. The basis elements
\(1+3\theta,\theta\) generate the unit ideal, their
sum has norm \(F(1,4)=29>0\), and the step and
translation have no common prime ideal divisor.
There is no fixed prime divisor off the step by the
invertible change of variables. The lower constant can
be taken independent of \(L_0\). In formulas (2.32)--(2.36)
and (3.1) of that paper the factor \(1-\Gamma(l)\)
is unchanged off the step and becomes one on it,
while the extra factors there are \((1-l^{-2})^{-1}\).
Only the threshold in \(X\) needs to vary.
Each large prime value splits in \(K\), since the
primitive pair gives a root modulo the prime.
It is therefore in \(D\).

Discard \(O_M(X^{1+o(1)})\) pairs by Lemma~\ref{lem:plane93}.
Of the three possible directions, the last two in
\eqref{eq:orbit93} cannot pass \eqref{eq:pass93} at
any parameter. Modulo three the pairs are respectively
\((1,0),(1,1),(0,1)\), and the test requires the first
direction modulo three. The first passes at \(m\).

Suppose the same direction passes at \(s\in\mathcal V\).
At every place of \(\mathfrak m_s\) the order of \(b\)
equals that of \(\mathfrak m_s\) by primitivity and
\eqref{eq:pass93}. Likewise at every divisor of \(m\).
If \(\mathfrak m_s\mid(m)\), subtract the congruences
modulo \(\mathfrak m_s^k\) to obtain \(s=m\) by isolation.
Otherwise take the nontrivial part \(\mathfrak r\)
of \(\mathfrak m_s\) prime to \((m)\).
Every underlying prime exceeds \(L_0\). With \(R_0\)
the positive generator of \(\mathfrak r\cap\Z\), we have
\[
 R_0^h\ge N\mathfrak r\ge M_s/m^h,\qquad
 b\equiv s a\bmod\mathfrak r^k,\qquad
 M_s\ll_M X^{h/(k-1)}=X^{1/2}.
\]
The last bound is \eqref{eq:mass93}. For fixed \(u_1\)
the congruence selects at most one class of \(u_2\)
modulo \(R_0^k\), since \(M\) is a unit there and
all underlying primes are unramified. The condition is
periodic in both variables modulo \(R_0^k\).

For \(M_s>(\log X)^2\) the elementary count is
\[
 \ll H^2 m^k\sum_{M_s>(\log X)^2} M_s^{-k/h}
                       +O_M(HX^{1/6})
                       =o_M(H^2/\log X)
\]
by Lemma~\ref{lem:count93}. For smaller \(M_s\) put
\(J_0:=R_0^k\le(\log X)^{2k}\). There are at most \(J_0\)
allowed pairs of residues modulo \(J_0\).
Use the upper sieve in Appendix~\ref{app:sieve93}.
For clarity, the proportion \(g(l)\) of zeros of the
new form modulo \(l>7\) is
\[
        g(l)=(1+(l-1)\nu_l)/l^2,\qquad
 \nu_l=\begin{cases}3&l\equiv\pm1\bmod7,\\0&\text{otherwise}.\end{cases}
\]
Thus \(\prod_{l\le y}(1-g(l))\asymp1/\log y\)
by Mertens' theorem in progressions, including the fixed
small factors. For squarefree \(j\) prime to \(MJ_0\)
the zero count in \(A_0\le J_0\) allowed classes is
\[
       A_0 H^2g(j)/J_0^2+O(Hj+J_0j^2).
\]
This follows by counting \(A_0j^2g(j)\) pairs of
residues modulo \(J_0j\). With the same squared weights
of level \(X^{1/40}\) the bound at this \(s\) is
\[
       \ll \frac{H^2\log L_0}{R_0^{k-1}\log X}
                   +O(HX^{8/40}+J_0 X^{10/40}).
\]
Indeed removing the primes of \(R_0\) costs at most
\(R_0\) in the reciprocal sieve mass. The errors sum
to \(o_M(H^2/\log X)\). The leading terms sum to at most
\[
       O_L\left(\frac{H^2}{\log X}m^{k-1}\log L_0
                           \sum_{M_s>L_0} M_s^{-2}\right).
\]
Here \(s\) ranges over the fixed set \(\mathcal V\).
The multiplier of \(H^2/\log X\) tends to zero
by Lemma~\ref{lem:count93}. Choose \(L_0\) first,
then \(X\). Arbitrarily large primes remain.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:dense93}]
Fix \(B\) satisfying Lemmas~\ref{lem:list93}
and~\ref{lem:isolated93}, the latter with
\(\varepsilon=1/2\). At each integer input \(e\) take
\(w_{e,j}\) to be the \((j+1)\)-st positive integer
giving an isolated parameter. This computation does
not use membership in \(W\). Start with \(P=\varnothing\).
Whenever a pair first appears, adjoin a prime from
Lemma~\ref{lem:pick93} for its parameter. Search over
positive pairs, testing the full lists for equality
with the old list enlarged by exactly the required
entry. Require \(p>m\), \(3.9<b/a<4.1\) and
\(p>a^3\), possible by the box in the proof. At each
stage also adjoin an auxiliary prime of \(D\) leaving
the first list unchanged, possible by the prime number
theorem in progressions and Lemma~\ref{lem:plane93}.
Interleave one simulation step per stage, handling
any finite output from the step. Choose all primes
strictly increasing with the \(j\)-th prime above
\(2^{j^2}\). The union \(S\) is infinite, recursive
and of density zero. Larger computable growth cutoffs
may be imposed.

Every solution over the largest ring has its arguments
and coordinates supported at a finite subset of \(S\)
together with primes of \(I\). Thus it appears in a
full list, and every entry in any full list is a
designated one. The parameters have unique preimages
even on \(A^2\). Conversely \eqref{eq:dir93} at a
designated direction gives rational coordinates integral
outside \(p\), by the local calculation with \(P=\{p\}\).
The same calculation works above \(I\) since \(m\) is
an integer with no prime divisor there. Both coordinates
have order \(-1\) above \(p\) since \(p\nmid 3mab\).
In particular they lie in the smallest ring.
They are positive. Indeed \(0<y<1\), \(0<x<5\), and
the coefficients of \(P_k\) start with \(1,1,3\)
and continue by \(c_j=c_{j-1}+2c_{j-2}-c_{j-3}\),
so are nondecreasing. Thus \(mP_k(m)\ge3m^k\).
Finally the degree in \(m\) of \(C\) is at most \(2k\)
and the degree in \(Y,Z\) at most three. The term
\(-m^{2k}Y^3\) gives equality in the witness degree
\(12k+3=24h+15\) after substitution.
\end{proof}

\section[Lower degrees and normalisation]{Lower degrees and a smooth model with the same counts}
\label{sec:small93}

The preceding argument uses a sextic to allow every
unramified inert prime of \(K\) outside a finite set.
We can use a quadratic if we restrict the additional
primes to those which are also inert in \(\Q(\mathrm i)\).

\begin{theorem}\label{th:small93}
Theorem~\ref{th:dense93} holds with \(I\) replaced
by \(I':=\{p\in I:p\equiv3\bmod4\}\), of relative
density \(1/3\), and witness degree \(8h+7\).
In particular over the rational ground field the degree
is \(15\). Use \eqref{eq:cubic93} with the new parameter
\begin{equation}\label{eq:small93}
 u:=(ce+1)^{4h}+c^{4h},\qquad v:=cw+6q,\qquad
                       T(e,w):=3B(u^2+v^2).
\end{equation}
The construction of \(S\) is made for this equation.
\end{theorem}
\begin{proof}
Every residue degree in \(L\) is odd, so \(-1\) is
a nonsquare above \(I'\cup D\). Thus \(u\) is a unit
on integral arguments there, and the outer sum has no
cancellation at its smallest order. In \eqref{eq:orders93}
the factors \(6,12h\) become \(2,4h\). Above \(2,3,q\)
the pair \((u,v)\) is \((1,0)\) in the residue field.
All congruences of Section~\ref{sec:dense93} follow.

In Lemma~\ref{lem:count93} take
\(\mathfrak d=\operatorname{lcm}(\mathfrak b_e^{4h},\mathfrak b_w)\)
and \(X=c_L(U/B^h)^{1/2}\). The estimate for each
block after division by \(X^2\) now uses
\(\sum_{\mathfrak b}(N\mathfrak b)^{1-4h}\) and
\((1+j)^h2^{-3j/4}\), both summable. Thus the count
is \(O_L(U/B^h)\) effectively and \(o_L(U)\).
In Lemma~\ref{lem:collision93}, \(e'\) has
\(O_e(X^{1/4})\) choices. On a line we would have
\(c\sigma w'+6q=\pm(cw+6q)\) and
\((\sigma u')^2=u^2\). Positivity and the even powers
give \(e'=e\) as before. A negative sign would give
a conjugate of \(w'\) equal to \(-w-2/7\), impossible
for an algebraic integer. The nonlinear components
give \(O_e(X^{1/4+2/3})=o_e(X)\) exceptions.

For the isolation lemma we now have \(M_s\ll_e X\).
The local bound is
\[
            2^{\omega(\rho)}
              \left(7B^{1/2}X/\rho^{k/2}+1\right).
\]
Using \(\delta=1/(4h)\), the dyadic main term divided
by \(X\) is \(O_L(B^{1/2-h}U^{-1/(4h)})\).
Use the endpoint estimate up to \(X^{1-\eta}\) with
\(2h/k<1-\eta<1\), taking the divisor bound exponent
\(\nu>0\) with \((1-\eta)(1+\nu)<1\).
Beyond it spacing permits only two \(w\) per parameter,
and the count is \(o_e(X)\).
The prime selection proof keeps the same \(k\).
Its elementary error is now \(O_M(HX^{1/2})\).
The large-parameter tail starts at \((\log X)^2\)
and is \(O_L((\log X)^{-2(k/h-1)})\) before the factor
\(H^2m^k\), by the new linear counting bound.
The small-parameter tail uses
\(\sum_{M_s>L_0} M_s^{-2}\ll_L L_0^{-1}\).
Both estimates suffice. The final degree is \(4k+3\).
\end{proof}

\begin{theorem}\label{th:smooth93}
For either construction, one further witness gives a
smooth geometrically integral system over \(L\) with
the same counts over all the indicated rings.
At a fixed admissible integer parameter \(m=T(e,w)\)
the system is a curve. At fixed \(e\in R\), with \(w\)
variable, it is a surface. Neither becomes a smooth
affine hypersurface over \(L\) after multiplication by
any affine space. The sum of squares gives a single
equation preserving the point counts, of witness degree
\(24h+16\) in Theorem~\ref{th:dense93} and \(8h+8\)
in Theorem~\ref{th:small93}. Smoothness is asserted
for the system.
\end{theorem}
\begin{proof}
Let \(z_0\) be the remainder of \(m^2P_k(m)\) modulo
\(m^k\) as a polynomial in \(m\). Put
\(z:=z_0-m^k V\), \(d:=1-y+x+2z\).
Take the three equations
\begin{equation}\label{eq:minor93}
      (yz-x^2)/m^k=0,\qquad (yd-xz)/m^k=0,\qquad
                        (xd-z^2)/m^k=0.
\end{equation}
These are integer polynomials since modulo \(m^k\)
we have \((y,x,z,d)\equiv P_k(m)(1,m,m^2,m^3)\).
Over \(m\ne0\) they describe the twisted cubic in
the chart \(y-x-2z+d=1\). The parameterisation is
\[
        (y,x,z,d)=\frac{(a^3,a^2b,ab^2,b^3)}{F(a,b)} .
\]
Its inverse is \([y:x]\) or \([z:d]\), since \(y,d\)
cannot vanish together. Projection gives the original
equation. More precisely, writing \(A_1,A_2,A_3\)
for the three divided minors in order, we have
\(C=-y A_2+(2y-x)A_1\), and \(y A_3=x A_2-z A_1\).
Hence on \(y\ne0\) we can solve \(A_1=0\) for \(V\)
and projection is an isomorphism onto \(C=0\).
All ring points have \(y\ne0\) in \(L\).
At a designated point \(z=yr^2\equiv z_0\bmod m^k\)
at the divisors of \(m\), and \(z\) has the single
denominator \(p\). Thus \(V\) has the same reduced
denominator. It is positive since \(z_0\ge m^2\)
and \(z=(b/a)^2/F(1,b/a)<1\) on the chosen interval.

Over \(m=0\) we have \(y=1\) and \(C_Y=-1\).
These fibres are affine lines and all points there
are smooth of dimension two on the surface, by the
isomorphism on \(y\ne0\). Over \(m\ne0\) the system
is a product with \(\mathbb P^1_L\) minus the degree-three
point cut out by \(F\). This proves geometric integrality
and smoothness, since no extra component can lie over
\(m=0\). Projection is finite by the monic equation for
\(V\) over \(m\ne0\) from \(xd-z^2=0\), and the
isomorphism on the other chart. It is birational,
hence gives the normalisation. For the original surface,
the same argument over \(m=0\) and the product with
the cuspidal curve elsewhere give geometric integrality.

A canonical divisor of \(\mathbb P^1_L\) has degree
\(-2\), so cannot be supported on the omitted point
of degree three. The canonical bundle thus remains
nontrivial on this affine curve, and on the surface
by restriction to a product fibre at an \(L\)-rational
\(w\) with \(m\ne0\). It stays nontrivial after a product
with affine space by restriction to a constant section.
Adjunction excludes smooth affine hypersurfaces.

Each divided minor has \(m\)-degree at most \(k\) and
degree at most two in \(Y,Z,V\). The term \(m^k YV\)
in \(A_1\) attains both bounds. Summing the squares
preserves the points since \(L\) is totally real, and
preserves twice the largest degree by the same property.
This gives \(12k+4\) or \(4k+4\), as asserted.
\end{proof}

\begin{example}\label{ex:small93}
For the coordinate identities take \(k=3,m=3\),
\(a=481,b=1902\). Here \(b\equiv a(3-27)\bmod81\)
and \(p=F(a,b)=3071783779\) is prime by trial division.
The local translations use \(P_3(3)=31\), \(z_0=9\).
The three coordinates are
\[
       (Y,Z,V)=\frac1p(3522741204,2497502232,959480981).
\]
These data test the formulas below the parameter cutoff.
No inclusion of this particular \(p\) in \(S\) is required.
\end{example}

\begin{corollary}\label{cor:threshold93}
In either construction one can choose \(S\) so that
over both rational endpoint rings, with just \(S\)
or with all the indicated additional primes inverted,
the least degree of undecidability for single equations
is three and the least number of unknowns is two.
The same is true for the two corresponding localisations
of \(\mathcal O_L\).
\end{corollary}
\begin{proof}
Use a computably enumerable complete \(W\). In the auxiliary
steps visit every Frobenius conjugacy class in each finite
Galois extension of \(\Q\) compatible with \(D\) infinitely
often. Compatibility with the finite union of reduced
classes modulo \(28q\) is effective in the cyclotomic
compositum. Chebotarev supplies \(\gg X/\log X\) primes
per fixed compatible class up to \(X\), so
Lemma~\ref{lem:plane93} permits the refinement.
The same compatibility test with the union of classes
for \(D\) and \(I\), or \(D\) and \(I'\), works at the
other endpoint. Finitely many deleted or ramified primes
are tested directly. The Frobenius argument in the proof of Theorem~\ref{th:uniform89}
applies to a finite union of classes, testing
compatibility with each class in turn. Thus all single
quadratics in arbitrarily many unknowns are decidable
at these endpoints. One unknown is decidable by field
factorisation and ring membership. The binary cubic at
the computed parameters gives both upper bounds, even
with the stated local points and uniqueness promise.
No decision assertion about arbitrary intermediate rings
is needed.
\end{proof}

\section[Simultaneous counting over real fields]{Simultaneous prime denominators over real fields of even and odd degree}
\label{sec:fields94}

An imaginary quadratic norm has a zero over every residue
field of even degree at an odd prime. This prevents its use
in \eqref{eq:small93} when the new denominator is inert in
a field of even degree. We use an imaginary cyclic extension
whose degree divides none of the specified degrees. The
denominator primes and all the points will be the same
in a finite family of fields, which need not be nested.

Let \(L_1,\ldots,L_\nu\) be totally real fields of degrees
\(h_i\), let \(h=\max_i h_i\), and let \(N\) be the compositum
of their normal closures. Assume that \(N\) is unramified at
seven. Suppose we are given a reduced residue class
\(a_0\bmod m_0\), all prime factors of \(m_0\) at least
\(13\), forcing inertia in every \(L_i\) outside a specified
finite set. This means that each such rational prime stays
prime in each \(L_i\). The condition outside the ramified primes is decidable
by a finite Galois group calculation in \(N(\zeta_{m_0})\).
Use \(K,F\) of Section~\ref{sec:dense93}. Up to the finite
deletions below let
\[
 I_*=\{p:\ p\text{ is inert in }K,\quad
   3\nmid f(\mathfrak p/p)\text{ for every }
   \mathfrak p\mid p\text{ in every }L_i\}.
\]
Here \(f(\mathfrak p/p)\) denotes residue degree.
This recursive set has positive relative natural density
among primes. Indeed \(N\cap K=\Q\) by ramification,
and one can require splitting in \(N\).
If \(3\nmid[N:\Q]\) the density is \(2/3\).

\begin{theorem}\label{th:fields94}
Let \(r\) be the least positive even integer dividing none
of the \(h_i\), and set \(d=3r,\ k=2h+1\).
There is a fixed polynomial \(T(e,w)\in\Z[e,w]\)
of \(w\)-degree \(d\) with the following property.
For each computably enumerable \(W\subseteq\Z\times\mathbb N\)
one can effectively construct a single infinite recursive set
\(S\) of primes of density zero, disjoint from \(I_*\),
such that the point counts and the binary specialisations of
Theorem~\ref{th:dense93} hold for \eqref{eq:cubic93}
simultaneously for every \(i\) and every ring
\[
       \Z[S^{-1}]\subseteq R\subseteq
                 \mathcal O_{L_i}[(S\cup I_*)^{-1}].
\]
In particular noninteger inputs have no points, and
each designated triple consists of a positive integer
and two positive rationals with the same prime denominator.
The triple depends only on the pair in \(W\).
The witness degree is \(2dk+3\). The smooth systems
of Theorem~\ref{th:smooth93} also work simultaneously,
with witness degree \(2dk+4\) for the sum of squares.
\end{theorem}

\begin{proof}
Choose a prime \(\ell>41\) prime to \(m_0\operatorname{disc}N\)
with \(\ell\equiv1+r\bmod 2r\). The degree \(r\) subfield
\(J\) of \(\Q(\zeta_\ell)\) is totally imaginary, since
\((\ell-1)/r\) is odd. The field \(E=KJ\) is Galois of
degree \(d\). Let \(D_*\) consist of primes split in \(K\),
congruent to \(a_0\bmod m_0\) and to one fixed primitive
root modulo \(\ell\). These conditions are compatible by
the Chinese remainder theorem. We may also require
\(p\equiv3\bmod4\).

Write \(A_0\) for the product of the distinct primes dividing
\(42m_0\ell\operatorname{disc}N\), and \(c=A_0^2\).
Choose a primitive algebraic integer \(\beta\) of \(E\)
congruent to one modulo \(A_0\mathcal O_E\), with all
conjugates of positive real part, such that the second
and third centred power sums of its conjugates are nonzero.
To do so take
\[
             \beta=1+A_0(b+n\theta+\eta)
\]
with \(\eta\) an integral generator of the field \(J\).
For all sufficiently large positive integers \(n\) the
conjugates are distinct. The leading coefficients of the
two centred sums as polynomials in \(n\) are nonzero,
since the corresponding sums of the three conjugates of
\(\theta\) are \(14/3\) and \(7/9\), respectively.
Choose the integer \(b\) large last.
Define
\[
 G_*(z,u)=N_{E/\Q}(z+\beta u),\quad
 U(e)=G_*((ce+A_0)^{2h},1),\quad
 T(e,w)=3B G_*(cw,U(e)),
\]
where \(B\) is a sufficiently large power of seven.
The binary norm is positive definite since \(\beta\)
has no real conjugates. Also \(G_*(z,1)\) increases
strictly for \(z\ge0\), by pairing conjugates.

Delete from \(I_*,D_*\) the primes dividing \(A_0\),
the discriminant of \(G_*(z,1)\), the specified exceptions
and the primes under the ideal class representatives
used in Section~\ref{sec:dense93} in any \(L_i\).
At any remaining prime of \(I_*\) the Frobenius on \(K\)
stays nontrivial after raising it to any of the residue
degrees in question. At \(p\in D_*\) the Frobenius on \(J\)
has order \(r\), so its \(h_i\)-th power is nonidentity
for every \(i\). As the action on the conjugates of
\(\beta\) is regular, \(G_*\) has no projective root
in any of these residue fields. The cubic \(F\) has
none above \(I_*\). At each prime dividing \(A_0\) both
values of \(G_*\) in the definition of \(T\) are one
modulo that prime on integral inputs.

We give the estimates needed for the simultaneous choice.
Fix \(L=L_i\), write \(g=h_i\), and take
\(A=\mathcal O_L[(I_*\cup D_*)^{-1}]\).
Keep the notation \(\mathfrak m_s,\mathfrak d_s,M_s\)
for \(s=T(e,w)\) on \(A^2\). Above \(I_*\cup D_*\),
\[
 \operatorname{ord}(s)=d\min(0,2hd\operatorname{ord}(e),
                                     \operatorname{ord}(w)).
\]
The part of \(\mathfrak m_s\) above \(3\) is \((3)\),
and among the other primes dividing \(A_0\) only seven
occurs, with part \((B)\). All real conjugates of \(s\)
are \(\gg B\). Consequently the directions and tests
\eqref{eq:directions93} and \eqref{eq:pass93} remain valid,
including the exclusion of the cusp and the smooth local
points at all integer arguments.

Put \(b_*=2hd\). The number of pairs with \(M_s\le V\)
is effectively \(O((V/B^g)^{2/d})\), and is
\(o(V^{2/d})\) for fixed \(B\).
Indeed in Lemma~\ref{lem:count93} use
\(\mathfrak d=\operatorname{lcm}(\mathfrak b_e^{b_*},\mathfrak b_w)\).
Then \(\mathfrak d_s=\mathfrak d^d\) and
\[
  N\mathfrak d\prod_\sigma
       \max(1,|\sigma e|^{b_*},|\sigma w|)
                      \ll (V/B^g)^{1/d}.
\]
The supporting ideals avoid primes above rational primes
splitting completely in \(NE\), so have density zero
by the same ideal count. The summable majorants in that
proof are now \(\sum_{\mathfrak b}(N\mathfrak b)^{1-b_*}\)
and \(\sum_{j\ge0}(1+j)^g 2^{-j(1-1/b_*)}\).
The displayed bound also gives effective enumeration.

For fixed integral rational \(e\) and \(1\le w\le X\),
a second preimage \((e',w')\) is integral and there are
\(O_e(X^{g/b_*})\) choices of \(e'\).
As in Lemma~\ref{lem:collision93}, for each choice the
equations on \(w,w'\) give a curve finite over the line,
now of degree at most \(d^g\). On a linear component
write \(c\sigma w'=\epsilon cw+\lambda\).
Comparison of the leading coefficients gives
\(\epsilon^d=1\). After centring the variables the
translation vanishes by comparison in degree \(d-1\).
By Newton's identities the next two coefficients of
the centred norm are nonzero constants times \(u^2,u^3\)
respectively. Hence
\(\sigma U(e')=\epsilon U(e)\). Positivity forces
\(\epsilon=1\) and then \(\lambda=0\). Strict increase
on the nonnegative axis gives
\(\sigma e'=e\) or \(-e-2/A_0\), and the latter cannot
be an algebraic integer. The nonlinear projections in
Lemma~\ref{lem:collision93} contribute in total
\(O_e(X^{2/3+g/b_*})=o_e(X)\) exceptions.

For isolation in the sense of Definition~\ref{def:isolated93},
a distinct predecessor \(s\) of \(t=T(e,w)\) satisfies
\[
            M_s^{k-1}\ll_e X^{dg},
          \qquad M_s\ll_e X^{dg/(2h)}.
\]
Remove \((3)\) from \(\mathfrak m_s\) and let \(\rho\)
generate the contraction of the remaining ideal to \(\Z\).
All its rational prime divisors are unramified in \(L\),
including seven. The ball estimate in the proof of
Lemma~\ref{lem:isolated93} bounds the number of \(w\) per
\(s\) by
\[
   d^{\omega(\rho)}
       \left(7^{\operatorname{ord}_7(c)}
              B^{1/d} X/\rho^{k/d}+1\right).
\]
Here the leading coefficient is \(3Bc^d\), and
\(\rho^g\ge M_s/3^g\). In a block \(V\le M_s<2V\)
the first terms, divided by \(X\), sum to
\[
  \ll B^{(1-2g)/d} V^{2/d+1/(2dg)-k/(dg)}
         \le B^{(1-2g)/d} V^{-1/(2dg)} .
\]
The constant is effective and independent of \(e,B\).
For the endpoint terms choose
\(dg/k<\tau<d/2\). Up to \(M_s\le X^\tau\) their sum
is \(o(X)\), using \(d^{\omega(\rho)}\ll_\delta M_s^\delta\)
with \(\tau(2/d+\delta)<1\). Beyond this bound two distinct
values of \(t\) for the same \(s\) are spaced by at least
\(M_s^{k/g}>X^{\tau k/g}\), which exceeds the range
\(O_e(X^d)\) for large \(X\). At most \(d\) choices
remain per \(s\), yielding \(o_e(X)\) in total by the
little-oh bound up to \(M_s\ll_e X^{d/2}\).
Choosing \(B\) effectively large enough for each of the
\(\nu\) fields, with error allowance \(1/(2\nu)\) per field,
gives a decidable set of simultaneously isolated parameters
of lower density at least one half in the \(w\)-variable.

It remains to choose a common prime rather than a separate
one for each field. The argument of Lemma~\ref{lem:list93}
uses only the fixed ideal representatives, the unit bounds
\cite{GY36} and Lemma~\ref{lem:twounits88}, the order at
three and the parameter count. It therefore gives effective
finite lists in every field and empty initial full lists
for one sufficiently large \(B\). The proof of
Lemma~\ref{lem:plane93} applies since \(K\cap L_i=\Q\)
and each prime of \(D_*\) splits in \(K\) and is inert in
\(L_i\). In particular all three primes in \(K\) above it
remain prime in \(K L_i\). A finite union preserves both
exception estimates of that lemma.

In the proof of Lemma~\ref{lem:pick93}, fix a simultaneously
isolated \(m\). In the step \(M\) include the full powers
of the primes in \(m_0\ell\), which are prime to \(m\).
Prescribe \(F(a,b)\equiv a_0\bmod m_0\) and a fixed
primitive root modulo \(\ell\), with \(b\) a unit there.
At each of these primes \(l\) the Hasse bound
\(l+1-2\sqrt l>6\) gives the required point, and the
identity \(aF_a+bF_b=3F\) permits lifting. Keep the
prescriptions modulo \(3m^k\), modulo four, and at all
other primes. The box and prime lower bound from
\cite[Theorem~2]{HBM91} used in Lemma~\ref{lem:pick93}
are unchanged. The two unwanted conjugates are excluded
modulo three in every field.

For each field an additional attached value \(s\ne m\)
again has an ideal part prime to \(m\), with all underlying
primes above the cutoff \(L_0\). Its contraction \(R_0\)
satisfies \(R_0^g\ge M_s/m^g\). Formula~\eqref{eq:mass93}
now gives \(M_s\ll_M X^{g/(2h)}\). For
\(M_s>(\log X)^2\) the elementary count in that lemma
therefore costs, with its box length denoted by \(H\),
\[
  O_M\left(H^2(\log X)^{-2(k/g-2/d)}
                  + H X^{g/(hd)}\right)=o_M(H^2/\log X).
\]
For \(M_s\le(\log X)^2\) the same upper sieve applies
since the residues still give at most one second class
per first class modulo \(R_0^k\). The main loss relative
to \(H^2/\log X\) is
\[
 \ll m^{k-1}\log L_0\sum_{M_s>L_0} M_s^{-(k-1)/g}
 \ll m^{k-1}\log L_0\,L_0^{2/d-2}.
\]
The errors sum to \(o_M(H^2/\log X)\) since only
polylogarithmically many \(s\) enter this range. Sum over
the finite family before choosing \(L_0\) and then \(X\).
This proves simultaneous selection.

Finally perform the recursion of Theorem~\ref{th:dense93}
with the common isolated parameters and all finite lists.
Auxiliary primes leaving every first list unchanged exist
by the positive density of \(D_*\) and the first estimate
of Lemma~\ref{lem:plane93}. The designated directions give
the identical rational points by \eqref{eq:dir93}. All
other points are excluded in the largest ring for each
field. The minors \eqref{eq:minor93} and their geometric
proof apply since \(F\) remains irreducible and all fields
are real. The degrees follow by substitution of a polynomial
of \(w\)-degree \(d\).
\end{proof}

\begin{example}\label{ex:fields94}
One family consists of any finite list of real quadratic
fields with distinct prime discriminants greater than \(13\).
Simultaneous quadratic nonresidues prescribe the progression.
Here \(d=12\). A non-Galois example with \(d=18\) is
\[
                  L=\Q\big(\sqrt{25+4\sqrt{17}}\big).
\]
Both conjugate radicands are positive, and their product
is the prime \(353\). Their square classes over
\(\Q(\sqrt{17})\) are independent, since neither has square
norm and their product is not a square there. Thus the
normal closure has degree eight. Only \(17,353\) can
ramify. At two use the integral polynomials
\(X^2-X+(1-\alpha)/4\) with odd discriminants
\(\alpha=25\pm4\sqrt{17}\). At rational primes where
both \(17\) and \(353\) are nonsquares, the first step is
inert, and a radicand in the resulting quadratic residue
field has nonsquare norm \(353\). This forces inertia
in the second step. For example a simultaneous counting
construction also covers this quartic and any finite list
of the preceding quadratic fields, by the same prescriptions.
The density of the additional primes is still \(2/3\).

For a small residue check take the quartic and
\(\Q(\sqrt{17})\), with \(r=6\) and \(\ell=43\).
The prime \(2927\) is \(3\bmod4\), \(1\bmod7\),
and \(3\bmod43\), a primitive root modulo \(43\).
The residues of \(17\) and \(353\) in \(\mathbb F_{2927}\)
are nonsquares. These checks concern the splitting
conditions alone. They do not assert that this prime
codes any particular element of \(W\).
\end{example}

\subsection{Limits of the local exclusion argument}

\begin{proposition}\label{prop:fields94}
Suppose a set of additional primes is required to admit
no projective root of a fixed nonzero rational binary
cubic over any residue field of a given number field.
Its upper relative density is at most \(2/3\).

For the cubic \(F\), suppose all but a relative density
zero subset of the inert primes of \(K\) are used.
Let \(P(w)\in\Q[w]\) be nonconstant and positive for
large \(|w|\). Suppose \(P\) has no residue root at the
additional primes and also at infinitely many rational
primes split in \(K\) and inert in a totally real field
of degree \(g\), where the test at these latter primes is
in the degree \(g\) residue field. If \(3\nmid g\), then
\[
 \deg P\ \ge\
 \begin{cases}
      6 & g\text{ odd},\\
      12 & g\equiv2\bmod4,\\
      18 & 4\mid g .
 \end{cases}
\]
Thus for a single field with normal closure of degree
prime to three, the \(w\)-degree in Theorem~\ref{th:fields94}
is minimal under these local requirements.
\end{proposition}
\begin{proof}
On the distinct geometric roots of a binary cubic the
average number of fixed points of a Galois element is
the number of orbits, at least one. Each element fixes
at most three points. Chebotarev therefore gives rational
residue roots at a set of primes of density at least
\(1/3\), and such roots persist in every residue extension.

For the second claim take any root \(\xi\) of \(P\).
If \(K\not\subseteq\Q(\xi)\), some element of the Galois
group of the joint splitting field fixes \(\xi\) but acts
nontrivially on \(K\). Its Frobenius class gives a positive
density of inert primes with a rational residue root, a
contradiction. Thus over \(K\) all rational irreducible
factors break into three conjugate factors of equal degree.
In particular \(\deg P=3n\) with \(n\) even by positivity.
At any sufficiently large prime in the second set, take
one factor over \(K\) from each rational irreducible
factor with its multiplicity. Reduction at a prime of
\(K\) gives a polynomial of degree \(n\) over \(\mathbb F_p\).
No irreducible factor of the reduction can have degree
dividing \(g\). For \(2\mid g\) this excludes \(n=2\).
For \(4\mid g\) the partitions of four all have a part
of size one, two or four, excluding \(n=4\) as well.
These bounds are attained by the stated choices of \(r\).
\end{proof}

The density bound concerns primes discarded from the
direction tests by local root exclusion. It does not
bound the density of arbitrary localisations admitting
exact counts by another method.

\begin{corollary}\label{cor:fields94}
If every \(h_i\) is odd, the same simultaneous conclusion
holds with \(w\)-degree two and witness degree \(8h+7\)
on restricting \(I_*\) to primes \(3\bmod4\) for which
all the residue degrees in question are odd. This set has
positive density even when one of the \(h_i\) is a multiple
of three. If one \(h_i\) is even, no quadratic polynomial
in \(w\) at a fixed ordinary integer input, with rational
coefficients and nonzero leading coefficient, can have
the required absence of roots at infinitely many primes
inert in \(L_i\).
\end{corollary}
\begin{proof}
In the odd case impose \(p\equiv3\bmod4\) also on \(D_*\).
For positivity of the new density take primes split in
\(N\), inert in \(K\) and inert in \(\Q(\mathrm i)\).
The first two conditions are independent by ramification
and the third is independent of both because \(NK\) is
totally real. Use
\[
 u=(ce+1)^{4h}+c^{4h},\qquad v=cw+A_0,\qquad
 T=3B(u^2+v^2).
\]
At all permitted residue fields \(-1\) is a nonsquare,
and at primes dividing \(A_0\) we have \((u,v)=(1,0)\)
on reduction. The proof of Theorem~\ref{th:fields94}
now has \(d=2\), \(b_*=4h\). On a linear collision
component, positivity forces \(\sigma u'=u\). The negative
sign for \(v\) would give \(\sigma w'=-w-2/A_0\),
and the negative sign for \(ce+1\) would give
\(\sigma e'=-e-2/c\). Neither is integral.
The nonlinear exception exponent is at most
\(2/3+1/4<1\). All the summations remain valid since
\(b_*\ge4\), \(g/k<1/2\), and
\(2(k/g-2/d)>1\). This proves the claimed transfer.
For instance for the degree-three subfield of
\(\Q(\zeta_{13})\) the additional set has density
\(1/9\), since its primes must split in this subfield.

In the even case every quadratic over \(\mathbb F_p\)
splits over \(\mathbb F_{p^{h_i}}\). Only the finite set
of primes of bad reduction could escape the argument.
This rules out the stated local requirement alone.
\end{proof}

\section[Seven degrees in three witnesses]{A Gaussian divisor and a ternary equation of degree seven}
\label{sec:gauss94}

The congruence in \eqref{eq:pass93} uses a power of a
parameter. We replace it by divisibility in \(\Z[\mathrm i]\).
One divisor will depend on the two arguments and another
integer will specify the direction of a point on the cubic.
Using a primitive Gaussian integer lets us recognise a divisor
of large norm from the imaginary part of its complementary
factor. This lowers the degree in the witnesses. We will
allow fewer extra denominators than in Theorem~\ref{th:small93}.

Use \(h=1\) and the sets \(I',D\) of Theorem~\ref{th:small93}.
Let \(c_1>0\) be the fixed box exponent in
Lemma~\ref{lem:pick93}. Fix an integer \(A_*>12+2c_1\).
Take a recursive \(J\subset I'\) with a given finite upper
bound for
\begin{equation}\label{eq:primes94g}
              \sum_{p\in J}\frac{(\log(2p))^{A_*}}p .
\end{equation}
One can take \(J=\varnothing\). For a larger example,
take the first \(\lfloor 2^j/j^{A_*+3}\rfloor\) available
primes of \(I'\) in \([2^j,2^{j+1})\) for \(j\ge 2\),
taking all if there are fewer. Comparison with
\(\sum j^{-3}\) gives the bound. By the prime number
theorem in progressions this gives
\(\#\{p\in J:p\le x\}\asymp x/(\log x)^{A_*+3}\).

\begin{definition}\label{def:gauss94}
Put \(c=2\cdot3\cdot7\cdot13q\), and let \(U\) be a
sufficiently large power of \(c\). Define
\[
\begin{aligned}
 u&=U((ce+1)^4+c^4), & v&=1+cuw, & H&=v^2+u^2,\\
 R&=-u-cwv, & y_0&=(3+2R+10H)/13,
              &x_0&=(3R-2+2H)/13 .
\end{aligned}
\]
With \(y=y_0-3HY,\ x=x_0-3HZ\), put
\begin{equation}\label{eq:seven94}
      \mathcal C(e,w,Y,Z)=\frac{F(y,x)-y^2}{3H}.
\end{equation}
\end{definition}

Indeed \(R\equiv0,\ H\equiv1\bmod 39\) coefficientwise,
so \(y_0,x_0\) have integral coefficients and reduce to
\(1,0\) modulo three. In the polynomial ring
\(uR=v-H\), and \(u\) is invertible modulo \(H\)
since \(H\equiv1\bmod u\). Thus \(R^2=-1\bmod H\).
Modulo \(H\) over \(\Q\),
\[
 F(1,R)=3-2R,\qquad y_0F(1,R)=1,\qquad x_0=R y_0 .
\]
The polynomial \(H\) is primitive since its coefficient
of \(w^0\) is \(1+u^2\) and that of \(w^2\) is \(c^2u^2\),
with \(u\equiv0\bmod c\).
Gauss's lemma gives \(\mathcal C\in\Z[e,w,Y,Z]\).
Its degree in \(w,Y,Z\) is seven, by the term
\(-9H^2Y^3\) and the quadratic degrees in \(w\) before
substitution. For each fixed \(e\) the surface is
geometrically integral. Away from \(H=0\) it is the product
with the integral cuspidal cubic. Over \(H=0\), \(y_0\ne0\)
and the equation is affine linear in the last two variables
with nonzero gradient by smoothness of the cubic there.
Thus no vertical factor occurs.

\begin{theorem}\label{th:gauss94}
For every computably enumerable \(W\subseteq\Z\times\mathbb N\)
one can effectively choose an infinite recursive set
\(S\subset D\) of density zero such that for every ring
\[
       \Z[S^{-1}]\subseteq A\subseteq\Z[(S\cup J)^{-1}]
\]
and every \(e\in A\), the points of \(\mathcal C=0\)
in \(A^3\) are in bijection with \(W_e\).
Here \(W_e=\varnothing\) for \(e\notin\Z\).
Every point has \(w\) a positive integer and \(Y,Z\)
positive rationals with the same reduced prime denominator
in \(S\). Distinct pairs in \(W\) use distinct primes.
The choice of \(U\) is independent of \(W\).

There is a computable assignment \((e,j)\mapsto w_{e,j}\)
for all integer inputs and natural indices, independent
of membership in \(W\), for which the corresponding binary
equation has one point exactly at pairs in \(W\), and
none elsewhere. At every fixed integer pair \((e,w)\)
the binary equation has at most one point over \(A\)
and smooth points over \(\mathbb R\) and every \(\Z_l\).
\end{theorem}

\subsection{Primitive divisors and the point test}

Let \(P\subset D\) be finite and consider arguments in
\(\Z[(P\cup J)^{-1}]\). Write \(e=E/d,\ w=L/f\)
in lowest terms with positive denominators.
Use the integers
\begin{equation}\label{eq:gaussian94}
 B=U((cE+d)^4+c^4d^4),\quad
 \lambda=d^4 f+c B L+\mathrm i B f,\quad N_\lambda=|\lambda|^2 .
\end{equation}
The Gaussian integer \(\lambda=d^4 f(v+\mathrm i u)\)
is primitive. In fact \(B\) is prime to \(d f\), since
\(-1\) is a nonsquare at every allowed prime, and a
prime dividing \(d\) cannot divide \(cE\). Reducing
the real part modulo \(B\) and modulo \(f\) proves
primitivity. The norm is prime to all allowed primes,
since these are inert in \(\Q(\mathrm i)\), and prime
to \(c\) since \(d f\) is. The imaginary part \(B f\)
is invertible modulo \(N_\lambda\).
Distinct argument pairs give distinct \(\lambda\).
Indeed the part of \(B f\) supported on \(P\cup J\)
recovers \(f\), hence \(B\). The real part modulo \(c B\)
recovers \(d^4\bmod c B\), since \(f\) is a unit there,
and \(0<d^4<cB\). It now recovers \(L\).
The fourth power in \(B\) determines \(cE+d\) up to sign,
and the negative alternative would require \(c\mid2d\).
This proves the assertion.

For each primitive rational direction \([a:b]\), \(a\ne0\),
use the representative with \(a>0\). It gives a point at
the two arguments if and only if
\begin{equation}\label{eq:pass94g}
 \begin{gathered}
 F(a,b)\text{ has all its prime divisors in }P,\qquad
               3\mid b,\qquad \lambda\mid b+\mathrm i a .
 \end{gathered}
\end{equation}
Indeed the cusp is excluded by \(y\equiv1\bmod3\).
As in \eqref{eq:dir93} use \(y=a^3/F(a,b)\),
\(x=a^2 b/F(a,b)\). The norm support condition follows
from primitivity and the absence of projective zeros of
\(F\) at \(J\). At three the translated coordinates impose
exactly \(3\mid b\). At \(N_\lambda\) they impose
\(b\equiv Ra\bmod N_\lambda\), with denominators read as
units. Multiplication by the imaginary part shows this
is equivalent to Gaussian divisibility, since
\(R\equiv\operatorname{Re}(\lambda)/\operatorname{Im}(\lambda)\)
there. In the converse direction the congruence makes
\(a\) a unit at the norm by primitivity, so the displayed
identities for \(y_0,x_0\) recover both translated
congruences. This proves the equivalence. At integer
arguments the local test at primes of \(3H\) can be met
by taking the direction of slope \(R\), using \(R\equiv0\bmod3\).
At all other places take slope zero. The Jacobian in \(Y,Z\)
is the negative gradient of the original affine equation,
so the points are smooth also on reduction at the finite places.

The first list of Section~\ref{sec:choose93} is finite
and computable by Lemma~\ref{lem:list93}. For the full list
attach the pairs passing \eqref{eq:pass94g}. This is an
effective finite operation since
\[
           U c^4 d^4 f\le B f\le |\lambda|\le |b+\mathrm i a|.
\]
The real and imaginary parts then bound \(E,L\).
Take \(U\) large enough to make the initial full list empty
when \(P=\varnothing\). A new prime larger than all lengths
\(|b+\mathrm i a|\) of the old first list cannot add any
arguments to its directions.

\subsection{Choosing an argument before the enumeration}

In every search below require the \(j\)-th added prime to
exceed \(2^{j^2}\) for \(j\ge1\), increasing this lower
bound when necessary. In particular \eqref{eq:primes94g}
holds with a uniform computable bound for \(P\cup J\).
Let \(\mathcal D\) consist of the positive integers supported
on this union. Throughout put \(L_0(t)=\log(2+t)\).
Then, uniformly,
\begin{equation}\label{eq:sparse94}
 \sum_{f\in\mathcal D}\frac{L_0(f)^{A_*}}f\ll1,\qquad
       \#\{f\in\mathcal D:f\le T\}\ll T/L_0(T)^{A_*}
                       \quad(T\ge1).
\end{equation}
Indeed expand the Euler product for \(\sum f^{-1}\).
For the moment of order \(A_*\) differentiate the finite products
of \((1-p^{-1+t})^{-1}\) at \(t=0\).
For each \(1\le j\le A_*\) the logarithmic derivative of
order \(j\) is bounded by
\(\sum_p(\log p)^j\sum_{a\ge1}a^{j-1}p^{-a}\ll_j1\).
All bounds are effective. Pass to the limit by positivity
and split the count at \(\sqrt T\).

Let \(\mathcal L\) be the set of all \(\lambda\) in
\eqref{eq:gaussian94}. We have
\begin{equation}\label{eq:count94g}
\begin{aligned}
 \#\{\operatorname{Im}\lambda:\ |\lambda|\le T\}
          &\ll T/L_0(T)^{A_*},\\
 \#\{\lambda:\ |\lambda|\le T\}
          &\ll T^2/L_0(T)^{A_*},&
      \sum_{\lambda\in\mathcal L}N_\lambda^{-1}
          &\ll U^{-2}.
\end{aligned}
\end{equation}
To see this, \(B\gg U(|E|+d)^4\) with an effective
constant, so
\(\sum_{E,d}B^{-\alpha}\ll_\alpha U^{-\alpha}\)
for \(\alpha>1/2\), even allowing all \(d\).
For \(B\le\sqrt T\) use \eqref{eq:sparse94} for \(f\le T/B\).
For \(B>\sqrt T\) use
\(T\sum_{B>\sqrt T}1/B\ll T^{7/8}\).
This proves the first estimate. For each \(B,f\)
the real part permits \(O(T/B)\) choices of \(L\)
since \(B\le T\). This gives the second estimate.
For the last bound, at fixed \(E,d,f\), summing
\[
       \frac{1}{(d^4 f+c B L)^2+B^2 f^2}
\]
over \(L\) gives \(O(1/(B^2 f))\) by comparison with
the integral and the maximum. Now sum over \(f,E,d\).

\begin{lemma}\label{lem:iso94g}
For each fixed \(e\in\Z\) a set of positive \(w\in\Z\)
of lower density at least \(1/2\) gives
\[
      \lambda=1+cuw+\mathrm i u,\qquad
      \eta\in\mathcal L,\quad\eta\mid\lambda
                           \quad\Longrightarrow\quad\eta=\lambda ,
\]
provided \(U\) has been chosen effectively large enough.
This property is decidable at the current stage and is
preserved if all later primes exceed \(|\lambda|\).
\end{lemma}
\begin{proof}
For \(1\le w\le X\), a fixed \(\eta\) with
\(|\eta|\le X^{1/3}\) excludes at most \(X/N_\eta+1\)
arguments. Indeed a common prime of \(cu,N_\eta\)
would make divisibility impossible since
\(N_\lambda\equiv1\) there. Otherwise \(c u\) is
invertible modulo \(\eta\) and \((\eta)\cap\Z=N_\eta\Z\)
by primitivity. By \eqref{eq:count94g} the total is
at most \(X/3+o(X)\) for an effective choice of \(U\).

For a larger divisor write \(\lambda=(k+\mathrm i l)\eta\).
If \(l=0\), primitivity and the positive imaginary parts
give equality. For \(l\ne0\) consider \(T<|\eta|\le2T\).
There are \(O_e(X/T)\) choices of \(k\), since
\(T\ll_e X\). Write \(b_1=\operatorname{Im}\eta\).
Then
\[
        l\operatorname{Re}\eta=u-k b_1\ne0
\]
since the real part is prime to \(b_1>1\).
For each \(k,b_1\) the number of signed choices of \(l\)
is at most \(2\tau(|u-kb_1|)\), and each choice
determines the real part and \(w\). The case \(k=0\)
costs \(O_e(T/L_0(T)^{A_*})\).
For \(k\ne0\), over all positive \(b_1\le 2T\) and
permitted \(k\), omitting the zero difference,
\[
 \sum_{k,b_1}\tau(|u-kb_1|)^2
 \ \ll_e\!\!\sum_{\substack{1\le |n|\ll_e X\\n\ne u}}
        \tau(|n|)\tau(|u-n|)^2
 \ll_e X L_0(X)^9 .
\]
The last inequality is Cauchy--Schwarz and
\(\sum_{n\le x}\tau(n)^j\ll_j x L_0(x)^{2^j-1}\)
for \(j=2,4\). For the latter, \(\tau(n)^j\le\tau_{2^j}(n)\)
where \(\tau_m\) counts ordered factorizations into
\(m\) positive integers. On a prime power of exponent \(a\),
encode a tuple of \(j\) integers in \([0,a]\) by the
multiplicities of the \(2^j\) possible subsets of coordinates
at least \(i\), as \(1\le i\le a\). Summing \(\tau_m\)
uses \(m-1\) harmonic sums.
By the first estimate of \eqref{eq:count94g} only
\(O_e(X/L_0(X)^{A_*})\) pairs \(k,b_1\) occur.
Another Cauchy--Schwarz bound therefore gives
\(O_e(X/L_0(X)^{3/2})\) arguments per block.
Summing \(O_e(\log X)\) blocks gives \(o_e(X)\).
The final assertions follow from \(d,f\le|\eta|\)
and the finite enumeration in \eqref{eq:gaussian94}.
\end{proof}

\subsection{Selecting a prime for a prescribed divisor}

Fix an isolated \(\lambda\) from Lemma~\ref{lem:iso94g}.
We show that one can adjoin a prime of \(D\) which adds
only the required entry to the full list. Use the box of
Lemma~\ref{lem:pick93} with a cutoff \(L_*\) larger than
\(N_\lambda,q\), the exceptional primes and every prime of \(P\).
Choose the step \(M\) and translation as follows.
At three take \((a,b)\equiv(1,0)\), at four take
\((0,-1)\), and at \(q\) use the prescription of that lemma.
We can take \((0,1)\) at every other odd prime through
\(L_*\) except those dividing \(N_\lambda\).
At each such divisor \(l\) prescribe
\[
      b+\mathrm i a\equiv\lambda
                 \pmod {l^{1+\operatorname{ord}_l N_\lambda}}
                 \quad\text{in }\Z[\mathrm i].
\]
Use the product of the indicated coprime moduli as step.
The norm \(F(a,b)\) is a unit at each prime of the step,
since at \(l\mid N_\lambda\) the slope squares to \(-1\)
and \(F(1,R)=3-2R\) cannot vanish away from thirteen.
At \(q\), if necessary choose the prescribed point with
\(a^2+b^2\ne0\). Indeed on the smooth cubic of that lemma
the two lines \(b=\pm\mathrm i a\) and \(z=0\) exclude
at most nine points, fewer than the Hasse lower bound.
We require no condition \(b\ne0\) at \(q\) here.

As in Lemma~\ref{lem:pick93}, write \(X\) for the box
parameter and \(H_1=X(\log X)^{-c_1}\) for its side.
There are \(\gg H_1^2/\log X\) distinct prime values
with a constant independent of \(L_*\).
Discard the exceptional pairs of Lemma~\ref{lem:plane93}.
The other two directions in the orbit fail modulo three.
The first has \(p=F(a,b)\asymp_M X^3\), larger than
\(|b+\mathrm i a|\). Thus no argument using the new prime
in its denominator can pass. Nor can a new argument attach
to an old direction for \(p\) sufficiently large.

If \(\eta\in\mathcal L\) also divides \(b+\mathrm i a\),
its part above primes through \(L_*\) divides \(\lambda\)
by the prescribed exact valuations. By isolation we need
only consider \(\eta\) with a remaining part of norm
\(J_1>1\). In particular
\[
      N_\eta>L_*,\qquad J_1\ge N_\eta/N_\lambda.
\]
For \(N_\eta>X^{1/20}\), any two distinct accepted
slopes for this \(\eta\) differ by at least
\(N_\eta/(C_M X^2)\). Indeed their cross determinant
is divisible by \(N_\eta\). All slopes stay in a bounded
interval and the pairs are primitive with \(a>0\).
Also \(N_\eta\ll_M X^2\). Hence this range costs at most
\[
  O_M\left(\sum_{X^{1/20}<N_\eta\ll_M X^2}
                           (1+X^2/N_\eta)\right)
             \ll_M X^2/(\log X)^{A_*-1}
\]
by \eqref{eq:count94g}. This is \(o_M(H_1^2/\log X)\) by the choice of \(A_*\).

For smaller norms impose only the remaining Gaussian
divisor. It is primitive and selects one class of \(b\)
for each \(a\) modulo \(J_1\), hence \(J_1\) pairs of
residues in the box variables. Use the upper sieve in
Lemma~\ref{lem:pick93} with this modulus.
The removed Euler factors for \(J_1\) cost at most
\(O(\log(2J_1))\) by the same product estimate up to
\(J_1\). The contribution for each \(\eta\) is
\[
 \ll\frac{H_1^2\log L_*\,\log(2J_1)}{J_1\log X}
           +O(H_1 X^{8/40}+J_1 X^{10/40}).
\]
The errors sum to \(o_M(H_1^2/\log X)\) since
\(J_1\le X^{1/20}\) and there are \(O(X^{1/20})\)
terms. The leading terms divided by \(H_1^2/\log X\)
are bounded in sum by
\[
 \ll N_\lambda\log L_*
          \sum_{N_\eta>L_*}\frac{\log(2N_\eta)}{N_\eta}
                  \ll N_\lambda(\log L_*)^{-9}.
\]
Choose \(L_*\) first and then \(X\). Hence arbitrarily
large good primes exist.

\begin{proof}[Proof of Theorem~\ref{th:gauss94}]
Take \(U\) as above. At stage \(s\) introduce the next
pair \((e,j)\) in a computable ordering without repetitions.
Assign to it a positive integer \(w_{e,j}\) by the isolation
lemma, avoiding the finitely many arguments already assigned
at that \(e\). Require every later prime to exceed the
lengths of all assigned divisors. At this stage, for every
pair introduced so far, choose a new prime as just proved
and put it into \(P\). In this auxiliary construction
several directions at one pair are intentional. Search
by comparing finite lists. Require \(3.9<b/a<4.1\),
\(p>a^3\), strict increase and the stated growth bounds.
Add one further prime leaving the first list unchanged
at each stage, by Lemma~\ref{lem:plane93}. Require it
also to exceed the old lengths so the full list is unchanged.
All this is independent of \(W\).

Keep in \(S\) the further primes and, for each pair, only
its prime at the first stage when the pair has been introduced
and has appeared in the first \(s\) steps of an enumeration
of \(W\). This gives an infinite recursive set by strict
increase. Every solution over the largest ring appears on
an auxiliary list. Each listed point has
\[
      Y=\frac{y_0-a^3/p}{3H},\qquad
      Z=\frac{x_0-a^2b/p}{3H}.
\]
These coordinates are integral outside \(p\), by
\eqref{eq:pass94g} for the singleton support. Their
orders at \(p\) are both \(-1\), since \(p\nmid 3Hab\).
The only points that survive therefore use the kept primes.
They lie in the smallest ring. Finally
\(R/H=v/(uH)-1/u\), so \(|R|/H\le2/u\).
For our positive \(w\), \(u\ge39\), and \(H\ge u^2\)
this gives \(y_0>1,\ x_0>5\). Thus \(Y,Z>0\).
This proves the assertions.
\end{proof}

\begin{example}\label{ex:gauss94}
For a numerical check of the translations take the smaller
auxiliary data \(u=39,\ w=0\), so \(v=1,\ R=-39,\ H=1522\).
They give \(y_0=1165,\ x_0=225\). For \(a=1273,\ b=5145\),
one has \(3\mid b\), \(1522\mid b+39a\) and
\(p=F(a,b)=62523505687\), prime by trial division.
The translated point is
\[
            (Y,Z)=p^{-1}(15952216643,3079161445).
\]
This calculation tests the coordinate formulas before
the large choice of \(U\). It does not specify a member of \(S\).
\end{example}

\begin{corollary}\label{cor:gauss94}
For these rings the same counts are given by a smooth
geometrically integral system in four witnesses. The sum of
its three squares has witness degree eight.
\end{corollary}
\begin{proof}
Set \(z_0=H-y_0,\ z=z_0-3HV,\ d_1=1-y+x+2z\)
and divide the three minors in \eqref{eq:minor93}, with
\(d_1\) in place of \(d\), by \(3H\) in place of \(m^k\).
These are integral polynomials, since \(z_0\equiv0\bmod3\)
and \(z_0\equiv R^2 y_0\bmod H\). The chart proof of
Theorem~\ref{th:smooth93} applies with \(y_0\ne0\) at the
missing fibres \(H=0\) and the nonzero gradient proved
above. At a surviving point \(z=ab^2/p\) satisfies the
two congruences, so \(V\) has reduced denominator \(p\).
The term \(3H YV\) attains degree four in a divided minor,
and the others have degree at most four. The rings are real,
so summing squares gives the assertion.
\end{proof}

\section[Degree eleven with more primes]{Two distinct prime denominators and density one third}
\label{sec:square94}

To retain the full set \(I'\) of Theorem~\ref{th:small93}
we now allow a prime denominator also in the first witness.
We search over reduced fractions in a bounded interval.
This gives a spacing estimate for intermediate moduli.
Large moduli reduce to a quadratic norm equation with
two small integer parameters.

Take \(h=1\), \(A=\Z[(D\cup I')^{-1}]\), and the polynomial
\(T(e,w)=3B(u^2+v^2)\) of \eqref{eq:small93}.
Use \(k=2\) in \eqref{eq:cubic93}, so
\[
        y=1+m-m^2Y,\qquad x=m-3m^2 Z,\qquad m=T(e,w).
\]
As before, a parameter \(s=T(e',w')\) on \(A^2\) has
reduced form \(n/d^2\) with \(n>0\) prime to all
allowed primes. Here \(d\) is the least common multiple
of the fourth power of the denominator of \(e'\)
and the denominator of \(w'\). The bound for the number
of argument pairs with \(n\le V\) is \(O(V/B)\),
by Theorem~\ref{th:small93}. Neither fact depends on \(k\).
At seven, \(u\equiv1,\ v\equiv6q\), and \(-1\) is
a nonsquare, so \(n=3B n_0\) with \(n_0\) prime to
\(2\cdot3\cdot7q\). Also \(n_0>1\) by \(u\ge c^4\).

\begin{lemma}\label{lem:primefrac94}
Fix an integer \(e\). For arbitrarily large primes \(l\in I'\)
there exists \(w=L/l\) in lowest terms with \(1<w<2\)
such that \(t=T(e,w)\) has a unique preimage on \(A^2\).
Moreover
\begin{equation}\label{eq:pre94}
       s=n/d^2\in T(A,A),\qquad t\equiv s\bmod n^2
                   \quad\Longrightarrow\quad s=t .
\end{equation}
Both conditions are decidable for a given candidate.
\end{lemma}
\begin{proof}
Write \(t=T_0/l^2\), with
\[
       T_0=3B(u^2 l^2+V_0^2),\qquad V_0=cL+6ql.
\]
Here \(u\) is fixed. For \(X<l\le 2X\) we have
\(T_0\ll_e X^2\), allowing dependence on \(B\).
Any predecessor has \(n\mid T_0\), proving decidability
by the counting bound and its effective enumeration.

If \(s=t\), then \(d=l\) and \(e'\) is an integer.
It ranges over a fixed finite set since \(t\) is bounded.
Write \(V'=l(cw'+6q)\in\Z\). For \(u'\ne u\) the identity
\[
              (V'-V_0)(V'+V_0)=(u^2-u'^2)l^2
\]
allows only \(O_e(1)\) choices at a fixed prime \(l\).
If \(u'=u\) then \(e'=e\), and the alternative \(V'=-V_0\)
would require \(w'=-w-2/7\notin A\).

Choose a large fixed cutoff \(D_0\) including all prime
factors of \(cu\) and \(3B\). For every \(l>D_0\)
fix one class of \(L\bmod Q_0\), where \(Q_0\) is the
product of primes up to \(D_0\), so that \(T_0/(3B)\)
is prime to \(Q_0\). At primes dividing \(c\) this holds
already. Else the quadratic excludes at most two classes.
These choices leave \(\gg X^2/(Q_0\log X)\) candidates
by the prime number theorem in progressions.
Any predecessor has \(n_0>D_0\), all its prime factors
above \(D_0\). A fixed \(s\) permits at most
\(2^{\omega(n_0)}\) residue classes of \(L/l\bmod n_0^2\).
Indeed at a divisor of \(n_0\) the derivative of
\(3B(u^2+(cw+6q)^2)\) is a unit at each root modulo
that prime, and Hensel lifting applies.

For \(n_0\le X^{1/2}\), count first at fixed \(l\).
Each \(s\) excludes at most
\[
       2^{\omega(n_0)}
         \left(\frac{2X}{Q_0 n_0^2}+1\right)
\]
numerators. There are \(O(Y)\) parameters with \(n_0\le Y\).
Using \(2^{\omega(n_0)}\ll n_0^{1/4}\), the sum of the
first terms is \(O((X/Q_0)D_0^{-3/4})\), with a constant
independent of \(D_0\). The second terms sum to
\(O(X^{5/8})\). Thus for large fixed \(D_0\) and then
large \(X\) at least half the candidates remain.

For \(X^{1/2}<n_0\le X^{7/4}\), two different fractions
in one class differ by at least \(n_0^2/(4X^2)\) by their
cross determinant. Each class costs \(O(1+X^2/n_0^2)\)
fractions over all \(l\). Using
\(2^{\omega(n_0)}\ll_\epsilon n_0^\epsilon\), the dyadic
sum is \(O_\epsilon(X^{7/4+2\epsilon}+X^{3/2+2\epsilon})\),
which suffices for small fixed \(\epsilon\).

Finally suppose \(n_0>X^{7/4}\) and \(s\ne t\).
Put \(r=T_0/n\), \(j=(r d^2-l^2)/n\).
The congruence gives \(j\in\Z\setminus\{0\}\),
and \(d^2\le n\) gives \(r,|j|\ll_e X^{1/4}\).
We obtain
\begin{equation}\label{eq:pell94g}
        (r d)^2-3Bj V_0^2=(r+3B j u^2)l^2 .
\end{equation}
The right hand side is nonzero. If its coefficient vanished,
\(j<0\) and the left hand side would be positive.
At fixed \(r,j,l\), this allows \(O_{e,\epsilon}(X^\epsilon)\)
choices of \(V_0\), uniformly in the quadratic field.
Indeed for a square coefficient \(3Bj\) use ordinary
factorisation. Otherwise in \(\Q(\sqrt{3Bj})\) the
principal ideal of \(rd+\sqrt{3Bj}V_0\) divides the ideal
of the right hand side. This nonzero integer has polynomial
size in \(X\), so the number of ideal divisors is
\(O_{e,\epsilon}(X^\epsilon)\) by the ordinary divisor
bound and degree two. At a fixed ideal, imaginary quadratic
units give at most six choices. In a real quadratic field
both conjugates have polynomial size and are bounded below
by a reciprocal polynomial using their integral norm.
Distinct absolute sizes of generators differ by a ratio
at least \((1+\sqrt5)/2\), by the integral trace and norm
of a unit. This costs only \(O_e(\log X)\), absorbed by
reducing the divisor bound exponent. The total is
\(O_{e,\epsilon}(X^{3/2+\epsilon})\). Together with the
equal-value estimate this leaves admissible fractions
in every sufficiently large box.
\end{proof}

\begin{theorem}\label{th:eleven94}
For every computably enumerable \(W\) as in
Theorem~\ref{th:gauss94} there are infinite recursive
sets \(S\subset D,\ J_0\subset I'\), both of density zero,
such that for all
\[
 \Z[(S\cup J_0)^{-1}]\subseteq R\subseteq
                         \Z[(S\cup I')^{-1}]
\]
the equation \(C(T(e,w),Y,Z)=0\) has witness degree eleven
and represents \(W_e\) with exact counts on \(R^3\)
for every \(e\in R\). Each solution has \(1<w<2\)
with reduced prime denominator in \(J_0\), and positive
\(Y,Z\) with the same reduced prime denominator in \(S\).
The two primes are distinct and neither is reused for
another pair in \(W\). A smooth system in four witnesses
has the same counts and its sum of squares has degree twelve.
\end{theorem}
\begin{proof}
The direction test and list bound of Lemma~\ref{lem:list93}
hold with \(k=2\), since \(k>1\). Choose \(B\) to make the
initial list empty. Assign the pairs in computable order
distinct increasing primes \(l\in I'\) by
Lemma~\ref{lem:primefrac94}, requiring the \(j\)-th above
\(2^{j^2}\). Their set is \(J_0\). These assignments do
not depend on membership in \(W\).

For a chosen \(m=T_0/l^2\) use Lemma~\ref{lem:pick93}
with \(3T_0^2\) in the step in place of \(3m^k\).
Take \(a\equiv1\) and \(b\equiv m-m^2\) there,
reading the denominator as a unit. At primes dividing
\(T_0\) the order of \(b\) is exactly that of \(T_0\).
Take the cutoff \(L_*\) larger than \(T_0,l\).
The same argument at three excludes the conjugates.
If another parameter \(s=n/d^2\) passes, either \(n\mid T_0\),
when \eqref{eq:pre94} applies, or its part \(R_0\)
prime to \(T_0\) exceeds \(L_*\), with \(R_0\ge n/T_0\).
We give the two changed estimates in the box of side \(H_1\)
and parameter \(X\).

For \(n>(\log X)^{D_1}\) use \eqref{eq:mass93} to bound
\(n\ll_M X\). For a fixed \(s\) its passing slopes
are separated by \(\gg_M n^2/X^2\) by the cross determinant.
The count of primitive pairs lost is therefore
\[
     \ll_M X+X^2\sum_{n>(\log X)^{D_1}} n^{-2}
              \ll_M X+X^2(\log X)^{-D_1},
\]
where the sum counts parameters with multiplicity
and uses the linear counting estimate. Fix \(D_1>2c_1+2\).
For smaller \(n\) use the upper sieve in
Lemma~\ref{lem:pick93}, retaining the modulus \(R_0^2\)
and bounding the omitted Euler factors by \(O(\log(2R_0))\),
as in Section~\ref{sec:gauss94}. After division by
\(H_1^2/\log X\) the leading loss is at most
\[
      O\left(T_0^2\log L_*
           \sum_{n>L_*}\frac{\log(2n)}{n^2}\right)
                  \ll T_0^2(\log L_*)^2/L_* .
\]
The errors are negligible since all these moduli and
their number are polylogarithmic. This proves the needed
selection after choosing \(L_*\), then \(X\).

Apply the recursion of Theorem~\ref{th:dense93} using
the new assignments. At the selected slope \(y=a^3/p<1\),
\(x=a^2b/p<5\), so \(Y=(1+m-y)/m^2\) and
\(Z=(m-x)/(3m^2)\) are positive. At \(l\), \(m\) has
order \(-2\), and \(x,y\) are integral. Consequently
\(Y,Z\) are integral at \(l\) and both retain just the
prime \(p\) in their denominators. This proves the two
inclusions needed for the point counts. For the system
use \eqref{eq:minor93} with \(k=2,\ z_0=0\), changing
the sign of \(V\) so \(z=m^2 V\). At \(l\) the recovered
\(V=z/m^2\) is integral as well. The smoothness proof
and degree computation of Theorem~\ref{th:smooth93}
apply unchanged. The degrees are \(4k+3=11\) and \(4k+4=12\).
\end{proof}

\begin{remark}
For example with the smaller arithmetic data
\(B=u=1,\ l=11,\ V_0=1\), one gets \(T_0=366\).
Taking \(n=3,\ d=1\) gives \(r=122\) and
\(j=1/3\), so divisibility of \(T_0\) alone does not
imply the congruence. These data illustrate only the
arithmetic test, outside the cutoff in the proof.
\end{remark}

\section[Counting at a split prime]{Counting with two or four primes above the same denominator}
\label{sec:fields95}

A biquadratic field admits no inert rational prime.
We replace the inert prime in Theorem~\ref{th:fields94}
by a prime which splits into as many as four primes.
The new issue is to control the different powers and different
conjugate factors which can occur independently at these primes.
We give the simultaneous consequence first.

\begin{theorem}\label{th:fields95}
Let \(L_1,\ldots,L_b\) be any finite family of totally real
abelian fields of degrees \(1,2,4\), and put
\(h=\max_i [L_i:\Q]\). There is a fixed ternary equation
\(C(T(e,w),Y,Z)=0\) as in \eqref{eq:cubic93}
with integer coefficients and a polynomial input \(e\),
of witness degree \(24h+15\). The simultaneous counting,
binary specialisation and smooth system conclusions of
Theorem~\ref{th:fields94} hold with \(k=2h+1\) and
\(d=6\). Here \(I_*\) consists of the primes
\(p\not\equiv\pm1\bmod 7\), up to effective finite deletions,
and has density \(2/3\). All primes of the recursive set
\(S\) split completely in every \(L_i\).
In particular the same equation and the same points give
the prescribed counts simultaneously over
\[
     \Z[S^{-1}]\subseteq R\subseteq
                  \mathcal O_{L_i}[(I_*\cup S)^{-1}]
             \qquad (1\le i\le b).
\]
There is also a construction of witness degree \(8h+7\)
if the additional primes are restricted to those of \(I_*\)
which split completely in the compositum \(N\) of the fields
and are \(3\bmod4\). Their density is \(1/(3[N:\Q])\).
\end{theorem}

Thus even at the smaller degree a single construction
can cover any finite list of real quadratic fields, including
all three quadratic subfields of a biquadratic field together
with that field. The constructions do not require simultaneous
inertia. The degree bounds of Proposition~\ref{prop:fields94}
at inert denominator primes do not apply to these split
primes. We will also treat nonabelian extensions of degree
eight.

\subsection{A dimension bound on products of conjugates}

Let \(G\) be an abelian group of order \(n=2\) or \(4\),
written additively. Let \(e_g\ge0\) be integers, not all zero,
and \(j_g\in\Z/3\Z\). Put \(\omega=\exp(2\pi\mathrm i/3)\).
We call the data aperiodic if the only translation fixing
the function \(g\mapsto e_g\omega^{j_g}\) is the identity.
At a zero exponent the choice of \(j_g\) does not matter.

\begin{lemma}\label{lem:torus95f}
In the complex torus with coordinates \(x_{i,g}\ne0\),
\(i\in\Z/3\Z,\ g\in G\), set
\[
        z_i=\prod_g x_{i,g},\qquad
        y_{i,h}=\prod_g x_{i+j_g,h+g}^{e_g}.
\]
For aperiodic data the common zero set of
\begin{equation}\label{eq:torus95f}
      \sum_i A_i z_i=0,\qquad
      \sum_i B_{i,h} y_{i,h}=0\quad(h\in G)
\end{equation}
has dimension at most \(2n-1\) for arbitrary nonzero
complex coefficients.
\end{lemma}
\begin{proof}
Write \(T=(\mathbb C^\times)^3/\mathbb C^\times\),
with the denominator acting by common scaling. Work
first on \(T^G\), losing \(n\) free scalars. Indeed, replacing
\(x_{i,g}\) by \(c_gx_{i,g}\) multiplies each \(z_i\) by
\(\prod_g c_g\) and each \(y_{i,h}\) by
\(\prod_g c_{h+g}^{e_g}\), independently of \(i\).
Thus the monomials define a homomorphism \(x\mapsto y\)
on this torus.
On the two nonconstant Fourier modes of the three coordinates
its differential has eigenvalues
\[
       \sum_g e_g\omega^{\pm j_g}\chi(g)
            \qquad (\chi\text{ a character of }G).
\]
Indeed this follows by applying the differential in
logarithmic coordinates to the vectors
\(\omega^{\pm i}\chi(h)\).

At most one character can be missing for the plus sign,
and it is real. For \(n=2\), the sum cannot vanish
and vanishing of the difference would give a period.
For \(G\) cyclic of order four, a zero at a character
of order four would give
\((w_0-w_2)\pm\mathrm i(w_1-w_3)=0\) with
\(w_g=e_g\omega^{j_g}\). Since \(\mathrm i\notin\Q(\omega)\)
this gives a period. Vanishing at both real characters
would require \(w_0=-w_2,\ w_1=-w_3\), impossible since
two nonzero values cannot be negatives.
For the group of exponent two, two missing characters
would put the function in the span of at most two
characters. If these include the trivial character the
function has a period. Otherwise some translation negates
both characters, again impossible. Conjugation proves
that the missing character, if present, is the same for
both signs.

If there is no missing character the homomorphism is
surjective with finite kernel. If the missing character
is \(\chi\), the image consists exactly of the tuples
satisfying
\[
                      \prod_h y_h^{\chi(h)}=1\quad\text{in }T .
\]
Indeed this relation has zero differential on the image.
Its kernel is connected since one exponent is one, and
the dimensions agree. The fibres then have dimension two.
These statements also follow by diagonalising the integer
exponent matrices by elementary integral row and column
operations.

In each copy of \(T\) the equation on \(y_h\) cuts out
a line \(D_h\) with three points removed. For any two
such lines their multiplication map to \(T\) has finite
fibres. After independent translations the map is
\((s,t)\mapsto(st,(1-s)(1-t))\), which determines
\(s+t\) and \(st\). Thus in the case of a missing
character the part of the image in \(\prod D_h\) has
dimension at most \(n-2\). Fix all but two factors
with the same sign in the displayed relation and use
this finite-fibre property. A missing character occurs
only for \(n=4\).

Let \(Z=\prod_g x_g\) and \(Y=\prod_g y_g\) in \(T\).
Then \(Y=\varphi(Z)\) for an endomorphism \(\varphi\)
with eigenvalues \(\sum_g e_g\omega^{\pm j_g}\).
If the trivial character is missing, the diagonal
translation \(x_g\mapsto u x_g\) for \(u\in T\) leaves
\(y\) unchanged, while \(Z\) changes by \(u^n\). In
each fibre of dimension two the condition on \(Z\)
cuts the dimension to at most one, since the diagonal
subtorus is the identity component of the kernel.
This gives dimension at most \(n-1\).

Otherwise \(\varphi\) is an isogeny. The condition on
\(Z\) confines \(Y\) to a set of dimension at most one.
Without a missing character the product on \(\prod D_h\)
has fibres of dimension at most \(n-2\), by fixing all
but two factors. With a missing nontrivial character
there are two factors of each sign. The two pair products
must be equal and their square is \(Y\), so prescribing
\(Y\) allows only finitely many tuples. Adding the
two-dimensional kernel gives dimension at most three
in this case. Hence the dimension in \(T^G\) is always
at most \(n-1\). Restoring the scalars proves the lemma.
\end{proof}

\subsection{A replacement for the single prime ideal argument}

Retain \(K,\theta,F\) from Section~\ref{sec:dense93}.
Let \(L\) be a totally real number field with
\(K\cap L=\Q\). Suppose \(E\subseteq L\) is abelian over
\(\Q\) of degree \(1,2\) or \(4\). Consider unramified
rational primes \(p\) split completely in \(KE\) such that
each prime of \(E\) above \(p\) stays prime in \(L\).
As in Section~\ref{sec:dense93} we choose fixed integral
ideal class representatives for \(L\) and omit the primes
under them. Also omit primes under representatives for
the fields \(KE'\) with \(\Q\subseteq E'\subseteq E\).
The first list is the one in \eqref{eq:directions93},
defined over \(L\) with support a finite set \(P\) of
rational primes.

\begin{lemma}\label{lem:plane95f}
Fix \(P\). Among the indicated primes \(p\notin P\) up
to \(X\), at most \(X^{11/12+o(1)}\) enlarge the first
list. Among integer pairs \(|a|,|b|\ll X\) giving such
a prime \(p=F(a,b)\), at most \(X^{7/4+o(1)}\) give a
new direction outside the three in \eqref{eq:orbit93}.
\end{lemma}
\begin{proof}
Write a new direction as \([a':b']\) in the fixed ideal
class convention, choosing the representative balanced by
ordinary units as in Lemma~\ref{lem:list93}.
In \(KL\) the element \(a'+b'\theta\)
has a positive order above \(p\) at some place. Above
each prime of \(L\) at \(p\) at most one of the three
orders is positive. Indeed two such orders would make
both coordinates vanish there, since the three reduced
roots are distinct. Index the primes of \(KE\) above
\(p\) by \((i,g)\in\Z/3\Z\times\operatorname{Gal}(E/\Q)\)
using one chosen prime and the Galois action. Each of
them has only one extension in \(KL\). Indeed, tensoring
with \(K\) at \(p\) just takes three copies of the local
algebras of \(E\) and \(L\), since \(K\) splits at \(p\).
Each prime of \(E\) in each copy has a unique extension
of residue degree \([L:E]\) by hypothesis.
For each \(g\) record the positive
order \(e_g\) and its index \(j_g\), with \(e_g=0\)
if absent.

Divide the indexing group by the full period subgroup
of \(g\mapsto e_g\omega^{j_g}\). Denote the quotient by
\(G\), its order by \(n\), and the corresponding subfield
of \(E\) by \(E'\). This is descent of the divisor above
\(p\) only. The orders are constant on each coset, so the
part of the principal ideal above \(p\) is extended from
\(KE'\) since all these primes are unramified. The
resulting data on \(G\) are aperiodic. When this quotient
reduces the indexing degree, there can be several primes
of \(KL\) above the same prime of \(KE'\). Only equality
of their orders is needed from this point on.

For the second assertion choose the original prime to
lie over \((a+b\theta)\) in \(K\), which has norm \(p\).
In both assertions, let \(\mathfrak q\) be its restriction
to \(KE'\), and choose \(\gamma\) generating
\(\mathfrak q\mathfrak c\) for the fixed representative
\(\mathfrak c\) of the inverse class. Since \(p\) splits
completely in \(KE'\), unit balancing gives
\[
       |\sigma\gamma|\ll p^{1/(3n)}
              \qquad(\sigma:KE'\hookrightarrow\mathbb C).
\]
The factorisation of the divisor gives
\begin{equation}\label{eq:gam95f}
     a'+b'\theta=\xi\prod_{g\in G}
                 \big((j_g,g)\gamma\big)^{e_g},
\end{equation}
where \((j_g,g)\) acts by the indicated automorphism and
\(\xi\in(KL)^\times\) is a unit outside a fixed finite
set. In the second assertion we also have
\begin{equation}\label{eq:norm95f}
                 a+b\theta=\lambda N_{KE'/K}(\gamma),
\end{equation}
with \(\lambda\in K^\times\) a unit outside a fixed
finite set, since \(N_{KE'/K}\mathfrak q\) is the chosen
prime of \(K\).

In either range of the lemma the exponents and the
absolute logarithmic heights of \(\xi,\lambda\) are
\(X^{o(1)}\). For \(a',b'\) use the first-list argument
of Lemma~\ref{lem:list93}, which needs only a fixed
number of support primes of polynomial size in \(X\).
The valuations bound the \(e_g\), and the displayed
identities and the bound on \(\gamma\) give the remaining
claims. The fixed unit lattices give \(X^{o(1)}\) possible
data in total, including the finitely many subfields,
labels and representatives. For clarity, the varying
prime \(p\) itself is absent from the support of \(\xi\)
and \(\lambda\). The powers in \eqref{eq:gam95f}
cancel the orders at every place above \(p\), and the
norm in \eqref{eq:norm95f} cancels the one chosen prime
of \(K\) with multiplicity one. Outside \(p\) only
\(P\) and primes below the fixed representative ideals
and their conjugates can occur.

In an integral basis of \(KE'\) regard \(\gamma\) as an
integer vector of length \(3n\). On extension of scalars
to \(\mathbb C\) the conjugates \(x_{i,g}=(i,g)\gamma\)
are independent linear coordinates. None vanishes at
a candidate. For each \(h\in G\) choose one embedding of
\(L\) extending \(h\). Each extends further in three ways
to \(KL\), acting on \(K\) through its three automorphisms,
since \(K\) and \(L\) are linearly disjoint. The three
images of \(a'+b'\theta\) for fixed \(h\) satisfy a
linear relation with all coefficients nonzero, obtained
by eliminating the two coordinates. By
\eqref{eq:gam95f} these give precisely equations of the
second kind in \eqref{eq:torus95f}, with the images of
\(\xi\) absorbed into the coefficients. In the second
assertion the three images in \eqref{eq:norm95f} give
the first equation as well. No normality of \(L\) is
used here.

For the first assertion any one of the second equations
is nonzero as a polynomial, since the three monomials
are distinct. Thus the number of possible vectors in
the box of side \(O(X^{1/(3n)})\) is at most
\(X^{1-1/(3n)+o(1)}\). Each determines at most a bounded
number of primes by its norm.

For the second assertion and \(n>1\), Lemma~\ref{lem:torus95f}
gives dimension at most \(2n-1\) on the torus. The sum
of degrees of the components of the closure is \(X^{o(1)}\)
by successive intersections, since there are only \(n+1\)
polynomials of degree \(X^{o(1)}\). Taking the closure
from the torus just discards components in coordinate
hyperplanes. An affine variety of dimension at most \(j\)
and sum of component degrees \(D\) meets a box of side
\(R\ge1\) in \(O(D R^j)\) integer points in fixed ambient
dimension. Indeed on a positive-dimensional irreducible
component slice by a nonconstant coordinate and use
induction and the hyperplane degree bound. Now the side
is \(O(X^{1/n})\), since \(p\ll X^3\).
By \eqref{eq:norm95f} each vector determines the pair
once \(\lambda\) is fixed, yielding \(X^{2-1/n+o(1)}\)
pairs.

Finally for \(n=1\) the entire new divisor comes from
one prime of \(K\). Absorb fixed-support factors into
\(\xi\) and use as generator one of the three elements
in the proof of Lemma~\ref{lem:plane93}. Extracting the
coefficient of \(\theta^2\) now gives a polynomial in
the two integer coordinates of the corresponding
transformed pair. Its identical vanishing forces the
exponent to be one and the multiplier to lie in \(L\),
by comparing the first three coefficients as there.
These cases give only \eqref{eq:orbit93}. All other
pairs number \(X^{1+o(1)}\). This proves both bounds.
\end{proof}

\subsection{Simultaneous prime selection}

We record the form of the extension that allows nonnormal
ambient fields. Let \(L_i\) be a finite family of totally
real fields, with compositum of normal closures \(N\)
disjoint from \(K\). Take \(I_*\) as in
Section~\ref{sec:fields94}. Suppose each \(L_i\) contains
an abelian field \(E_i/\Q\) of degree \(1,2\) or \(4\).
Write
\[
   h_i=[L_i:\Q],\quad f_i=[L_i:E_i],\quad
   h=\max_i h_i,\quad k=2h+1 .
\]
Assume we are given a reduced class \(a_0\bmod m_0\)
such that, outside specified finite exceptions, its primes
split completely in every \(E_i\) and every prime above
them in \(E_i\) stays prime in \(L_i\). We allow all
prime divisors of \(m_0\), requiring only
\[
     9\nmid m_0,\qquad 49\nmid m_0,\qquad
     a_0\equiv\pm1\bmod7\ \text{ if }7\mid m_0 .
\]
In particular \(N\) may ramify at seven.

\begin{proposition}\label{prop:split95f}
With these hypotheses the conclusions of
Theorem~\ref{th:fields94} hold with \(r\) the least
positive even integer dividing none of the \(f_i\),
and \(d=3r\). All selected primes belong to the specified
class. If the \(f_i\) are odd and the class is compatible
with \(3\bmod4\), one also has the degree \(8h+7\)
variant with the additional primes of
Corollary~\ref{cor:fields94}.
\end{proposition}
\begin{proof}
In the construction of Theorem~\ref{th:fields94}
keep the degree \(r\) field \(J\), the norm from \(KJ\),
the product \(A_0\), the translation and the exponent \(k\).
For \(D_*\) require splitting in \(K\), the given class
and the primitive root condition modulo \(\ell\).
In the smaller-degree variant additionally impose
\(3\bmod4\). These congruences give a nonempty union
of reduced classes since \(\ell\nmid 42m_0\) and the
condition for splitting in \(K\) is \(\pm1\bmod7\).
For \(I_*\), splitting in \(N\) and inertia in \(K\)
are compatible since \(N\cap K=\Q\), even if both
ramify at seven. In the quadratic variant one can impose
\(3\bmod4\) as well on these latter primes since \(NK\)
is totally real. Thus both sets have positive density.
Make the finite deletions also for the ideal classes
in Lemma~\ref{lem:plane95f}.

At \(p\in D_*\) the residue degree in \(L_i\) is \(f_i\)
at every place, so the Frobenius on \(J\) remains
nonidentity in every such residue field. Above \(I_*\)
use the Frobenius on \(K\) as before. In the quadratic
variant use the sum of squares in
Corollary~\ref{cor:fields94}, since all relevant residue
degrees are odd. Thus every valuation formula holds with
the original \(h\) in the inner powers. The archimedean
bounds, parameter counting and collision estimates use
\(h_i\), not the residue degree, and are unchanged.

In the isolation estimate the possible ramification at
seven causes no loss. The part of \(\mathfrak m_s\)
over seven is exactly \((B)\), since the outer value
before multiplication by \(3B\) is one modulo seven.
With the local valuation normalised by \(v(7)=1\), the
threshold on the difference of parameters is therefore
\(k v_7(B)\) at every such place. The contraction has
seven-part \(B\), just as in the unramified calculation.
All other ramified primes either have no part in
\(\mathfrak m_s\) or lie over three, whose full part
\((3)\) is removed before the ball estimate.
The proof with the elementary and sieve ranges for the
extra parameters similarly uses unramified primes only
above the fixed cutoff.

We specify the changes in the box argument of
Lemma~\ref{lem:pick93}. For a simultaneously isolated
positive integer \(m=T(e,w)\), allow
\[
          (a,b)\equiv u(1,m-m^k)\pmod {3m^k},
          \qquad \gcd(u,3m)=1 .
\]
The values of \(m\) have order one at three, are divisible
by seven, and are prime to all other primes of \(m_0\ell\).
At three and seven the norm \(F(a,b)\) reduces to \(u^3\).
When these primes divide \(m_0\), choose the respective
values of \(u\) to be the prescribed signs. These choices
are compatible by the Chinese remainder theorem. They
preserve all the projective congruences, including the
exclusion of the other two conjugate directions at three.

Use the least common multiple of the old step and
\(m_0\ell\), with the old cutoff exceeding all their
prime divisors. Keep the prescription modulo \(3m^k\)
at all its divisors. For the remaining primes of the
step the following rules apply. At two choose a compatible odd target
for the norm, including \(3\bmod4\) when required.
Use \(a=0\) and a cube root \(b\) of the target
modulo the full two-part. Cubing is bijective on this
unit group. The same choice works at five and eleven,
since three does not divide their prime-power unit group
orders. At primes at least thirteen use the Hasse bound
and lifting in the proof of Theorem~\ref{th:fields94}.
At unprescribed primes not dividing \(m\) one can still
use \((0,1)\). Thus \(b\) is a unit at each prime of the
step not dividing \(m\). The prime lower bound from
\cite[Theorem~2]{HBM91} and the sieve estimates in
Lemma~\ref{lem:pick93} are unaffected.

Use Lemma~\ref{lem:plane95f} in every \(L_i\) in place
of Lemma~\ref{lem:plane93}. The union of the exceptional
pairs has size \(X^{7/4+o(1)}\) for each fixed step,
negligible against \(H^2/\log X\) with
\(H=X(\log X)^{-c_1}\) as in Lemma~\ref{lem:pick93}.
The first bound of Lemma~\ref{lem:plane95f} still leaves
arbitrarily large auxiliary primes in \(D_*\) by the
prime number theorem in progressions. Finite lists
continue to use \eqref{eq:directions93} at all primes
above the support, since that argument does not use
inertia in \(L_i\). This proves simultaneous selection,
and the recursion, point recovery and smooth systems
follow exactly as in Theorem~\ref{th:fields94}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:fields95}]
Take \(E_i=L_i\), so \(f_i=1\) and \(r=2\).
The compositum \(N\) is totally real and abelian of
degree a power of two. It is disjoint from \(K\).
Take the class \(-1\) modulo the least common multiple
of four and a conductor for \(N\), using its least
cyclotomic conductor. Odd prime divisors of this conductor
occur only to the first power, since the kernel of
reduction from odd prime powers to primes has odd order.
The class acts by complex conjugation and hence fixes
\(N\). Proposition~\ref{prop:split95f} proves the claims.
In the quadratic variant all residue degrees in the
fields must be odd, which here means complete splitting
in \(N\). The density follows by disjointness from the
cubic and the imaginary quadratic fields, since \(NK\)
is totally real.
\end{proof}

\begin{corollary}\label{cor:eight95f}
For any totally real Galois extension \(L/\Q\) of degree
eight the conclusion of Theorem~\ref{th:fields94} holds
for \(L\), with \(I_*\) of density \(2/3\) and witness
degree at most \(615\). This includes the elementary
abelian, dihedral and quaternion groups of order eight.
All the subrings in that theorem use the same points.
\end{corollary}
\begin{proof}
If the group is abelian choose an element \(\sigma\) of
order two and take \(E=L^{\langle\sigma\rangle}\).
Prescribe \(\sigma\) by a reduced class modulo the conductor
of \(L\). This gives \(f=2\).
In either nonabelian group take \(\sigma\) of order four
and let \(E=L^{\langle\sigma\rangle}\), now quadratic.
Prescribe the image of \(\sigma\) in the abelianisation
by a residue class for the maximal abelian subfield.
The commutator subgroup is \(\{1,\sigma^2\}\), so both
possible lifts generate \(\langle\sigma\rangle\).
Every prime of \(E\) above the prescribed primes therefore
stays prime in \(L\), with \(f=4\).
In each prescription the odd part of the conductor is
squarefree as above. If seven divides it, the image of
the local unit group at seven has order at most two.
Replacing the residue there by \(1\) or \(-1\) according
to its quadratic character preserves the prescription.
Proposition~\ref{prop:split95f} now applies with
\(k=17\) and \(d=12\) or \(18\).
\end{proof}

\begin{example}\label{ex:fields95}
For a check of the translation and the splitting conditions,
take \(L=\Q(\sqrt{13},\sqrt{17})\), \(k=9\) and the
small test parameter \(m=3\), before imposing the large
multiplier in the tag. The pair
\((a,b)=(19088,76947)\) satisfies
\[
         b\equiv a(3-3^9)\pmod {3^{10}},\qquad
         p=F(a,b)=208475891449643 .
\]
Trial division proves primality and
\(p\equiv-1\bmod(4\cdot3\cdot7\cdot13\cdot17)\).
There are four primes above \(p\) in \(L\) and twelve
in \(KL\). With \(P_9(3)=711400\), formula
\eqref{eq:dir93} gives
\[
       (Y,Z)=p^{-1}(7534915522152616,7465423436885487).
\]
This checks a point on the binary cubic. No membership
of \(p\) in the final support is asserted.
\end{example}

The split-prime argument uses the bound of four on the
number of primes in the abelian indexing field. Already
for \((\Z/2\Z)^3\), a positive weight function
\(4+\chi_1+\chi_2+\chi_3\) with independent sign characters
is aperiodic but misses four characters. In fact the
dimension bound in Lemma~\ref{lem:torus95f} fails for
these data. Use the displayed weights as the exponents,
take all shifts zero and use \((1,1,-2)\) in every
equation. On \(T^8\) the kernel of \(x\mapsto y\) has
dimension eight by the same differential calculation.
On its identity component \(Z=1\), since
\(Y=Z^{32}\) and \(Y=1\). Thus the zero set contains
the lift of that component and has dimension at least
sixteen, exceeding \(2n-1=15\). This example concerns
the dimension estimate, and does not produce spurious
prime denominators. The octic case above uses a smaller
indexing field.

\section[Degree seven and density one third]{Degree seven with almost every permitted extra prime}
\label{sec:weighted95}
We keep the equation of Definition~\ref{def:gauss94}.
A competing Gaussian divisor can be excluded by forbidding
a single prime in the denominator of its second argument.
To choose that prime we charge less for divisors whose
denominators have a large prime factor. The same estimate
will control both the choice of an integer argument and the
choice of a prime value of the cubic.

\begin{theorem}\label{th:weighted95}
Use \(D,I'\) from Theorem~\ref{th:small93} over \(\Q\).
There is a fixed positive integer \(m\) with the following
property. For every positive rational \(\epsilon\) and finite
set of primes \(B_0\), there is a recursive
\(\mathcal E\subset I'\) disjoint from \(B_0\) such that
\[
 b(p)=\lceil\log_2(2p)\rceil,\qquad
 \sum_{p\in\mathcal E} b(p)^{-m}\le\epsilon,\qquad
 \#\{p\in\mathcal E:p\le x\}=o((\log x)^m).
\]
For \(J=I'\setminus\mathcal E\), all the conclusions
of Theorem~\ref{th:gauss94} and Corollary~\ref{cor:gauss94}
hold without assumption~\eqref{eq:primes94g}.
In particular the extra primes have relative density \(1/3\).
The set \(\mathcal E\) and the assignment of positive
integer arguments are independent of \(W\).
\end{theorem}

\subsection{A summable cost on divisors}

Take \(A=A_*\) as in Section~\ref{sec:gauss94} and
\(m=A+4\). Write \(P^+(f)\) for the largest prime
factor of \(f\), with \(P^+(1)=1\).
For a fixed integer \(K\ge2\) set
\[
 \omega_K(f)=
 \begin{cases}
 1 & P^+(f)\le K,\\
 b(P^+(f))^{-m} & P^+(f)>K.
 \end{cases}
\]
For example \(f=3^r 11^s\) with \(s>0\) has the same cost
for all \(r\ge0\) and \(s\ge1\). Forbidding eleven suffices
to exclude every such denominator. This example illustrates
the cost on integers before restricting their prime factors.

\begin{lemma}\label{lem:cost95}
With \(L_0(t)=\log(2+t)\) one has
\[
 \sum_{f\ge1}\frac{\omega_K(f)L_0(f)^A}{f}<\infty,\qquad
 \sum_{f\le T}\omega_K(f)\ll_K T/L_0(T)^A.
\]
At a finite stage \(P\subset D\), use
\eqref{eq:gaussian94} for all argument pairs with
denominators supported on \(P\cup I'\). Denote their
Gaussian integers by \(\eta\), put \(N_\eta=|\eta|^2\),
and give each weight \(\omega(\eta)=\omega_K(f)\).
Writing \(M(j)=\max_{\operatorname{Im}\eta=j}\omega(\eta)\)
with empty maximum zero, one has
\begin{align}
 \sum_{j\le T}M(j)&\ll_K T/L_0(T)^A,&
 \sum_{|\eta|\le T}\omega(\eta)&\ll_K T^2/L_0(T)^A,
 \label{eq:cost95}\\
 \sum_{N_\eta>L}\frac{\omega(\eta)\log(2N_\eta)}{N_\eta}
       &\ll_K L_0(L)^{2-A}. &&\label{eq:tail95}
\end{align}
Here \(j\) ranges over positive integers.
\end{lemma}
\begin{proof}
For \(y\ge e^2\), put \(\sigma=1/\log y\).
The inequality \(L_0(f)^A\ll_A\sigma^{-A}f^\sigma\)
and the geometric series give
\[
 \sum_{P^+(f)\le y} L_0(f)^A/f
 \ll_A(\log y)^A\prod_{p\le y}(1-p^{-1+\sigma})^{-1}
 \ll_A(\log y)^{A+1}.
\]
Indeed, the log of the ratio to the Mertens product is
\(O(\sigma\sum_{p\le y}(\log p)/p)=O(1)\), by the mean
value theorem and the Chebyshev estimate. Grouping by
\(b(P^+(f))=r\) above \(K\) gives a convergent majorant
\(\sum_r O_A(r^{A+1-m})\). Split at \(\sqrt T\) to
obtain the second assertion.

In \eqref{eq:gaussian94} the imaginary part is \(Bf\).
The weight is well defined by the injectivity proved there.
The maximum exists since \(f\mid j\). Sum over \(E,d\)
with \(B\le\sqrt T\) using the second assertion at \(T/B\)
and \(\sum_{E,d}B^{-1}<\infty\). The other terms contribute
at most \(T\sum_{B>\sqrt T}1/B\ll T^{7/8}\), since
\(\sum B^{-3/4}<\infty\). For each imaginary part there
are at most \(2T+1\) real parts in the disk.
This proves~\eqref{eq:cost95}. Summing on
\(2^j L<N_\eta\le2^{j+1} L\), \(j\ge0\), for \(L\ge2\)
proves~\eqref{eq:tail95}.
\end{proof}

\subsection{Making each finite choice}

At each operation the finite support \(P\), the primes
already forbidden, and \(K\) are fixed. Require \(K\)
to exceed all these primes and all primes of \(B_0\).
For the moment consider every divisor in Lemma~\ref{lem:cost95},
even if a forbidden prime already occurs. If the sum of
weights of a finite collection is below \(\delta<1\),
then every member has \(P^+(f)>K\), necessarily in \(I'\).
Adding these largest primes to the forbidden set costs
at most \(\delta\) in the sum of Theorem~\ref{th:weighted95},
and excludes the entire collection.

\begin{lemma}\label{lem:arg95}
For any \(e\in\Z\) and rational \(0<\delta<1\) there
are arbitrarily large positive integer \(w\) such that
\[
   \lambda=1+cuw+\mathrm i u,\qquad
   \sum_{\substack{\eta\mid\lambda\\\eta\ne\lambda}}
                      \omega(\eta)<\delta .
\]
\end{lemma}
\begin{proof}
Choose a fixed large \(L\). Restrict \(w\) to one
progression modulo \(Q=\prod_{p\le L}p\) such that
\(N_\lambda\) is coprime to \(Q\). At \(p\mid cu\)
this holds automatically since \(c\mid u\). Else we
avoid at most two roots at an odd prime.
For \(w\le X\) in this progression the total contribution
of divisors \(|\eta|\le X^{1/3}\) is bounded by
\[
      \frac XQ\sum_{N_\eta>L}\frac{\omega(\eta)}{N_\eta}
                          +O(X^{2/3}).
\]
Indeed a possible divisor has norm prime to \(cuQ\),
and imposes one residue modulo \(N_\eta\) as in
Lemma~\ref{lem:iso94g}. Choose \(L\) so that the sum
is below \(\delta/3\).

For \(T<|\eta|\le2T\), \(X^{1/3}\le T\ll_e X\),
write \(\lambda=(k+\mathrm i l)\eta\), \(j=\operatorname{Im}\eta\).
For unequal divisors \(l\ne0\) and
\(l\operatorname{Re}\eta=u-kj\ne0\).
For fixed \(k,j\) the cost is at most
\(2M(j)\tau(|u-kj|)\), since \(l\) determines the real
part and \(w\). The terms with \(k=0\) contribute
\(O_{K,e}(T/L_0(T)^A)\).
For \(0<|k|\ll_e X/T,\ 1\le j\le 2T\), we have
\(\sum_{k,j}M(j)^2\ll_{K,e} X/L_0(X)^A\)
by~\eqref{eq:cost95}. The bound for the sum of
\(\tau(|u-kj|)^2\) off \(u=kj\) in Lemma~\ref{lem:iso94g}
is \(O_e(X L_0(X)^9)\). Cauchy--Schwarz gives
\(O_{K,e}(X L_0(X)^{(9-A)/2})\) per block.
After summation this is \(o_{K,e}(X)\).
Since \(Q\) is fixed before \(X\) tends to infinity,
a positive proportion in the chosen progression qualifies.
\end{proof}

Forbid the indicated primes. The assigned \(\lambda\)
is now isolated among divisors with permitted denominators.
Require later primes of \(D\) to exceed all assigned
lengths. Since \(d,f\le|\eta|\), isolation persists.

\begin{lemma}\label{lem:prime95}
At an assigned pair we may add an arbitrarily large
prime \(p\in D\) and forbid finitely many extra primes
at cost below \(\delta\) so as to add just one entry
to the full list, at that pair.
\end{lemma}
\begin{proof}
Use the prime selection in Section~\ref{sec:gauss94},
with step \(M\), side \(H_1=X/(\log X)^{c_1}\)
and cutoff \(L_*\) exceeding also the current \(K\).
After exceptional directions are discarded there are
at least \(c_0 H_1^2/\log X\) distinct prime values
for \(c_0>0\) independent of \(L_*\) and all sufficiently
large \(X\) depending on the step. We have
\(p=F(a,b)>|b+\mathrm i a|\), so no argument for
this direction can have denominator divisible by \(p\).

Count with weight the divisors \(\eta\) of \(b+\mathrm i a\)
which do not divide \(\lambda\). Their parts over primes
above \(L_*\) have norms \(J_1>1\) with
\(J_1\ge N_\eta/N_\lambda\) and \(N_\eta>L_*\).
The determinant estimate there and \eqref{eq:cost95}
give total cost for \(N_\eta>X^{1/20}\) bounded by
\[
 O_M\left(\sum_{X^{1/20}<N_\eta\ll_M X^2}
           \omega(\eta)(1+X^2/N_\eta)\right)
 \ll_{K,M} X^2/L_0(X)^{A-1}
 =o_{K,M}(H_1^2/\log X).
\]
For smaller norms multiply the upper sieve estimate
there by \(\omega(\eta)\). The errors remain negligible
since the weights are at most one and there are
\(O(X^{1/20})\) Gaussian integers in question. Dividing
the main terms by \(H_1^2/\log X\) bounds their sum by
\[
 O\left(N_\lambda\log L_*
        \sum_{N_\eta>L_*}\frac{\omega(\eta)\log(2N_\eta)}{N_\eta}\right)
 \ll_K N_\lambda L_0(L_*)^{3-A}.
\]
Choose \(L_*\) so this is below \(c_0\delta/2\), then
take \(X\) sufficiently large. Some candidate costs less
than \(\delta\). Forbid the largest primes as above.
Among divisors of \(\lambda\) isolation already holds.
The other two conjugate directions fail at three.
Choose \(p\) above the old lengths too. All old entries
have integral arguments and persist.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:weighted95}]
Use the ordering of pairs and repeated prime choices in
the proof of Theorem~\ref{th:gauss94}. At operation
\(s\ge1\), take \(\delta=2^{-s}\min(1,\epsilon)\)
and \(K>s\) subject to the earlier bounds.
Apply Lemma~\ref{lem:arg95} for a new argument and
Lemma~\ref{lem:prime95} for each new direction.
Keep the auxiliary prime leaving the first list unchanged
at the end of each stage. For each proposed choice it suffices
to enumerate divisors of the finitely many Gaussian integers
under consideration, compare rational costs, test primality
and compare first lists.
Impose the same slope, size, support and growth conditions
as in Theorem~\ref{th:gauss94}, and the required divisibility
by \(\lambda\). All searches are effective without a uniform
estimate for the threshold in the prime theorem.

A prime \(p\) can no longer be forbidden after operation
\(p\), so \(\mathcal E\) is recursive. Summing costs
gives the stated bound. Split the convergent series at
any fixed prime. The tail count up to \(x\) is at most
\(\lceil\log_2(2x)\rceil^m\) times the tail sum, which
proves the little-oh assertion. This construction precedes
the choice of which primes to keep in \(S\).

Given \(W\), keep exactly the primes prescribed in
Theorem~\ref{th:gauss94}. A point over the largest ring
uses only finitely many primes of \(S\), hence appears
on a finite list before any further exclusions. Its
arguments must be integral. Conversely the assigned
points use just their selected prime and are unchanged
by the exclusions. This proves the count over the entire
interval. The three divided minors in
Corollary~\ref{cor:gauss94} give the same four-coordinate
conclusion, since their recovery uses only the point test.
\end{proof}

\subsection{One ring for every input length}

\begin{corollary}\label{cor:univ95}
One can fix \(S,J\) in Theorem~\ref{th:weighted95}
and use them also after deleting any finite set \(B_1\)
from \(S\). Given \(B_1\), an arity \(r\ge1\) and
an index for an enumeration of \(V\subseteq\Z^r\times\mathbb N\),
one can compute an integer polynomial \(g\) in \(r\)
arguments such that, over every ring
\[
   \Z[(S\setminus B_1)^{-1}]\subseteq R
               \subseteq\Z[(S\cup J)^{-1}],
\]
the points of \(\mathcal C(g(\mathbf x),w,Y,Z)=0\)
are in bijection with \(V_{\mathbf x}\) on \(\Z^r\),
and absent at every other \(\mathbf x\in R^r\).
In particular there is a definition of \(\Z\) with a
unique triple at every integer. Undecidability for binary
cubics with computable coefficients persists throughout
this interval.
\end{corollary}
\begin{proof}
Set \(a=6x+1,\ b=6y+1,\ d=a^2+b^2\) and
\(\pi(x,y)=d^2+a\). On integers \(\pi\) determines
\(d\), since the intervals of radius \(\sqrt d\)
about \(d^2\) are disjoint for consecutive integers
\(d\ge2\). It determines \(a\) and then \(b\) by its
residue modulo six. At a permitted prime any pole
in either argument gives
\[
 \operatorname{ord}_p\pi(x,y)
    =4\min(\operatorname{ord}_p x,\operatorname{ord}_p y)<0
\]
since \(-1\) is a nonsquare and \(p\nmid6\).
Nested applications preserve integrality in both
directions. Encode a program, its arity, a nonnegative
copy number and the input tuple by successive pairings
from the right, with program and arity first.
Take a single enumerable \(W\) listing the resulting
codes with the output indices of the corresponding
program, in every copy. Injectivity follows by decoding
the arity before unpacking the tuple.

Run the construction until all selected primes through
\(\max(B_1\cup\{2\})\) have been accounted for.
Their recorded assignments affect only finitely many
copy numbers. Codes can be decoded by finite search
because each pairing bounds the sizes of both inputs.
Choose an unaffected copy and take the resulting
polynomial code as \(g\). Every required point now
uses a prime in \(S\setminus B_1\). The largest ring
allows no further points. Use \(V=\Z\times\{0\}\)
for the assertion about \(\Z\), and the halting set
with index zero and the computable \(w_{e,0}\) for
the last assertion.
\end{proof}

\begin{corollary}\label{cor:threshold95}
For the two rational endpoint rings with supports
\(S\setminus B_1\) and \((S\setminus B_1)\cup J\)
one may simultaneously arrange that the least degree
of undecidability is three and the least number of
unknowns is two, for every finite \(B_1\).
\end{corollary}
\begin{proof}
Choose the auxiliary primes by the compatible Frobenius
conditions in Corollary~\ref{cor:threshold93}.
Each compatible class for \(I'\) of positive prime
density still supplies infinitely many primes after
removing \(\mathcal E\) by Theorem~\ref{th:weighted95}.
The compatibility tests for the two endpoints are
therefore unchanged. Membership at individual primes
is recursive, including the finite deletions.
The quadratic decision argument of that corollary
and univariate factorisation give the lower bounds.
Corollary~\ref{cor:univ95} gives both upper bounds.
\end{proof}

\subsection{Fewer than logarithmically many exclusions}

There is a sharper bound. Most choices in each search have
few Gaussian divisors on all relevant scales. We use this for
the ordinary divisors and reserve the preceding estimates for
those whose denominators have only small prime factors.

\begin{theorem}\label{th:sharp95}
Theorem~\ref{th:weighted95} and its two corollaries hold
with \(m\) replaced by any prescribed rational \(r>\log 2\),
where the logarithm is natural. For instance the exceptional
set may satisfy
\[
        \sum_{p\in\mathcal E} b(p)^{-7/10}\le\epsilon,
        \qquad \#\{p\le x:p\in\mathcal E\}
                            =o((\log x)^{7/10}).
\]
\end{theorem}

We give a common estimate for the two searches. Fix \(K\)
and take a cutoff \(L>K\), subject also to the previous
conditions. In the first search let \(z=1+cuw+\mathrm i u\)
for \(1\le w\le X\) in the progression of Lemma~\ref{lem:arg95}.
In the second take \(z=b+\mathrm i a\) from the prime
candidates of Lemma~\ref{lem:prime95}, with \(L_*=L\).
Take one representative per distinct prime after the
exceptional directions have been discarded. Fractions
of candidates below refer to the uniform measure on the
corresponding finite list, before excluding competing
divisors. Put \(n=|z|^2\). In the first search put
\(\lambda_0=1\) and in the second put \(\lambda_0=\lambda\).
All \(z\) are primitive. Their parts above the primes
through \(L\) equal \(\lambda_0\) up to a unit.
Thus any competing divisor not already treated by isolation
has norm \(>L\). We take \(L\) above the prime factors
of \(cu\) in the first search.

\begin{lemma}\label{lem:typical95}
Fix \(0<\xi<1\) and the data before choosing \(L\).
For sufficiently large \(L\) and then all sufficiently
large \(X\), at least half the candidates satisfy
\[
  \#\{\eta\in\Z[\mathrm i]:\eta\mid z,\ |\eta|^2\le Y^2\}
       \ll_{\lambda_0}(\log Y)^{(1+\xi)\log 2}
\]
simultaneously for \(Y=\exp(2^j)\), \(j\ge1\),
with \(L<Y^2,\ Y\le X^3\).
\end{lemma}
\begin{proof}
Let \(d\le X^{1/20}\) have all its prime factors
\(p>L\), \(p\equiv1\bmod4\). We claim
\begin{equation}\label{eq:freq95}
 \Pr(d\mid n)\ll \frac{2^{\omega_0(d)}}d
                  \prod_{p\mid d}(1-g(p))^{-1}
                     +O_L(X^{-1/2}),
\end{equation}
where \(\omega_0\) counts distinct primes and \(g\)
is the proportion of zeros of \(F\) in Lemma~\ref{lem:pick93}.
The constant in the main term is independent of \(L\).
In the first search each prime power imposes two residue
classes of \(w\), so this follows by counting in the
progression.

In the second search the lower bound for the number of
candidates can be taken to be
\(\gg H_1^2\log L/\log X\). Indeed in the argument
of Lemma~\ref{lem:pick93}, inserting every prime through
\(L\) into the step multiplies the constant of
\cite[Theorem~2, (2.32)--(2.36), (3.1)]{HBM91}
by a factor comparable to \(\prod_{p\le L}(1-g(p))^{-1}\).
At an unramified prime off the step the proportion of
pairs with norm divisible by \(p\) is \(g(p)\).
Conditioning on a nonzero pair changes this by \(O(p^{-2})\).
On the step all prescribed norms are units. The remaining
factors \(1+O(p^{-2})\) have bounded product in both
directions. The discarded pairs are negligible for each
fixed step.

Primitivity implies \(a\) is a unit modulo \(d\) whenever
\(d\mid n\). Thus \(b/a\) is one of \(2^{\omega_0(d)}\)
square roots of \(-1\) modulo \(d\).
For each root the box variables satisfy one linear
congruence with \(d\) residue pairs. Apply the upper sieve
of Lemma~\ref{lem:pick93} with this modulus, retaining
the removed factors in the product. The resulting count
per root is bounded by
\[
 \ll\frac{H_1^2\log L}{d\log X}\prod_{p\mid d}(1-g(p))^{-1}
           +O(H_1X^{8/40}+dX^{10/40}).
\]
Divide by the lower bound and use \(2^{\omega_0(d)}\le d\).
This proves~\eqref{eq:freq95}.

Primes above \(L\) dividing \(n\) must be \(1\bmod4\)
by primitivity. Taking \(d=p^2\) excludes a fraction
\(O(1/L)+o_L(1)\) if we discard candidates having
\(p^2\mid n\) for some \(L<p\le X^{1/50}\).
For one of the stated \(Y\) put
\[
 t=\log\log Y,\quad A_1>600/\xi,\quad
 y=Y^{A_1/t},\quad k=\lfloor\delta_1t\rfloor,\quad
 0<\delta_1<\min\{\xi/8,1/(100 A_1)\}.
\]
Take \(L\) large enough that \(k\ge1\), \(y\le X^{1/50}\)
and \(y^k\le X^{1/20}\), using \(Y\le X^3\).
If \(v\) counts the distinct prime factors of \(n\)
in \((L,y]\), summing~\eqref{eq:freq95} over squarefree
products of \(k\) such primes gives
\[
 \mathbb E\binom vk
 \ll\frac1{k!}
   \left(\sum_{\substack{L<p\le y\\p\equiv1\bmod4}}
                         \frac{2}{p(1-g(p))}\right)^k
           +O_L(X^{-9/20})
 \le C\frac{(t+C')^k}{k!}+O_L(X^{-9/20}).
\]
Here we used Mertens' theorem in progressions,
\(g(p)\le4/p\), and \(\log\log y\le t\) for \(t\)
large. On \(v>(1+\xi/2)t\) the binomial coefficient
is at least \(((1+\xi/2-\delta_1)t)^k/k!\).
Hence the fraction with this excess is
\(O_\xi(\exp(-c_\xi t))+O_L(X^{-9/20})\)
for some \(c_\xi>0\). Since \(t=j\log2\), the sum
of these bounds for \(Y^2>L\) tends to zero as \(L\)
grows after taking the limit superior in \(X\).

It remains to bound the choices of prime factors above
\(y\). If \(Y>X^{1/100}\), the total multiplicity
of all such primes in \(n\) is at most
\[
              \frac{3\log X}{\log y}\le 300t/A_1<\xi t/2 ,
\]
since \(n\le X^3\) for fixed step and large \(X\).
For smaller \(Y\), only primes up to \(Y^2\le X^{1/50}\)
can affect a divisor in the assertion. Let \(v'\) count
the distinct prime divisors of \(n\) between
\(\max(y,L)\) and \(Y^2\), excluding the lower endpoint.
Use~\eqref{eq:freq95} for one prime and for products of two
different primes, all such products being at most
\(X^{1/25}\). The sum of the reciprocal primes over the
interval is \(O(1+\log t)\), by Mertens' theorem and
\(\log(Y^2)/\log y=2t/A_1\). Hence
\[
 \mathbb E (v')^2\ll (1+\log t)^2+O_L(X^{-9/20}).
\]
The fractions for which \(v'>\xi t/2\) have summable
bounds in \(j\), since
\(\sum_{j\ge2}(1+\log j)^2/j^2<\infty\).
Here all these primes have multiplicity at most one on
the candidates surviving the square exclusion.

Thus we keep at least half the candidates by taking
\(L\) and then \(X\) sufficiently large. Primitivity
allows just one Gaussian prime up to associates over each
rational prime factor of \(n\) above \(L\). Counting units
and divisors of \(\lambda_0\) by a fixed factor, the number
of choices is at most a constant times
\(2^{(1+\xi)t}\), as claimed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sharp95}]
Choose \(0<\beta<1,\ 0<\xi<1\) with
\(\beta r>(1+\xi)\log 2\). Replace the cost above \(K\)
by the least integral power of two at least
\(b(P^+(f))^{-r}\). Below or at \(K\) keep cost one.
This rounds up by a factor less than two, and comparisons
are effective by taking integer powers since \(r\) is rational.

For the proof only, call a possible \(\eta\) exceptional if
\[
            P^+(f)\le\exp((\log N_\eta)^\beta).
\]
Their indicator as a weight satisfies~\eqref{eq:cost95}
and~\eqref{eq:tail95} for every fixed \(A\) on disks of
radius \(T\), with the following interpretation for the
first bound. Count only imaginary parts of exceptional
\(\eta\) in the disk. Indeed, all prime factors of \(f\)
are then at most \(y=\exp((\log(2T^2))^\beta)\).
With \(\sigma=1/\log y\), the product estimate of
Lemma~\ref{lem:cost95} gives
\[
 \sum_{E,d}\#\{f\le T/B:P^+(f)\le y\}
 \ll T^{1-\sigma}\log y\sum_{E,d}B^{-1+\sigma}
 \ll_A T/L_0(T)^A.
\]
For large \(T\) the sum over \(B\) is bounded since
\(\sigma<1/4\), and \(\sigma\log T\) grows faster
than \(\log\log T\). Counting real parts and summing
over annuli gives the other estimates.

Consequently in either search the mean number of exceptional
competing divisors can be made arbitrarily small. In the
first use the small-divisor sum and the Cauchy--Schwarz
estimate of Lemma~\ref{lem:arg95}, counting imaginary
parts in the disk of radius \(2T\) in each block.
In the second use both ranges of Lemma~\ref{lem:prime95}.
Here \(A>12+2c_1\) is available for the exceptional
indicator independently of \(r\).

For all the other competing divisors, \(N_\eta>L\),
so the largest prime factor exceeds \(K\) once \(L\)
is large enough. A divisor with \(Y<N_\eta\le Y^2\)
costs \(O_r((\log Y)^{-\beta r})\).
On the candidates of Lemma~\ref{lem:typical95}
their total cost is thus at most
\[
 O_{r,\lambda_0}\left(
       \sum_{\substack{Y=\exp(2^j),\, j\ge1\\Y^2>L}}
              (\log Y)^{(1+\xi)\log 2-\beta r}\right)
              =o(1)\qquad (L\to\infty).
\]
The intervals cover the required norms since \(n\le X^3\).
Take the last bound below \(\delta/2\) and the exceptional
mean below \(\delta/8\). By Markov's inequality a positive
fraction pass the total cost test. Only this rational test
is needed for the searches. The recursion and the two
corollaries of Theorem~\ref{th:weighted95} now apply without
further change.
\end{proof}

\section[Counting over quartic fields]{A cubic resolvent for the two remaining quartic groups}
\label{sec:fields96}

Let \(L\) be a totally real quartic field with normal
closure \(N\) and group \(G=A_4\) or \(S_4\) on four letters.
Write \(\mathcal O_L[\mathcal U^{-1}]\) for the elements
of \(L\) integral away from a set \(\mathcal U\) of prime
ideals. For a set \(S\) of rational primes let \(S_L\)
be the set of all primes of \(L\) above \(S\).

\begin{theorem}\label{th:fields96}
There is a fixed integer polynomial \(C(T(e,w),Y,Z)\),
cubic in \(Y,Z\), with the following property. For each
computably enumerable \(W\subseteq\Z\times\mathbb N\)
one can effectively choose an infinite recursive set \(S\)
of rational primes of density zero. Simultaneously on all
rings
\[
     \Z[S^{-1}]\subseteq R\subseteq
         \mathcal O_L[(S_L\cup\mathcal I)^{-1}],
\]
the solutions in \(R^3\) at each \(e\in R\) are in
bijection with \(W_e\), taken empty for \(e\notin\Z\).
Every \(w\) is a positive integer. Both \(Y,Z\) are
positive rationals of the same reduced prime denominator
in \(S\), different for different pairs in \(W\).
The binary specialisations at a computable assignment
\(w=w_{e,j}\), independent of membership, have exactly
one point for \((e,j)\in W\) and none otherwise.

The set \(\mathcal I\) consists, up to effective finite
deletions, of the unique degree-one prime above each
rational prime with Frobenius a three-cycle in \(G\).
In the following table density refers to natural density
among prime ideals of \(L\) ordered by norm.
\[
\begin{array}{c|c|c|c}
 G & \text{density of }\mathcal I &
        \text{residue degrees above }p\in S & \deg_{w,Y,Z}\\ \hline
 A_4 & 2/3 & 2,2 &219\\
 S_4 & 1/3 & 4   &327
\end{array}
\]
\end{theorem}

The distinction between \(S_L\) and \(\mathcal I\) is
essential here. In particular we do not invert the other
prime, of degree three, over a three-cycle. The density
calculation follows from Chebotarev, the eight three-cycles
in either group, and the prime ideal theorem. Primes of
higher residue degree contribute density zero.

\subsection{Prescribing the Frobenius by the ideal of the form}

View \(L\) as the field fixed by the stabiliser of \(4\).
Let \(\delta=(13)(24)\), let \(D\) be its centraliser
in \(G\), and define
\[
 C_0=
 \begin{cases}
       \langle\delta\rangle & (G=A_4),\\
       \langle(1234)\rangle & (G=S_4).
 \end{cases}
 \qquad K=N^D,\qquad H=N^{C_0}.
\]
Thus \(K\) is the cubic resolvent field, \(H\) has degree
six and \(H/K\) has degree two. The group \(D\) is the
Klein four-group or the dihedral group of order eight.
In either case the generators of \(C_0\) form one coset
of the commutator subgroup of \(D\). In particular their
image in the abelianisation has order two.

Select an unramified prime \(\mathfrak a\) of \(K\) of
rational prime norm \(p_0>7\) with Frobenius generating
\(C_0\) in \(N/K\). Indeed by Chebotarev over \(\Q\)
one may choose a prime of \(N\) with that Frobenius,
then restrict to \(K\). The decomposition group fixes
\(K\). This is an effective search. We do not require
\(\mathfrak a\) to be principal.

Choose totally positive \(\alpha,\beta\in\mathfrak a\)
with \((\alpha,\beta)=\mathfrak a\) such that
\[
  F(a,b)=\frac{N_{K/\Q}(\alpha a+\beta b)}{p_0}
       =A a^3+A_1 a^2b+A_2 ab^2+A_3 b^3,\qquad
  \theta=\beta/\alpha
\]
has \(A,A_3\) coprime, both prime to \(42p_0\operatorname{disc}N\).
Require all conjugates of \(\theta\) to exceed two and
\(\theta\notin\Q\). At primes over the divisors of
\(42\operatorname{disc}N\) require both elements to be
one modulo the rational prime, using eight at two.
These choices are possible by the Chinese remainder theorem.
First take \(\alpha\) of order one at \(\mathfrak a\)
and zero at all other primes above \(p_0\).
For \(\beta\) impose the same orders and require it
also to be a unit at every prime above every divisor
of \(A=N_{K/\Q}(\alpha)/p_0\). Full lattice cosets allow
the open archimedean choices by dilation and one can avoid
the rational line spanned by \(\alpha\). The coefficients
of \(F\) are integral since the norm polynomial vanishes
identically on the indicated two generators modulo \(p_0\),
by reduction at \(\mathfrak a\).

Suppose \(a,b>0\) and \(F(a,b)=p\) is a sufficiently
large prime. Suppose also that \(a+b\) is one modulo
each odd ramified rational prime of \(N\), and one
modulo eight. Then
\[
                (\alpha a+\beta b)=\mathfrak a\mathfrak p
\]
for a prime \(\mathfrak p\) of norm \(p\) whose Frobenius
in \(N/K\) generates \(C_0\). To obtain the factorisation,
divide the principal ideal by \(\mathfrak a\). The quotient
is integral and has prime norm. Indeed in every quadratic
subextension the principal ideal on the left has trivial
Artin symbol. Its generator is totally positive and a
local square at every finite ramified place by our
congruences. This follows directly from Hilbert reciprocity,
since at unramified places the local norm character
depends only on the order. The quadratic characters
separate \(D^{\rm ab}\), so the image of \(\mathfrak p\)
equals that of \(\mathfrak a\). The stated coset property
proves the claim. Since \(\mathfrak p\) has residue degree
one, its Frobenius is also a rational Frobenius at a
choice of prime above \(p\). Thus the desired Frobenius follows from
ordinary congruences in the two variables of the form.

\subsection{The six conjugates and the exceptional directions}

Let \(\mathcal D\) consist of unramified rational primes
whose Frobenius generates a conjugate of \(C_0\), allowing
further restrictions and finite deletions below.
Consider the first list \eqref{eq:directions93} over \(L\)
with this \(F\), for a fixed finite support \(P\) which
includes a fixed bad set. The bad set includes primes under
the chosen class representatives in \(L,K,H\), divisors
of \(42p_0 A A_3\), and all primes of bad reduction of
the three linear factors of \(F\), including collisions
of their projective roots. Include the primes ramified
in \(N\). All bad primes are omitted from \(\mathcal D\).
For pairs \(a,b\) call a direction admissible here if
\[
  [a':b']=[a:b]\quad\text{or, only for }G=A_4,\quad
                     [a':b']=M_i[a:b]\ (i=1,2),
\]
where the two fixed rational projectivities \(M_i\) are
defined in the proof below.

\begin{lemma}\label{lem:planes96f}
At most \(X^{5/6+o(1)}\) primes of \(\mathcal D\)
up to \(X\) enlarge the first list. Among \(a,b>0\)
of size \(O(X)\) with the preceding ramified-place
congruences and \(F(a,b)=p\in\mathcal D\setminus P\),
at most \(X^{3/2+o(1)}\) pairs give any new direction
other than an admissible one.
\end{lemma}
\begin{proof}
The height bound for the first list in Lemma~\ref{lem:list93}
applies over \(N\). Indeed \(K\cap L=\Q\) and \(K\)
has degree three over \(\Q\), with its defining cubic
still irreducible over \(L\) by the coprime degrees.
The three conjugate linear factors on the pair give
the same unit equation by a linear dependence with
nonzero coefficients. In detail, if \(t_i\) are the
three forms and \(\sum c_i t_i=0\), then
\(u=-c_1t_1/(c_3t_3)\) and \(1-u=-c_2t_2/(c_3t_3)\)
are nonzero units outside the primes above \(P\cup\{p\}\)
and fixed coefficient primes. Lemma~\ref{lem:twounits88}
applies to \(-u,1-u\), and the nonconstant fractional
linear function \(u\) recovers the direction. In particular we may choose the class
representative pair \(a',b'\) balanced by units of \(L\),
of logarithmic heights \(X^{o(1)}\) in either range.

Choose a prime \(\mathfrak P\) in \(N\) with decomposition
group \(C_0\), over \(\mathfrak p\) in the second assertion.
The six primes over \(p\) are indexed by the cosets \(G/C_0\).
Write \(\rho=(123)\) and choose \(v\in D\setminus C_0\).
Label the cosets by
\[
        \rho^i C_0,\quad \rho^i v C_0
                       \qquad(i\in\Z/3\Z)
\]
in three pairs. Let \(V\) be the normal Klein group of
double transpositions and the identity. It preserves each
pair. Its kernel on pair \(i\) is
\(\langle\rho^i\delta\rho^{-i}\rangle\), since
\(V\cap C_0=\langle\delta\rangle\). Thus each nonidentity
element swaps precisely two pairs.

The new divisor of \(\alpha a'+\beta b'\) over \(p\)
is nonempty. Indeed the three forms in the product
giving \(F(a',b')\) are permuted transitively by the
stabiliser of \(4\). At any prime over \(p\) at most
one form has positive order, by local primitivity and
the distinct roots. Let \(r_i,s_i\) be the orders of
\(\alpha a'+\beta b'\) at the six primes in the displayed
order. They are nonnegative. The positive support and
its two translates by \(\rho\) are disjoint, so there
are at most two positive entries.

For a first count put \(\mathfrak q=\mathfrak P\cap H\).
It has norm \(p\) and stays prime in \(N\). Take a
balanced generator \(\gamma\) of \(\mathfrak q\mathfrak c\)
for a fixed inverse class representative in \(H\).
All its conjugates are \(O(p^{1/6})\). With
\(x_i=\rho^i\gamma,\ y_i=\rho^i v\gamma\) we have
\begin{equation}\label{eq:mono96f}
        \alpha a'+\beta b'
               =\xi\prod_i x_i^{r_i}y_i^{s_i},
\end{equation}
where \(\xi\in N^\times\) is a unit outside fixed
places. Indeed the factors on the right account for
the full divisor over \(p\). The exponents are
\(X^{o(1)}\) by their valuation bounds. The logarithmic
height of \(\xi\) is then \(X^{o(1)}\), so the fixed
unit lattice gives \(X^{o(1)}\) possible data in all.
The six conjugates are independent linear coordinates
on the six integral basis variables of \(\gamma\) after
extending scalars to \(\mathbb C\).

Apply \(1,\rho,\rho^2\) to \eqref{eq:mono96f} and
eliminate \(a',b'\), which are fixed by \(\rho\).
This gives a sum of three distinct monomials with
nonzero coefficients, since the positive support is
nonempty and disjoint from its two translates. The
grid bound on the box of side \(O(X^{1/6})\) proves
the first assertion.

For the second assertion let \(\pi=\alpha a+\beta b\).
The ideal norm of \(\mathfrak q\) to \(K\) is
\(\mathfrak p\), so
\[
                 \pi=\lambda N_{H/K}\gamma
\]
with \(\lambda\in K^\times\) a unit outside a fixed set
and of logarithmic height \(O(\log X)\). Its possible
values again number \(X^{o(1)}\). Eliminating \(a,b\)
from the three conjugate equations gives
\begin{equation}\label{eq:pair96f}
         \sum_i A_i' z_i=0,\qquad z_i=x_i y_i ,
\end{equation}
where every \(A_i'\ne0\).

First assume \(w_i=r_i-s_i\) are not all zero.
Since there are at most two positive entries among
\(r_i,s_i\), the vector \(w\) is nonconstant.
For fixed nonzero \(z_i\) eliminate \(y_i=z_i/x_i\).
The polynomial obtained from \eqref{eq:mono96f} by
elimination is now a Laurent trinomial in the \(x_i\)
whose exponent vectors are the three cyclic shifts of
\(w\). They form a triangle in a plane normal to
\((1,1,1)\). Indeed their projections onto the plane
of coordinate sum zero are the rotations of a nonzero
real vector through multiples of \(120\) degrees.
Apply also any nonidentity element of \(V\) to the
eliminated equation before this substitution. It
interchanges \(x_i\) and \(y_i\) at exactly two indices.
Its triangle is obtained by negating those two coordinates
of each exponent, so the normals are not parallel.

Each trinomial with this property is irreducible over
\(\mathbb C\) in the Laurent ring. After removing a
monomial and applying an integral change of basis it has
the form \(a_1+a_2 X^m+a_3 X^bY^n\) with \(m,n>0\)
and all \(a_i\ne0\). Use Eisenstein at any simple
nonzero root of \(a_1+a_2 X^m\) in the Laurent ring
in \(X\), and then invert \(Y\). The two trinomials
cannot be associates by the normals. Their common zero
set therefore has dimension at most one for each fixed
\(z\). Equation~\eqref{eq:pair96f} permits a set of
\(z\)'s of dimension two, giving total dimension at most
three on the six-dimensional torus.

Before substitution the three equations have degrees
\(X^{o(1)}\). Thus the grid argument in
Lemma~\ref{lem:plane95f}, applied to the closure from
the torus in a box of side \(O(X^{1/2})\), gives at most
\(X^{3/2+o(1)}\) vectors. Each determines \(a,b\)
once \(\lambda\) is fixed.

It remains that \(r_i=s_i\) at every index. There is
just one positive pair, of common order \(j\).
For \(S_4\) the transposition \((13)\) fixes \(4\)
and \(K\) pointwise, so fixes \(\alpha a'+\beta b'\).
It interchanges pairs one and two, since on the three
partitions into two pairs it fixes only the one for
\(\delta\). Hence the positive pair is at zero.
For \(A_4\) all three indices are possible and \(K\)
is cyclic. In either case
\[
         \alpha a'+\beta b'=\xi_1(\rho^i\pi)^j
\]
with \(\xi_1\in (KL)^\times\) of fixed support and
logarithmic height \(X^{o(1)}\). Require the right side
to belong to the plane \(\alpha L+\beta L\) by applying
a nonzero \(L\)-linear form killing that plane. This is
a polynomial in \(a,b\) of degree \(j\). If \(j\ge2\)
it is nonzero since its first three coefficient vectors
are nonzero multiples of a common scalar times
\(1,\rho^i\theta,(\rho^i\theta)^2\), a basis over \(L\).
The nonidentities cost \(X^{1+o(1)}\) points in total.

An identity at \(j=1\) is a projective change of
coordinates carrying the three conjugate slopes by
the permutation induced by \(\rho^i\). More explicitly
the matrix taking \((a,b)\) to the coefficients in the
basis \(\alpha,\beta\) is invertible. Applying the
three embeddings over \(L\) to its defining identity
shows that it permutes the three zeros of \(F\) in
\(\mathbb P^1\) by that permutation or its inverse,
according to the direction of the coordinate change.
At \(i=0\) it is projectively the identity. In the
cyclic case the two nontrivial cyclic permutations
define unique projectivities \(M_1,M_2\) over \(\Q\)
because the permutations commute with the Galois action on
the three distinct roots. Neither fixes the rational
point \([1:0]\), since an order-three element of
\(\mathrm{PGL}_2(\Q)\) cannot have a rational eigenline.
This completes the proof.
\end{proof}

\subsection{The parameter and the local tests}

Choose a large prime \(q\) outside the bad set. For \(A_4\)
require the projectivities \(M_i\) to have good reduction
there and to move \([1:0]\) on reduction. Replace seven
by \(q\) as the prime of the large power \(B\) in
Section~\ref{sec:fields94}. In what follows use
\[
        h=4,\quad k=9,\quad
        r=4\ (A_4)\ \text{or}\ 6\ (S_4),\qquad d=3r .
\]
Choose \(\ell>41\) prime outside the bad set and different
from \(q\), with \(\ell\equiv1+r\bmod 2r\). Let \(J\)
be the degree \(r\) subfield of \(\Q(\zeta_\ell)\).
It is totally imaginary and disjoint from \(N\) by
ramification. Restrict \(\mathcal D\) to primes in a
fixed primitive root class modulo \(\ell\). This still
has positive density by Chebotarev. At these primes the
residue degree in \(L\) is two for \(A_4\) and four for
\(S_4\). Neither is divisible by \(r\).

Take the product \(A_0\) of the distinct bad primes,
\(q\) and \(\ell\), and put \(c=A_0^2\).
Construct \(G_*(z,u)=N_{KJ/\Q}(z+\kappa u)\) as in
Theorem~\ref{th:fields94}, with an integral primitive
element \(\kappa\equiv1\bmod A_0\) having positive
real parts and nonzero second and third centred power
sums. The construction works also for nonnormal \(K\).
Indeed for a nonrational integral \(\theta_0\in K\)
the centred second sum is positive and the third is
three times the nonzero norm of
\(\theta_0-\operatorname{Tr}(\theta_0)/3\).
A large multiple of \(\theta_0\) plus an integral field
generator of \(J\), scaled by \(A_0\) and translated
by a large integer one modulo \(A_0\), therefore works.
Set
\[
      U(e)=G_*((ce+A_0)^{2h},1),\qquad
      T(e,w)=3B G_*(cw,U(e)).
\]
Make further finite deletions from \(\mathcal I,\mathcal D\)
at all primes dividing \(A_0\) or the discriminant of
\(G_*(z,1)\). Above \(\mathcal D\) no Frobenius raised to
the residue degree can fix an embedding of \(KJ\), by
restriction to \(J\). At \(\mathcal I\) the residue
degree is one, and a three-cycle acts without fixed
points on the three embeddings of \(K\). Thus the norm
form has no projective root at any permitted place.
The same holds for \(F\) at \(\mathcal I\).

Membership in the two sets of permitted primes can be tested
by decomposition and reduction in fixed number fields.
Write \(\mathcal A\) for the ring allowing all places
of \(\mathcal I\) and every place above \(\mathcal D\).
Keep \(\mathfrak m_s,M_s\) for the numerator ideal and
its norm at \(s\in T(\mathcal A,\mathcal A)\).
The parameter estimates of Theorem~\ref{th:fields94}
apply with these places. To make explicit the use of
partial support, the formula
\[
         \operatorname{ord}(s)=d\min(0,
                2hd\operatorname{ord}(e),\operatorname{ord}(w))
\]
holds at the permitted places individually. Elsewhere
the arguments are integral. The denominator ideal is
therefore the same power of the least common multiple
as in that theorem. The possible denominator ideals have density
zero since they avoid all primes over rational primes
splitting completely in \(NJ\), up to finitely many
exceptions. In particular the number of pairs giving
\(M_s\le V\) is effectively \(O((V/B^4)^{2/d})\)
and is \(o(V^{2/d})\). Above \(A_0\) the only parts
of the numerator are \((3)\) and \((B)\), including
at ramified primes. The proof of isolation uses only
the real bounds, the two centred coefficients, these
ideal estimates and the ball estimate with \(q\) in
place of seven. The factors \(q^{\operatorname{ord}_q(c)}\)
and \(B^{1/d}\) in that estimate are unchanged in form.
Thus at each integer \(e\) the positive \(w\) giving
isolated \(m=T(e,w)\) have lower density at least one
half for an effectively large \(B\), and can be tested
by finite enumeration.

Put \(C_*=A^{k-1}\) and let \(P_k\) be the Taylor
polynomial through degree \(k-1\) at zero of
\(A^k/F(1,m)\). Its coefficients are integers by geometric
expansion since \(F(1,0)=A\). Use the polynomial
\[
 \begin{aligned}
       y&=P_k(m)-m^kY,\qquad
       x=mP_k(m)-m^k(3Z+C_*),\\
       C(m,Y,Z)&=\big(F(y,x)-A^k y^2\big)/m^k .
 \end{aligned}
\]
The division is exact in \(\Z[m,Y,Z]\).
At any ring point the cusp is excluded by \(y\equiv
C_*\bmod3\). The direction \(b/a=x/y\) gives
\[
          y=A^k a^3/F(a,b),\qquad x=A^k a^2b/F(a,b).
\]
For a finite subset of \(\mathcal D\), take the first
list over its union \(P\) with the fixed bad primes.
This is a necessary list for the corresponding ring
also allowing \(\mathcal I\). Indeed outside those bad
primes the two extreme coefficients are units, so at
a prime dividing a locally primitive value of \(F\)
both arguments are units and \(y\) has a pole.
At the places of \(\mathcal I\) the form has no root.
We use a possibly larger list at the bad primes.

Attach the parameters \(s\) satisfying
\eqref{eq:pass93} to each direction, as before. For
necessity use
\[
 y(b/a-s)=s^k(sY-3Z-C_*),\qquad
                     y\equiv C_*\bmod s
\]
at the divisors of \(\mathfrak m_s\), where \(C_*\)
is a unit. At every permitted denominator place
\(\operatorname{ord}(s)\le0\), so \(Y,Z\) are integral
throughout the support of the numerator. As \(3\mid s\)
locally above three, the displayed identity and
\(y\equiv C_*\bmod s\) recover the required precision
modulo \(3\mathfrak m_s^k\).
Conversely for an ordinary pair \(a,b\) with
\(F(a,b)=p\in\mathcal D\) and an ordinary parameter
\(m\), that test suffices to make \(Y,Z\) integral
outside \(p\). At each divisor of \(m\) it gives
\(y\equiv P_k(m)\bmod m^k\) by the Taylor identity,
and the displayed difference then gives the assertion
for \(Z\) including the division by three. At any
remaining prime outside \(p\) all divisions are by units.
The use of the larger list requires no converse at
arbitrary directions.

The resulting full lists are finite and computable
as in Lemma~\ref{lem:list93}. Namely the first-list
unit equation is effective over \(N\) by \cite{GY36}.
At any attached parameter the order of \(b/a-s\)
above three is exactly \(k\operatorname{ord}(s)\).
Thus \eqref{eq:mass93} holds using \(s\ge3\) at every
real embedding, and the effective parameter bound
applies. Increase \(B\) to make the initial full list
empty, since the first list for the fixed bad support
is independent of \(B\).

\subsection{Selecting the denominator}

\begin{proof}[Proof of Theorem~\ref{th:fields96}]
Fix an isolated \(m=T(e,w)\) at ordinary arguments
and the current finite support. Use the box and cutoff
\(L_0\) of Lemma~\ref{lem:pick93} with the full bad
set and all prime divisors of \(A_0\) below the cutoff.
Use the step there with eight in place of four.
Prescribe
\[
 (a,b)\equiv(1,m-m^k)\bmod 3m^k,\qquad
 (a,b)\equiv(0,1)\bmod8 .
\]
At odd ramified primes away from \(3m\) prescribe
\((0,1)\). The norm is a unit at all these primes and
the principal generator satisfies the congruences above.
At \(\ell\) prescribe \(F(a,b)\) equal to the selected
primitive root with \(b\ne0\), by the Hasse bound of
Lemma~\ref{lem:pick93}. At all remaining primes of the
step not dividing \(3m\) use \(b=1\), choosing \(a\)
to give a unit value. This is possible by taking \(a=0\)
if \(A_3\) is a unit. Otherwise the prime exceeds three
and \(A\) is a unit, by coprimality.

For clarity, the rank-two lattice in
\cite[(1.1), Theorem~2]{HBM91} has generators
\(\alpha+3\beta,\beta\). They generate \(\mathfrak a\)
as an ideal, and their sum is totally positive.
For step \(M\) and the chosen translation \(a_0,b_0\),
the ideal generated by \(M\mathfrak a\) and
\(\alpha a_0+\beta b_0\) is precisely \(\mathfrak a\).
Indeed \((\alpha a_0+\beta b_0)\mathfrak a^{-1}\)
is prime to \(M\) by the prescribed unit norms. The
normalisation in that theorem is consequently \(p_0\).
There is no fixed prime divisor off the step, by the
invertible change of variables and coprimality of
\(A,A_3\). Hence there are \(\gg H_1^2/\log X\)
distinct prime values for
\[
 a=a_0+Mu_1,\quad b=b_0+M(3u_1+u_2),\quad
 X<u_i\le X+H_1,\qquad H_1=X(\log X)^{-c_1},
\]
with the exponent in that theorem. The lower constant
is independent of the cutoff, since the normalising
ideal remains fixed and the added primes have no zeros
in the translated form, as in the Euler product argument
of Lemma~\ref{lem:pick93}. Every sufficiently large such
prime lies in \(\mathcal D\) by the Artin calculation.
We have imposed no Frobenius restriction on the prime
values theorem itself.

Discard the exceptional pairs in Lemma~\ref{lem:planes96f}.
The first direction passes at \(m\). In the cyclic
resolvent case neither \(M_i[a:b]\) can pass anywhere,
since every test requires reduction to \([1:0]\) at
\(q\). For the first direction the proof of
Lemma~\ref{lem:pick93} again excludes additional
parameters. Here are the estimates to account for the
different splitting law. At an additional parameter
\(s\ne m\), at a common prime divisor of \(m,\mathfrak m_s\)
the number \(a\) is a unit by primitivity and the residue test.
The tests give \(\operatorname{ord}(b)=\operatorname{ord}(m)
=\operatorname{ord}(s)\). Subtracting the two congruences
gives \(m\equiv s\) to at least \(k\) times this order.
If \(\mathfrak m_s\mid(m)\), isolation therefore gives
\(s=m\). Otherwise the part away from \(m\) has
nontrivial contraction \(R_0\) with prime divisors above
\(L_0\), and
\[
 R_0^4\ge M_s/m^4,\qquad M_s\ll_M X^{1/2}.
\]
The second inequality is \eqref{eq:mass93}. Above
\(M_s=(\log X)^2\) the elementary count is therefore
\[
 O_M\left(H_1^2(\log X)^{-2(k/4-2/d)}
                   +H_1 X^{1/d}\right)=o_M(H_1^2/\log X).
\]
Below that threshold there are at most \(R_0^k\)
allowed pairs modulo \(R_0^k\).
For a prime \(l\) off the step the sieve density is
\((1+(l-1)\nu_l)/l^2\), where \(\nu_l\) is the number
of degree-one primes of \(K\) over \(l\) outside the
fixed bad set. The product of the complementary factors
up to \(z\) before removal of the step primes is
\(\asymp 1/\log z\), by Mertens' theorem for \(K\)
since prime ideals of larger degree have convergent
reciprocal sum. Thus precisely the same upper sieve as
in Lemma~\ref{lem:pick93} applies. Its errors sum to
\(o_M(H_1^2/\log X)\), and its main loss divided by
\(H_1^2/\log X\) is bounded by
\[
      O\left(m^{k-1}\log L_0
                 \sum_{M_s>L_0} M_s^{-2}\right)
           \ll m^{k-1}\log L_0\,L_0^{2/d-2}.
\]
This tends to zero with \(L_0\) before choosing \(X\).
The prime selection is proved.

Use the recursion of Theorem~\ref{th:dense93}, with
\(w_{e,j}\) the \((j+1)\)-st positive \(w\) giving an
isolated parameter at \(e\). The first estimate of
Lemma~\ref{lem:planes96f} leaves infinitely many auxiliary
primes of \(\mathcal D\) which do not enlarge the first
list. Insert one at each stage, and require the \(j\)-th
selected prime to exceed \(2^{j^2}\) and all earlier ones.
Each search terminates by the preceding proof and the
finite lists. Every point over the largest ring appears
on some finite full list. Conversely all designated
points have \(Y,Z\) integral outside the corresponding
prime \(p\), and of order \(-1\) there. Indeed \(p\nmid m\)
by the local test for the tag and \(p\nmid ab\) since
\(p\) divides neither extreme coefficient and the pair
is primitive. Also \(p\nmid3A\). They therefore belong to the smallest
ring. Choose the pairs with \(3.9<b/a<4.1\).
Then \(x,y\) are positive and bounded independently of
\(m,p\) by their formulas in the ratio \(b/a\). The coefficient of
\(m^{k-1}\) in \(P_k\) is \(C_*\) times the complete
homogeneous symmetric polynomial of even degree \(k-1\)
in the three conjugates of \(\theta\), so it exceeds
\(C_*\). Increasing the fixed lower bound on \(B\)
ensures \(Y,Z>0\). The term \(-A m^{2k}Y^3\) attains
witness degree \(2dk+3\), proving the stated degrees.
\end{proof}

\begin{corollary}\label{cor:allquartic96f}
For every totally real quartic field one can realise
the counts of Theorem~\ref{th:fields96} on a ring
\(\mathcal O_L[S^{-1}]\) with rational prime support,
with at most three witnesses and witness degree at most
\(615\). The same points persist after allowing an
additional recursive set of prime ideals of density at
least \(1/3\).
\end{corollary}
\begin{proof}
The remaining transitive quartic groups are cyclic,
Klein four and dihedral of order eight. Use
Theorem~\ref{th:fields95} or apply
Corollary~\ref{cor:eight95f} in the normal closure
and restrict to \(L\). In these cases inversion of the
rational primes inert in the cyclic cubic of
Section~\ref{sec:dense93}, up to the stated deletions,
gives ideal density \(2/3\): its compositum with the
normal closure has product Galois group, so the
Frobenius condition in the cubic field is independent
of the number of fixed letters in the quartic action.
The average of this number is one by transitivity.
\end{proof}

\clearpage
\appendix
\section{The upper sieve used for the prime selection}
\label{app:sieve93}
We record the calculation behind Lemma~\ref{lem:pick93}.
In this appendix use \(Z,H,L,r,J\) for the box parameter,
side, small prime cutoff, contracted modulus and its
\(k\)-th power, respectively. The allowed pairs occupy
\(A_0\le J\) classes modulo \(J\). Put \(g(l)\) equal to
the fraction of pairs annihilating the binary form mod \(l\).
As shown there, \(g(l)\le4/l\) and the product of the
\(1-g(l)\) through \(y\) is comparable to \(1/\log y\).

Use squarefree \(d\le D=Z^{1/40}\) supported on
\(L<\ell\le D^\delta\), \(\ell\nmid r\), with
\(0<\delta<1\) a sufficiently small absolute constant.
Extend \(g\) multiplicatively to squarefree integers.
For \(k\) a least common multiple of two such \(d\),
the count in the allowed classes with \(k\mid F(a,b)\)
is
\[
       (A_0H^2/J^2)g(k)+O(Hk+Jk^2).
\]
There are \(A_0 k^2g(k)\) residue pairs modulo \(Jk\)
by the Chinese remainder theorem. Count each coordinate
up to an error of one to get this formula.

For completeness put \(h(\ell)=g(\ell)/(1-g(\ell))\),
extend multiplicatively, and let
\(G=\sum_{d}h(d)\) over the indicated indices.
Choose real weights by the triangular equations
\[
          \sum_{d:\,j\mid d}\lambda_d g(d)
                           =\mu(j)h(j)/G .
\]
Inversion gives \(\lambda_1=1\) and
\(|\lambda_d|\le1/g(d)\le d^2\). The quadratic form
\(\sum_{d,e}\lambda_d\lambda_e g([d,e])\)
equals \(1/G\), by inserting
\(1/g((d,e))=\sum_{j\mid(d,e)}1/h(j)\).
Majorise the prime indicator by
\((\sum_{d\mid F(a,b)}\lambda_d)^2\), valid since
the prime values exceed \(D\). The count is at most
\[
        \frac{H^2}{JG}+O(H D^8+J D^{10}).
\]
In the full Euler product for \(G\), before truncation
at \(D\), the weighted mean of \(\log d\) is
\(\sum_\ell g(\ell)\log\ell\ll\delta\log D\).
Thus at least half the mass survives for small fixed
\(\delta\). By the product estimate and
\(\prod_{\ell\mid r}(1-g(\ell))^{-1}\le r\)
we obtain \(G\gg\log Z/(r\log L)\).
This gives the claimed estimate.
\section[Height at bounded prime support]{A height bound with a bounded number of prime divisors}
\label{sec:smallrad36}

We need a uniform estimate while the primes in a unit equation
vary. The number of primes can be held fixed during each search.
R.~Zhang~\cite{ZRad36} gives a stronger result without this
restriction. H.~Pasten~\cite[Theorem 1.1]{Pasten36} gives a
quantitative improvement. We include a proof of just the special
case needed here. It uses Zhang's interpolation by finite
differences and Pasten's weighted evaluation set, determinant
and congruence corrections~\cite[Lemmas 2.1, 3.1 and \S5]{Pasten36}.
We keep the interpolation dimension fixed, so a fixed number
of boxes suffices for all the rounding errors. This avoids any
estimate for a product of valuations. A finite trigonometric
polynomial will suffice to choose the interpolation prime.

\begin{lemma}\label{lem:rad36}
Fix \(s\ge1\) and \(\varepsilon>0\). For coprime positive
integers \(a,b\) put \(c=a+b\), \(R=\operatorname{rad}(abc)\)
and \(H=\log c\). If \(\omega(abc)\le s\), then
\[
                         H<R^\varepsilon
\]
for all sufficiently large \(R\), uniformly in the primes.
Consequently \(H\le X^{o(1)}\) uniformly when
\(\omega(abc)\le s\) and all primes of \(abc\) are at most \(X\).
In particular the absolute values of the prime exponents in
rational solutions of \(u+v=1\) supported on any such set of
at most \(s\) primes are bounded by \(X^{o(1)}\).
\end{lemma}

\begin{proof}
Take \(0<\varepsilon\le1\) and fix an integer
\(m>3000/\varepsilon\). We first establish the interpolation
estimate with this fixed \(m\). Multi-indices are nonnegative,
\(|y|=\sum_i y_i\), and \(w^y=\prod_i w_i^{y_i}\), with
\(0\le i<m\).

\paragraph{An evaluation set.}
For a prime \(q\) and integers \(v_i\equiv i\bmod m\),
\(|v_i|\le mq/2\), set
\[
 D=(m+1)q,\qquad K=(m+2)q,\qquad
 V=\{(x,y)\in\Z\times\mathbb N^m:
          |y|\le K,\ 0\le mqx+v\cdot y<K\}.
\]
Write \(\mathcal V\) for \(V\) together with its translate
by one in the \(x\)-direction. Give \(x\) weight \(q\) and
each \(y_i\) weight one. Evaluation on \(V\) is injective on
rational polynomials of weight less than \(D\).

Indeed, suppose such a nonzero polynomial \(P\) vanishes on \(V\).
On the larger set given by \(y\ge0,\ mqx+v\cdot y\ge0\),
its values have bounded denominators and some value is nonzero,
by first varying \(x\) and then the \(y_i\).
Scale \(P\) so these values are integral and at least one
is prime to \(q\). On \(\F_q[u,T_0,\ldots,T_{m-1}]\) define
a linear functional by sending \(u^jT^y\) to zero unless
\(j\equiv v\cdot y\bmod mq\), in which case use
\[
                 P((j-v\cdot y)/(mq),y)\bmod q .
\]
This functional is nonzero. For nonnegative \(a_i\equiv v_i\bmod mq\)
consider the ideal
\[
 I=(u^m-1,\ u^{a_i}T_i-1\ (0\le i<m)).
\]
Multiplication of a monomial by \(u^{mq}-1\) gives a
first difference in \(x\) under the functional. Each factor
\(u^{a_i}T_i-1\) gives a difference shifting \(y_i\) by one
and \(x\) by \((a_i-v_i)/(mq)\). These operations preserve
the support congruence and lower polynomial weight by at
least \(q\) and one, respectively, before reduction.
Since \((u^m-1)^q=u^{mq}-1\), any product of \(K\)
generators has enough such differences to annihilate \(P\),
even after leaving at most \(q-1\) factors of \(u^m-1\)
unpaired with a full block. Thus the functional kills \(I^K\).

With subscripts read cyclically, the same ideal is generated by
\(T_0-1\) and the \(uT_i-T_{i-1}\). Both presentations
impose \(u^m=1\) and \(T_i=u^{m-i}\) and follow from them.
The \(T_i\) therefore span the quotient by \(I\).
Reducing coefficients successively modulo \(I\) shows that
modulo \(I^K\) it suffices to take one \(T_i\) times fewer than
\(K\) of the latter generators. Every monomial so obtained
has \(j<K\) and \(|y|\le K\). Whenever the support congruence
holds it evaluates at a point of \(V\). This would make
the functional zero, proving injectivity.

\paragraph{The determinant estimate.}
Call a rational number a \(Q\)-unit if its numerator and
denominator are prime to the integer \(Q\ge2\). Suppose
\(z,w_i\) are \(Q\)-units with \(z\ne1\) and
\[
 z\equiv1\bmod Q^q,\qquad
 \rho_i w_i\equiv\rho_*\bmod Q ,
\]
where the \(\rho_i,\rho_*\) are positive integer \(Q\)-units
at most \(\exp(t)\), with \(0\le t\le\log Q\).
Let \(h\) be the logarithm of the largest absolute entry
of the primitive integral vector proportional to
\((z^x w^y)_{(x,y)\in\mathcal V}\). We claim that
\begin{equation}\label{eq:radheight36}
              \frac{\log Q-t}{2}
                \le \frac hD+\frac{t}{m+1}+O_m(1).
\end{equation}
Write \(n=x+\lceil K/2\rceil\), so \(0\le n=O(D)\)
on \(\mathcal V\). The primitive entries are
\(b_{x,y}=\gamma z^n w^y\) for a single \(Q\)-unit
\(\gamma\), by primitivity. With columns indexed by \(\mathcal V\) and
multi-index binomials denoting products, take integral rows
\[
 \begin{aligned}
 A_{r,\nu}&=\binom nr\binom y\nu
                 &&(qr+|\nu|<D),\\
 B_\beta&=b_{x,y}\binom y\beta
                 \rho_*^{K-|y|}\rho^{y-\beta}
                 &&(|\beta|<D/2).
 \end{aligned}
\]
In the second row set an entry to zero unless \(y\ge\beta\).
Put \(f_i=\rho_iw_i/\rho_*\). A rational relation would give
\(P(x,y)+z^n f^y G(y)=0\), with \(P\) of weight less than
\(D\) and \(G\) of degree less than \(D/2\). Subtracting
\(z\) times this equation from its translate in \(x\) shows
that \(P(x+1,y)-zP(x,y)\) vanishes on \(V\). It is identically
zero, so comparison of top weights gives \(P=0\), and then
\(G=0\) by injectivity. The binomial bases in the two rows
imply independence.

Take a nonzero square minor using all rows. By the binomial
theorem each \(B_\beta\) is a sum of rows
\[
  \gamma\rho_*^{K-|\beta|}w^\beta
  \binom{\nu}{\beta}(z-1)^r(f-1)^{\nu-\beta} A_{r,\nu}
                 \qquad(r\ge0,\ \nu\ge\beta)
\]
where we extend the formula for \(A_{r,\nu}\) to all weights.
The sum truncates on the finite column set. Subtract the terms
of weight less than \(D\), using coefficients with denominators
prime to \(Q\). The remaining row is divisible by \(Q^{D-|\beta|}\)
in this localisation. Thus the original integral determinant
is divisible by \(Q^{\sum_\beta(D-|\beta|)}\).

There are \(\asymp_m D^m\) rows of the second kind and
\(O_m(D^m)\) of the first, since \(r\le m\) there.
The entries of the first kind are at most \(\exp(O(D))\),
and those of the second at most
\(2^K\exp(h+(K-|\beta|)t)\) in absolute value.
The determinant expansion, with \(N_1\) the number of second
rows, gives
\[
 \sum_\beta (D-|\beta|)(\log Q-t)
       \le N_1(h+qt)+O_m(DN_1).
\]
Here the logarithm of the factorial of the matrix size is
\(O_m(N_1\log D)\). This proves~\eqref{eq:radheight36}.

\paragraph{Congruences from a large triple.}
We allow any upper bound \(W\ge\log R\) to handle small
radicals at the same time. Suppose that along a sequence
with \(W\to\infty\) we have \(H\ge\exp(\varepsilon W)\).
Arrange \(a\le b\), let \(\alpha_k\) run through the at most
\(s\) primes of \(ab\), and write
\[
 z=-a/b=-\alpha^{e},\qquad A=\max_k|e_k|,\qquad
 (H-\log2)/W\le A\le H/\log2 .
\]
The lower bound follows from \(b\ge c/2\).
Set
\[
 d=\lfloor H/(2W)\rfloor,\quad
 Q_0=\prod_{p\mid c}p^{\lfloor v_p(c)/d\rfloor},\quad
 G=\min\{(\log A)/4,(\log Q_0)/2\}.
\]
Then \(Q_0^d\mid c\), and
\(H-dW\le d\log Q_0\le H\), hence \(W\le\log Q_0\le3W\)
for large \(W\). In particular \(G\ge\varepsilon W/8\).

For \(1\le j<\sqrt A\) round the components of \(je/A\)
to form an integral vector \(b(j)\). Partition the error
vectors \(b(j)-je/A\) into \(O_{m,s}(1)\) boxes of side
at most \(1/m\). Group the pairs
\[
                (j,\rho),\qquad 1\le\rho\le Q_0\exp(-G),
\]
by box and by the residue of \(\rho\alpha^{b(j)}\) modulo
\(Q_0\). One group has
\(N\gg_{m,s}\sqrt A\exp(-G)\ge c_{m,s}A^{1/4}\) members
for some \(c_{m,s}>0\). Its \(j\)'s are distinct, since for
fixed \(j\) the allowed \(\rho\)'s are distinct modulo \(Q_0\).
Their gcd with \(Q_0\) is the same for all \(\rho\), as
\(\alpha^{b(j)}\) is a unit there. Divide all corrections
\(\rho\) and \(Q_0\) by this common gcd, calling the new modulus
\(Q\) and keeping \(\rho\) for the new corrections. We now have
\[
 Q^d\mid c,\qquad 1\le\rho\le Q\exp(-G)=\exp(t),\qquad
 \rho\alpha^{b(j)}\ \text{constant and invertible modulo }Q .
\]

\paragraph{Choosing \(q\).}
Let \(J\) denote the selected set of \(j\)'s. We need a prime
\(d/4<q\le d\) for which the classes \(qj/A\) meet every open
arc of radius \(\xi=1/(4m)\) in \(\mathbb R/\Z\).
Here is a direct second moment argument. For fixed \(h\ge1\) put
\(S_h(r)=\sum_{j\in J}\exp(2\pi\mathrm i hrj/A)\).
Orthogonality over a period and periodicity give
\[
        \sum_{1\le r\le d}|S_h(r)|^2\le (A+d)hN ,
\]
since each \(j\) has at most \(h\) matches modulo \(A\)
after multiplication by \(h\).
Fix an integer \(L>1/\xi^2\). Except for
\(O_m((A+d)/N)\) integers \(r\le d\), all
\(|S_h(r)|<N/(4L)\) for \(1\le h<L\). For these good \(r\)
and every real \(\theta\), expansion of the square gives
\[
 \frac1N\sum_{j\in J}
 \frac1L\left|\sum_{h=0}^{L-1}
       \exp(2\pi\mathrm i h(rj/A-\theta))\right|^2
                    >\frac12 .
\]
Outside the indicated arc about \(\theta\), the individual
normalised squares are at most \(1/(4L\xi^2)\), by the
geometric sum formula. Thus no such arc is empty.

There are \(\gg d/\log d\) primes in \((d/4,d]\).
For completeness, writing \(\vartheta(n)=\sum_{p\le n}\log p\),
the primes between \(\lceil n/2\rceil\) and \(n\), excluding the
lower endpoint, divide \(\binom n{\lfloor n/2\rfloor}\).
Iteration gives \(\vartheta(n)\le2n\log2+O(\log n)\).
The same binomial is at least \(2^n/(n+1)\), and its valuation
at \(p\) is at most \(\lfloor\log n/\log p\rfloor\) by the
factorial formula. Hence
\(\vartheta(n)\ge n\log2-O(\sqrt n\log n)\) upon removing
higher prime powers. The asserted count follows by subtraction.
The exceptional integers are \(o(d/\log d)\), since
\(A/d=O(W)\), \(\log d=O(\log A)\) and
\(W=O_\varepsilon(\log A)\). The required prime therefore exists.

\paragraph{Final height comparison.}
Fix one selected pair \((j_*,\rho_*)\). For \(0\le i<m\)
choose a selected pair \((j_i,\rho_i)\) with
\(q(j_i-j_*)/A\) within \(\xi\) of \(i/m\) modulo one.
Set \(\lambda_i=(j_i-j_*)/A\) and
\(w_i=\alpha^{b(j_i)-b(j_*)}\).
We can choose \(v_i\equiv i\bmod m\) with
\[
           |\lambda_i-v_i/(mq)|\le1/(4mq).
\]
Since \(|\lambda_i|\le A^{-1/2}\), we have \(|v_i|\le mq/2\)
eventually. The selected congruences give
\(\rho_iw_i\equiv\rho_*\bmod Q\), and \(z-1=-c/b\)
is divisible by \(Q^q\) since \(q\le d\).

On \(\mathcal V\) the range of \(x+\lambda\cdot y\)
has length at most \(1+K/(mq)+K/(2mq)\le4\).
The exponent of \(\alpha_k\) in \(|z^xw^y|\) equals
\[
       e_k(x+\lambda\cdot y)+
           \sum_i y_i\big(b_k(j_i)-b_k(j_*)-\lambda_i e_k\big).
\]
The summands in parentheses are bounded in modulus by \(1/m\)
by the common box. Thus the range of this exponent has
length at most \(4|e_k|+2K/m\).
Subtracting each minimum exponent gives primitive integral
coordinates up to signs. Consequently
\[
               h\le4\log(ab)+2KW/m\le8H+2KW/m .
\]
Since \(H/q\le12W\) eventually, \(K/D\le2\) and
\(t\le3W\), inequality~\eqref{eq:radheight36} now yields
\[
 \varepsilon W/16\le G/2
      \le 103W/m+O_m(1).
\]
This contradicts the choice of \(m\).

Taking \(W=\log R\) gives the first assertion. Taking
\(W=s\log X\ge\log R\) and allowing arbitrarily small
\(\varepsilon>0\) gives the second, even for bounded \(R\).
Clearing denominators in \(u+v=1\),
removing the common factor and rearranging signs gives such
a coprime triple. Every prime exponent of \(u,v\) is bounded
in absolute value by \((\log c)/\log2\).
\end{proof}

For an actual computation on a given finite support one may
instead use the explicit bound of Gy\H ory and Yu~\cite[Theorem 1]{GY36}.
This separates the finite test from the asymptotic estimate.

\subsection{A height estimate for finitely many translates}

We use the interpolation method of Zhang and
Pasten~\cite{ZRad36,Pasten36} in the form proved in
Section~\ref{sec:smallrad36}. For a more general number field
claim see also T.~Tanaka's preprint
\href{https://hexagonmath.org/pdf/2612.02221v1}{\emph{An
Unconditional Sub-Exponential \(abc\) Inequality over Arbitrary
Algebraic Number Fields}}. The argument here needs neither
that claim nor a linear \(abc\) inequality.

\begin{lemma}\label{lem:heights88}
Fix \(K\) of degree \(d\), a finite set of at least \(d+1\)
distinct elements \(a\) of \(K\), and \(s\). Suppose all \(x-a\)
are nonzero and their finite divisors together are supported
above at most \(s\) rational primes at most \(X\). Then
the absolute logarithmic height of \(x\in K\) is at most
\(X^{o(1)}\), uniformly in these primes.
\end{lemma}

\begin{proof}
Use the usual absolute values on \(K\),
normalised for the product formula. For a nonzero integral
ideal \(\mathfrak a\) write
\(L(\mathfrak a)=d^{-1}\log N\mathfrak a\).
Suppose along a sequence with \(W=\log X\to\infty\) that
\(H=h(x)\ge\exp(\epsilon W)\) for some \(\epsilon>0\).

At each archimedean embedding at most one of the shifts
can satisfy
\(
 |\sigma(x-a)|<c\max(1,|\sigma x|)
\)
for a sufficiently small fixed \(c>0\).
Indeed outside a fixed disc all the distances are large,
and inside it use the minimum spacing. Choose \(a\) avoiding
every such exception and choose a second shift \(a'\ne a\).
Put \(z_0=(x-a')/(a-a')\). Thus \(h(z_0)=H+O(1)\), and
\(1-z_0\) has finite positive valuation mass
\[
 \sum_{\mathfrak p}
       \max(0,\operatorname{ord}_{\mathfrak p}(1-z_0))
                          L(\mathfrak p)=H+O(1).
\]
This follows by computing the height of \(1/(1-z_0)\),
whose archimedean contribution is bounded. Allow also the
fixed primes in the shift differences.

Let \(h_K\) be the class number and \(\mu\) the number of
roots of unity in \(K\). Put \(z=z_0^{h_K\mu}\).
For each prime ideal in the divisor of \(z_0\) choose a
generator of \(\mathfrak p^{h_K}\) whose archimedean log
coordinates are \(O_K(1+L(\mathfrak p))\). This follows
by subtracting the weighted mean and reducing modulo the lattice
of ordinary units in the product formula hyperplane.
Together with fundamental units these give a list \(\alpha\)
of bounded length such that
\[
 z=\alpha^e,\qquad
 \sum_i h(\alpha_i)\ll W,\qquad
 \sum_i |e_i|h(\alpha_i)\ll H,\qquad
 H/W\ll A:=\max_i|e_i|\ll H .
\]
Indeed the contribution from the finite places satisfies
\[
 \sum |\operatorname{ord}_{\mathfrak p}(z_0)|L(\mathfrak p)
 \le 2h(z_0).
\] The remaining unit in the expression for
\(z_0^{h_K}\) has height \(O(H)\), so its coordinates in
the fixed unit lattice are \(O(H)\).
Raising to \(\mu\) removes the torsion. The lower bound
for \(A\) follows from \(h(z)=h_K\mu h(z_0)\).

Let \(C\ge1\) be fixed so large that the sum of
\(L(\mathfrak p)\) over the positive divisor of \(1-z_0\)
is at most \(CW\). Write
\[
 D_0=\lfloor H/(3CW)\rfloor,\qquad
 \mathfrak q_0=
   \prod_{\operatorname{ord}_{\mathfrak p}(1-z_0)>0}
   \mathfrak p^{\lfloor\operatorname{ord}_{\mathfrak p}(1-z_0)/D_0\rfloor}.
\]
Then \(L(\mathfrak q_0)\asymp W\) by the mass estimate
and rounding. All the \(\alpha_i\) are units at
\(\mathfrak q_0\) and \(z\equiv1\bmod\mathfrak q_0^{D_0}\).
The constants in these comparisons are independent of the
interpolation dimension \(m\) below.

Fix \(m\ge3\). For integers \(1\le j<\sqrt A\) round
\(je/A\) to an integral vector \(b(j)\). Group the errors
by boxes of side \(1/m\). Put
\[
 G=\min\{(\log A)/(4d),L(\mathfrak q_0)/2\}\gg_\epsilon W .
\]
For every \(j\) use all nonzero algebraic integers \(\rho\)
with every archimedean modulus at most
\(\exp(L(\mathfrak q_0)-G)\). By lattice counting there are
\(\gg_K N\mathfrak q_0\exp(-dG)\) choices. For fixed \(j\)
their products \(\rho\alpha^{b(j)}\) are distinct modulo
\(\mathfrak q_0\), by the norm bound on a difference.
Grouping also by this residue gives one box and residue
with a set \(J\) of \(\gg_m A^{1/4}\) distinct indices.

All the corrections in this group have the same ideal
\(\mathfrak g=(\rho,\mathfrak q_0)\).
Set \(\mathfrak q=\mathfrak q_0/\mathfrak g\).
Choose an integral ideal \(\mathfrak b\) of bounded norm
in the class of \(\mathfrak g\), coprime to \(\mathfrak q_0\).
Indeed one may fix in each class more pairwise coprime
representatives than the bounded number of primes in
\(\mathfrak q_0\), by ideal approximation.
Choose \(\gamma\) with \((\gamma)\mathfrak g=\mathfrak b\)
and every archimedean modulus
\(\ll_K\exp(-L(\mathfrak g))\), again by balancing with units.
After multiplying each correction by \(\gamma\), they are
integral, units at \(\mathfrak q\), and their products
with \(\alpha^{b(j)}\) agree modulo \(\mathfrak q\).
Their archimedean moduli are bounded by \(\exp(t)\) with
\[
             0\le t\le L(\mathfrak q)-G+O(1).
\]
In particular \(L(\mathfrak q)\gg_\epsilon W\).

Use the prime selection argument in the proof of
Lemma~\ref{lem:rad36} with \(D_0\) in place of its upper
endpoint \(d\). Indeed \(A/D_0=O(W)\),
\(\log D_0=O(\log A)\) and \(W=O_\epsilon(\log A)\), so
the same second moment excludes \(o(D_0/\log D_0)\) integers.
There is a prime \(D_0/4<q\le D_0\) such that the classes
\(qj/A\), \(j\in J\), meet every open arc of radius \(1/(4m)\).
Fix \(j_*\in J\). As there, choose \(j_i\in J\), \(0\le i<m\),
and put
\[
  \lambda_i=(j_i-j_*)/A,\qquad
  w_i=\alpha^{b(j_i)-b(j_*)},\qquad
  |\lambda_i-v_i/(mq)|\le1/(4mq),\qquad v_i\equiv i\bmod m.
\]
Here \(|v_i|\le mq/2\) for large \(X\).
Writing \(\rho_i,\rho_*\) for the corrected integers gives
\(\rho_i w_i\equiv\rho_*\bmod\mathfrak q\).

For clarity, the determinant estimate \eqref{eq:radheight36}
over \(K\) in this notation reads
\[
       \frac{L(\mathfrak q)-t}{2}
            \le \frac{h_*}{D}+\frac{t}{m+1}+O_m(1).
\]
Here \(D=(m+1)q,\ B=(m+2)q\), and \(h_*\) is the logarithmic
projective height of
\((z^u w^y)_{(u,y)\in\mathcal V}\) for the same evaluation
set with bound \(B\). To see this, use the rows of that proof
with \(b_{u,y}=z^{u+\lceil B/2\rceil}w^y\), without making
the vector primitive. The injectivity of rational evaluation
persists over \(K\) by rank, and row independence uses only
\(z\ne1\). At the primes of \(\mathfrak q\) the binomial row
subtraction gives divisibility by
\(\mathfrak q^{\sum_\beta(D-|\beta|)}\) with local unit
denominators. There the local maximum of the \(b_{u,y}\)
is one. At every other finite place the determinant is bounded
by this local maximum raised to the number of second rows.
At infinity use the same row estimates with the local
maximum, the bound \(\exp(t)\) on each correction, and
the normalised archimedean weights. The product formula for
the nonzero minor now gives precisely the displayed estimate.

On \(\mathcal V\) the range of \(u+\lambda\cdot y\) has
length at most four. Hence the exponent of each \(\alpha_i\)
has range of length at most \(4|e_i|+2B/m\) by the common
error box. Translating each exponent interval to start at
zero only rescales the projective vector. Therefore
\[
       h_*\le\sum_i(4|e_i|+2B/m)h(\alpha_i)
             \ll H+BW/m .
\]
Since \(H/q\ll W\), the determinant estimate gives
\(G/2\le C'W/m+O_m(1)\) with \(C'\) independent of \(m\).
Choosing \(m\) sufficiently large and then letting \(X\)
grow gives the required contradiction.
\end{proof}

\begin{lemma}\label{lem:twounits88}
Fix \(K\), \(0\ne\Delta\in\Z\) and \(s\). If \(u,u+\Delta\)
are nonzero and their finite divisors are supported above at
most \(s\) rational primes at most \(X\), then
\(h(u)\le X^{o(1)}\) uniformly, for the absolute logarithmic
height.
\end{lemma}
\begin{proof}
Suppose \(H=h(u)\ge X^\epsilon\) along a sequence, and
put \(W=\log X,\ z_0=-u/\Delta\). As in the generator
construction of Lemma~\ref{lem:heights88},
\(z_0^{h_K\mu}\) is a product of a bounded number of
algebraic numbers of heights \(O(W)\) with integer
exponents \(O(H)\). Here \(h_K\) is the class number
and \(\mu\) is the number of roots of unity in \(K\).
The fixed prime divisors of \(\Delta\) are harmless.
At any embedding \(\sigma\), if \(|1-\sigma z_0|<1/2\),
apply Matveev's complex logarithm bound
\cite[Corollary 2.3]{Matveev88} to the logarithm of the
product. Use principal logarithms of the factors and add
an integer multiple of \(\log(-1)=\mathrm i\pi\) to take
the principal argument, with coefficient \(O(H)\).
The form is nonzero since \(h(z_0)=H+O(1)\).
The bound gives
\[
     \log^+ |1-\sigma z_0|^{-1}
                 \ll W^{O(1)}\log(2H)=o(H).
\]
Indeed sufficiently close to one the resulting logarithm
has modulus \(O_K(|1-\sigma z_0|)\), and outside that
neighbourhood the assertion is immediate.
Computing the height of \(1/(1-z_0)\) therefore gives
\[
 \sum_{\mathfrak p}\max(0,\operatorname{ord}_{\mathfrak p}
                (1-z_0))L(\mathfrak p)=H+o(H),
 \qquad L(\mathfrak p)=[K:\Q]^{-1}\log N\mathfrak p .
\]
The support of \(1-z_0\) also has bounded size.
From the choice of \(D_0=\lfloor H/(3CW)\rfloor\)
onwards the proof of Lemma~\ref{lem:heights88} now applies
verbatim. The rounded ideal still has logarithmic norm
between constant multiples of \(W\), since the change
in the mass divided by \(D_0\) is \(o(W)\). This gives the
same contradiction.
\end{proof}

\section{Quadratic equations over the selected rings}
We record the uniform reduction from the accompanying
manuscript~\cite{Full56}. It explains why the insertion
of auxiliary primes is needed.
\begin{definition}\label{def:rank89}
Fix \(K\) and an infinite recursive set \(S\) of its prime
ideals. Write \(Q_r(B_S)\) for solubility of one polynomial
over \(\mathcal O_K\) of degree at most two in any finite
number of unknowns in \(B_S\), with quadratic part of
rank \(r\) over \(K\). Denote their union by \(Q(B_S)\).
The coefficients may equivalently lie in \(K\), by clearing
denominators. For \(a\in K^\times\) let
\[
 \mathcal N_S(a)\quad\Longleftrightarrow\quad
       a\notin K_v^{\times 2}\text{ for some }v\in S .
\]
For a finite Galois extension \(E/K\) and a conjugacy class
\(C\), let \(\Phi_S(E,C)\) ask whether some \(v\in S\)
unramified in \(E\) has arithmetic Frobenius in \(C\).
A positive truth table is a computable finite expression in
the answers to queries, using only conjunction, disjunction
and the two truth constants.
\end{definition}

\subsection{Quadratic equations by rank}

We give details of the reduction because the primes inverted
here need not include all the places above a rational prime.
We use the local and global representation theorems of
Colliot-Th\'el\`ene and Xu~\cite{CTX}, the quaternion norm
and approximation theorems in~\cite{Voight}, and ray class
reciprocity~\cite{MilneCFT}. All fields are given by exact
arithmetic in finite bases. The finite computations below
can use ordinary algorithms for ideals, units and class groups.
For clarity, a ray group can be computed from a class group,
unit residues and signs. A required ray field can also be
found by enumeration. Enumerate abelian extensions of the
computed ray group order and test that their conductors
divide the modulus by the local ramification groups and the
real places. The existence and uniqueness theorems of class
field theory identify the result. To compute an Artin map,
factor coprime ideal representatives and compute Frobenius.

\begin{proposition}\label{prop:quad89}
Uniformly for \(S\) as above, the ranks other than two and
three are jointly decidable. Rank three reduces to at most
one positive query to \(\mathcal N_S\). Rank two reduces by
a positive truth table to \(\Phi_S\), with the tests for
primes in a specified finite set made directly using \(S\).
\end{proposition}

\begin{proof}
Complete squares and clear denominators to obtain affine
coordinates \(y=Dx+t\) with \(D,t\) integral over
\(\mathcal O_K\), \(\det D\ne0\), and equation
\[
         q(y_1,\ldots,y_r)+\sum_{j>r}\lambda_j y_j=c,
           \qquad q=\sum_{i=1}^r a_i y_i^2
\]
with integral coefficients and \(a_i\ne0\). 
Describe the image of \(B_S^n\) inside \(B_S^n\) by
enumerating its residues modulo \(m B_S\), where \(mD^{-1}\)
is integral. This is exact because adding \(m B_S^n\)
preserves the image. The quotient is the product of the
finite local quotients at \(v\mid m,\ v\notin S\).
Work with one resulting coset at a time. If a radical
variable has a nonzero linear coefficient \(\lambda\),
test the equation modulo \(m\lambda B_S\). Correct the
error by changing that variable by a multiple of \(m\).
Otherwise discard the free coordinates. Constants and
one-variable equations are decidable directly. We are left with
\begin{equation}\label{eq:ball89}
  q(y)=c,\qquad y\in a+m B_S^r,\qquad
  q(y)=\sum_{i=1}^r A_i y_i^2,\qquad A_i\ne0 ,
\end{equation}
where \(a\) is integral and all coefficients are integral.

For \(c=0\) test the origin. A split binary cone gives two
lines, handled by linear algebra over \(K\) and congruences
in fractional ideals. In detail, on a line \(y=t u\) the
allowed \(t\)'s are intersections of translates of fractional
ideals at the noninverted places. Only finitely many places
differ from the integral condition, and the Chinese remainder
theorem in a fractional ideal suffices. For \(r\ge3\) test
isotropy by Hasse--Minkowski. In the isotropic case weak
approximation on the nonzero cone follows from the dense
chart \(uv=q'(w)\), \(u\ne0\), obtained by splitting a
hyperbolic plane. This chart is dense at smooth local points
by local parameters. At a place admitting zero in the coset
one may scale down a nonzero isotropic vector. Approximate
at the finitely many noninverted places dividing \(m\),
then multiply by an algebraic integer congruent to one
there to the required precision and clearing the remaining
denominators elsewhere. The ideals involved are coprime.

For \(c\ne0,\ r\ge3\) test existence over \(K\) by applying
Hasse--Minkowski to \(q\perp\langle-c\rangle\), using a
hyperbolic chart to avoid a zero last coordinate. Find a
point \(e\) by enumeration. At noninverted finite places
require the local integral coset in \eqref{eq:ball89}.
Only primes of \(m\) or poles of \(e\) can cause a failure.
A failed local test is detected at finite precision by
compactness. At any smooth solution one partial derivative
has finite valuation \(t_0\), so an approximate zero to
valuation greater than \(2t_0+h\) certifies a lift retaining
precision \(h\). This also handles the preceding cone test
on a coset excluding zero.

In rank at least four take a good odd \(v_0\in S\), where
\(q\) is isotropic by reduction and lifting. Multiply \(e\)
by \(\delta\in\mathcal O_K\) supported on \(S\) to clear
its poles there, taking generators of principal powers of
the finitely many necessary prime ideals. For the target
\(\delta^2 c\) use \(\delta e\) at inverted places and
multiply the given local points by \(\delta\) elsewhere.
Theorem 6.1 of~\cite{CTX}, for representation of the unary
form with that coefficient, gives a point integral away
from \(v_0\), approximating the specified points at all
noninverted divisors of \(m\). Divide by \(\delta\).

\subsubsection*{The one sign in rank three}
Write \(q=\langle A,B,C\rangle\) and \(a_*=-ABCc\).
In the quaternion algebra \(\mathcal D=(-BC,-AC)_K\)
send \(y\) to \(w=Ay_1 i+By_2 j+y_3ij\). Then
\(\operatorname{nrd}(w)=ABCq(y)\) and \(w^2=a_*\).
Use \(e\) also for the reference quaternion. An invertible
conjugator taking \(e\) to \(w\) is \(e+w\) when its norm
is nonzero. Otherwise take \((e-w)u\) for an invertible
pure quaternion \(u\) perpendicular to \(e\).
Indeed \(ue=-eu\) and the two norms of \(e\pm w\) sum to
\(4\operatorname{nrd}(e)\). The centraliser is the quadratic
\'etale algebra generated by \(e\). Consequently
\[
         \epsilon_v(w)=(\operatorname{nrd}(\alpha),a_*)_v,
               \qquad w=\alpha e\alpha^{-1},
\]
is independent of the conjugator and classifies the orbits
of \(\operatorname{SL}_1(\mathcal D)(K_v)\). Equality of
signs says precisely that a centraliser norm corrects the
quotient of the two conjugator norms.

Take a finite set \(W\) containing the dyadic places, poles
of \(e\) and divisors of \(ABCcm\). Outside \(W\) each
integral point has sign \(+1\). One of \(e\pm w\) has unit
norm and the perpendicular lattice to \(e\) is unimodular,
so \(u\) may have unit norm in the sense of valuation zero.
Two units have trivial Hilbert symbol at an odd place.
On the admitted local points at \(v\in W\setminus S\)
compute the possible signs by subdividing residue balls.
The conjugator formulas with nonzero norm give open sets
of constant sign after sufficiently fine subdivision, since
units congruent to one to precision \(>2v(2)\) are squares.
Use a Hensel certificate within such a ball or discard
nonsolutions by congruences. Compactness gives termination,
as every solution has a neighbourhood with a certified
sign and every nonsolution has a discarded neighbourhood.

If these local sets are nonempty, a global point exists
exactly when at least one of the following holds.
\begin{enumerate}
\item The finite sets allow a product of signs equal to \(+1\).
\item \(\mathcal N_S(a_*)\) holds.
\item Some real place splits \(\mathcal D\) and has \(a_*<0\).
\end{enumerate}
Necessity follows by reciprocity applied to a global
conjugator. For sufficiency, correct a negative product
at a single place in the second or third case. The reduced
norm is onto at finite places and split real places. Use
positive reduced norms at real division places. Prescribe
all remaining signs as positive.

Here are details ensuring that no class group condition is
lost. Enlarge \(W\) by the correcting finite place if needed.
Choose \(b\in K^\times\) by weak approximation with local
square classes producing these signs on \(W\) and the chosen
signs of the norms at the real places. Let \(I\) be the
part of \((b)\) away from \(W\). Take a prime outside \(W\)
in the class of \(I\) for the narrow ray modulus supported
at \(W\) with exponents \(>2v(2)\). Such primes exist by
Chebotarev. Its quotient by \(I\) is generated by a totally
positive element locally congruent to one at this precision.
Multiply \(b\) by that generator. All unchecked symbols
are now positive except possibly at the new prime, where
reciprocity forces the same sign. The global quaternion
norm theorem~\cite[Chapter 14]{Voight} supplies a conjugator
of this norm. Its image \(e'\) of \(e\) lies in the desired
orbit at each noninverted finite place. Take a finite place in \(S\)
where \(\mathcal D\) splits and use strong approximation for the norm-one
group away from it and infinity~\cite[Chapter 28]{Voight}.
At finitely many places approximate local conjugators of
\(e'\) into the desired cosets, including all exceptional
places and poles of \(e'\) outside \(S\). Elsewhere the
integral norm-one groups preserve integrality at good places.
This is an open condition in the restricted product and gives
the required global point. All cosets for the original equation
use the same \(a_*\), so only one query is needed.

\subsubsection*{Transferring the denominators in rank two}
Let \(q=Ay_1^2+By_2^2\) and \(c\ne0\).
In the quadratic \'etale algebra \(L=K[\theta]\),
\(\theta^2=-AB\), write
\[
       z=Ay_1+\theta y_2,\qquad z\bar z=Ac .
\]
Use the maximal order of \(L\), the product order in the
split case. The image of the integral lattice is a full
sublattice. Choose a nonzero integer \(M\) so that
\(M\mathcal O_L\) lies in the image of \(m\mathcal O_K^2\).
At noninverted places the permissible \(z\)'s are integral
and form a finite list of residues modulo \(M\) there.
Include in \(W\) the divisors of \(MAc\), the ramified
places of \(L/K\), and the places ramified in the normal
closure over \(K\) of the ray field of \(L\) modulo \(M\).
In the split case use the ray field of \(K\).
Outside \(W\) there is no residue condition.

At \(v\notin W\) an inert place forces zero valuation on
\(z\). At a split place the two valuations are \(k,-k\).
They can be nonzero only at inverted places. Classify a
choice of first prime \(\mathfrak P\) above a split \(v\)
by its ray class modulo \(M\) in \(L\). For \(L=K\times K\)
use the first component and the ray class of \(v\) in \(K\).
Each class occurs at split places outside \(W\) by
Chebotarev. Indeed a ray automorphism extends to the normal
closure fixing \(L\), and a place with the resulting
Frobenius has a choice of prime giving that automorphism.
The condition on the base place is a finite union of
conjugacy classes. Thus asking whether the class occurs
over \(S\setminus W\) uses only positive Frobenius queries
with a finite exclusion. In this proposition for general
\(S\), interpret a query with finite exclusions by adjoining
a quadratic extension ramified at every excluded place.
Choose a nonsquare of odd valuation at the excluded places
by approximation, compute all additional ramified places
and check those directly for membership and the original
Frobenius condition. For the rest take the inverse image
of the desired classes in the compositum.

If \(\mathfrak P'\) has the same class as \(\mathfrak P\),
write \(\mathfrak P'/\mathfrak P=(\eta)\) with
\(\eta\equiv1\bmod M\). Multiplication by
\((\eta/\bar\eta)^k\) moves the pair \(k,-k\) to the new
place without changing the norm or any required residue.
In the split case use \((\eta^k,\eta^{-k})\).
One representative place per available class suffices.
These representatives need not themselves belong to \(S\).
Choose them effectively, distinct outside \(W\), by
enumeration, before knowing any query answers. Given any
selected subset of classes, test solubility with the finite
support consisting of their representatives and \(S\cap W\).
A solution over \(B_S\) transfers to this test for the set
of available classes. Conversely, when all selected classes
are available, transfer each pair back to a place of \(S\).
The transfers add divisors, so coincident target places
cause no difficulty.

For completeness, on a finite support \(T\) first list
the possible ideals of \(z\) off \(T\). The nonnegative
orders over each noninverted place have their residue-degree
weighted sum prescribed by \(Ac\), giving a finite list.
Test principality modulo the classes above \(T\), obtaining
a generator \(z_0\) in the localisation when possible.
All candidates are \(z_0\) times a unit of this localisation.
Unit generators follow from ordinary units and a basis
of the lattice of relations among the inverted prime
classes. The equation that the unit norm equal
\(Ac/(z_0\bar z_0)\) is a linear system in the finitely
generated \(T\)-unit group of \(K\). Coordinates in known
generators may also be found by exhaustive search after
checking membership by valuations. Simultaneously impose
the permitted residues by enumerating exponents modulo
the exponent of the finite residue unit group away from
\(T\). Solve by integer linear algebra, including torsion.
This retains the exact norm, even when \(z_0\) is a
nonunit modulo \(M\). Take the disjunction over the
successful subsets of the conjunctions asserting availability
of their members. This proves the positive reduction.
\end{proof}

\begin{theorem}\label{th:uniform89}
Suppose \(S\) is a recursive infinite set of primes
in a fixed invertible class \(a\bmod b\) with \(b>1\). Suppose it meets every
compatible Frobenius class in every finite Galois
extension of \(\Q\) infinitely often. Then single
equations of degree at most two are decidable uniformly
over all \(\mathcal A[S^{-1}]\), where \(\mathcal A\)
is an order in a number field.
\end{theorem}
\begin{proof}
For a finite Galois extension \(M/\Q\), compatibility
is tested by listing elements of the Galois group of
the compositum with \(\Q(\zeta_b)\) whose image on
that cyclotomic field is the automorphism of exponent \(a\).
Every class obtained by restriction to \(M\) is met
infinitely often by hypothesis, and the other unramified
classes do not occur.
Now let \(F\) be arbitrary. Put \(T_F=\{v:v\mid p,\ p\in S\}\).
We can decide \(\Phi_{T_F}(D,C)\) for every finite Galois
extension \(D/F\). Take its normal closure \(M/\Q\).
Above rational primes ramified in \(M\), check the finitely
many places directly. For the other primes enumerate
\(g\in\operatorname{Gal}(M/\Q)\). Let \(j\) be the least
positive exponent with \(g^j\) fixing \(F\) pointwise.
Keep \(g\) if \(g^j|_D\in C\). Indeed for a place of \(M\)
with rational Frobenius \(g\), its residue degree over
\(\Q\) is the order of \(g\), and the decomposition group
over \(F\) is the intersection of \(\langle g\rangle\)
with \(\operatorname{Gal}(M/F)\). The place below in
\(F\) has residue degree \(j\) and its Frobenius on
\(D\) is \(g^j|_D\). All choices of a place above the
rational prime are accounted for by using every conjugate
of \(g\). Test the retained classes for compatibility as
above. In particular quadratic nonsplitting is decidable
by also checking ramified places. Proposition~\ref{prop:quad89}
applies to \(T_F\).

Finally take a positive integer \(m\) with
\(m\mathcal O_F\subseteq\mathcal A\).
The image of \(\mathcal A[S^{-1}]\) modulo
\(m\mathcal O_F[S^{-1}]\) is computable by taking
the image of the order in the finite quotient and
discarding the components over inverted primes.
The whole ring is the preimage of this finite list.
Substitute each residue tuple plus \(m\) times unrestricted
variables in \(\mathcal O_F[S^{-1}]\), preserving degree.
This proves the uniform decision assertion.

\end{proof}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}